\documentclass[10pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype,booktabs,xcolor}
\usepackage[letterpaper,textwidth=410pt,textheight=628pt,centering,headheight=12pt,headsep=17pt]{geometry}

\usepackage{tikz}
\usepackage{hyperref}
\definecolor{jade}{HTML}{005F70}
\definecolor{ink}{HTML}{153549}
\newcommand{\authorid}{b604812530b3535b23d6dbb0f5abe32d1ed1a9de35fb4f7d04d62cff08ea19c8}
\hypersetup{colorlinks=true,linkcolor=jade,citecolor=jade,urlcolor=jade,
 pdfauthor={Antoine-Auguste Le Blanc},
 pdftitle={Sharp exponents and cancellation in square grid circuits},
 pdfsubject={Network elimination, balanced products and the binary doubling problem},
 pdfkeywords={Arithmetic circuits, tensor networks, Nonpositive curvature, arithmetic complexity, Author Id \authorid}}
\ifdefined{/AuthorId (\authorid)}\fi
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\numberwithin{equation}{section}

\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\supp}{supp}

\DeclareMathOperator{\Var}{Var}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\addref}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\head}[1]{\par\smallskip\noindent\textit{#1.}\enspace}

\newcommand{\Z}{\mathbb Z}
\newcommand{\pdfref}[1]{\href{https://github.com/openai/math/blob/main/preprints/#1-November-24-2026/paper.pdf}{OpenAI Math Release preprint}}

\newcommand{\ang}[2]{\langle #1,#2\rangle}
\newcommand{\eps}{\varepsilon}
\title[Sharp exponents and cancellation on square grids]{Sharp exponents and cancellation\\in square grid circuits}
\author[Antoine-Auguste Le Blanc]{Antoine-Auguste Le Blanc}
\thanks{Author Id: \texttt{\authorid}.}
\thanks{\textit{Disclosure.} This manuscript was generated with ChatGPT (OpenAI)}
\date{December 16, 2026}
\begin{document}
\begin{abstract}
For the state sum on an $r\times r$ grid with $q$ labels per
edge, OpenAI proved a degree-component border circuit lower bound
of $q^{\Omega(\sqrt r)}$ over every field when $\log_2 q\ge r^6$
and $q$ is sufficiently large. Under OpenAI's no-ports hypothesis
on the characteristic, we prove a lower bound of $q^{\Omega(r)}$ for all sufficiently
large $r$ and $q\ge q_0(r)$. This matches the order of the exponent
in the row algorithm. We realize a hierarchy of balanced partitions
inside the grid and apply spectral network elimination. The computable
threshold $q_0(r)$ exceeds $r$, so this result does not cover
OpenAI's family $q=r$.

Over $\C$ we give a lower bound for circuit size in terms of a
normalized sum of squared coefficient norms of the factors in a
balanced decomposition. When that sum
is polynomially bounded in $r$, the minimum size is
$2^{r+O(\log r)}$ for $q=2$ and $n^{n+O(1)}$ for $q=r=n$.
For the binary grid we prove a sharp excess of order $r/\log r$
in the logarithm of the minimum coefficient cost for sums of at
most $2^{r/200}$ balanced products after vertex projection.
Unrestricted binary doubling remains open.
A single balanced product gives the binary grid after
projection onto degree one at each vertex. With rank one per balanced
cut, the smallest possible maximum cut length is
$r+(4+o(1))r/\log_2 r$ over every field, even in the border model.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\vspace{3mm}
\noindent\textbf{Guide to the results.}
Sections~\ref{sec:comparison}--\ref{sec:coeffintro} compare the bounds
with OpenAI's. For large alphabets see Theorem~\ref{th:dlarge} and
Corollary~\ref{cor:dlarge-q}. For coefficient growth see
Theorem~\ref{th:stable}. Theorems~\ref{th:one} and~\ref{th:short}
explain how the choice of a cut can encode labels.
\clearpage
\section{Introduction}\label{sec:intro}

A horizontal cut between two rows of an $r\times r$ grid crosses
$r$ edges. If each edge carries one of $q$ labels, the two halves
must agree on one of $q^r$ possible assignments. The usual algorithm
keeps one partial sum for each assignment. How much work can an
arithmetic circuit save by combining different cuts and allowing
cancellation?

\subsection{The polynomial and the model}
Let $G_r=(V,E)$ be the nearest-neighbor grid on $[r]^2$, with
$d=r^2$ vertices and $e=2r(r-1)$ edges. For an integer $q\ge2$,
give each vertex $v$ a table of variables
$(X_{v,\alpha})_{\alpha\in[q]^{E(v)}}$, indexed by the labels
on its incident edges $E(v)$. The grid state sum is
\[
           Z=Z_{r,q}=\sum_{a\in[q]^E}\prod_{v\in V} X_{v,a|_{E(v)}} .
\]
Each labeling contributes one monomial, using one entry from every
table. Write $\log=\log_2$, $w=\log q$ and use $\ln$ for the
natural logarithm.

We use the circuit model of OpenAI \cite{G}. Over a field $F$, let
$B(r,q)$ be the least $s$ for which $Z$ lies in the Zariski closure
over $\overline F$ of the degree-$d$ components of outputs of circuits
with at most $s$ binary additions, subtractions and multiplications.
Affine inputs are free. Intermediate degrees are unrestricted.
A lower bound in this model also holds for exact computation.

Processing one vertex at a time in row order leaves at most $r+1$
edges between processed and unprocessed vertices. Each step introduces
at most two new labels. Updating the partial sums therefore takes
$O(r^2q^{r+3})$ gates in total. The matching lower bound in exponential
order would be
\begin{equation}\label{eq:goal}
                 \log(1+B(r,q))\ \ge\ c r w .
\end{equation}

\subsection{Comparison with OpenAI's grid bounds}
\label{sec:comparison}
Both lower bounds allow unrestricted circuits for sufficiently large $r$.

\par\smallskip\begin{center}
\small
\renewcommand{\arraystretch}{1.35}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llcc@{}}
\toprule
Source & Field hypothesis & Sufficient range & Bound on $B(r,q)$\\
\midrule
OpenAI \cite[Thm.~4.1]{G} & Every field & $\log q\ge r^6$
    & $\ge q^{\Omega(\sqrt r)}$\\
This paper, Thm.~\ref{th:dlarge} & No ports & $q\ge q_0(r)$
    & $\ge q^{\Omega(r)}$\\
Row algorithm & Every field & $q\ge2$
    & $\le Cr^2q^{r+3}$\\
\bottomrule
\end{tabular*}
\end{center}\smallskip

On the common range, the exponent grows from order $\sqrt r$ to
order $r$. Under the additional geometric hypothesis this matches
the upper bound up to a constant in the exponent.

\head{Why the alphabet matters}
OpenAI's $\mathsf{VNP}$ witness $Z_{n,n}$ separates $\mathsf{VP}$ from
$\mathsf{VNP}$ over every field \cite[Theorem~1.1]{G}. By fixing exterior
labels, one obtains a subgrid of side $m=\lfloor(\log n)^{1/6}\rfloor$
with all $n$ labels. Since $m^6\le\log n$ and the projection costs
only a polynomial factor, the first line gives
\[
                  B(n,n)\ \ge\ n^{\Omega((\log n)^{1/12})}.
\]
Applying our theorem to this subgrid would require $n\ge q_0(m)$.
Our sufficient threshold is $2^{N_m+m^8}$ with $N_m$ computable.
Already $m^8$ exceeds $\log n$ for large $n$. We lack a growth
bound on $N_m$ that would improve the displayed exponent by
using a smaller subgrid.

\head{An indirect bound at small alphabets}
Brand et al.~\cite[Lemma~25]{B} project the permanent of order
$r-2$ from $Z_{r,2}$. Combined with OpenAI
\cite[Theorem~1.1]{H}, this gives, outside characteristic two,
\[
  \log(1+B(r,q))\ge
          \Omega\big((\log r)^2/(\log\log r)^2\big)
                      \qquad(q\ge2)
\]
for sufficiently large $r$ depending on the characteristic.
Indeed, restrict the labels to two, extract degree $r^2$, then
apply the projection. Simulating the affine inputs and extracting
degrees costs only polynomial overhead, also in the border model
as in Section~\ref{sec:prelim}. This improves the direct estimate
for $q=r$ in those characteristics.

\clearpage
\subsection{How the geometric argument gains a factor of $\sqrt r$}
Consider the matrix of coefficients in which the rows are indexed
by choices of table entries above a horizontal cut and the columns
by choices below it. After deleting inconsistent choices and sorting
by the $r$ boundary labels, this matrix has $q^r$ nonzero diagonal
blocks of ones. Its rank is exactly $q^r$ over every field. This
proves the expected lower bound on the number of products if
each product has one factor above the cut and one below it.

An arbitrary circuit can use many cuts. A cut $U\mid U^c$ is
balanced if each side contains at least a third of the vertices.
A small circuit gives a short sum of products of balanced degrees.
Keeping the monomials that use each table once turns each product
into a sum with at most one rank-one term per oriented balanced
cut \cite[Lemma~4.2]{G}. A term of rank one across one cut may
have high rank across another. We need one estimate for the entire sum.

\head{The Euclidean comparison}
OpenAI \cite[Theorem~1.1]{E} assigns a numerical price to a tensor
whose indices are located at chosen sites. A wire carrying a
$q$-valued label between two sites costs their distance times
$\log q$. The sum of wire costs in any network producing the
tensor bounds its price from above.

In \cite[Section~3]{G}, OpenAI assigns a separate orthogonal
direction to each grid edge, placing its ends at opposite unit
vectors. Summing all endpoint vectors on one side of a cut
cancels the internal edges. If $b$ edges cross the cut, the
remaining vector has length $\sqrt b$. This is the initial rate
at which moving a common supply site can shorten the total wire
length on that side. A horizontal bisection has $b=r$, which
explains the square root in the first line of the table.

\head{The no-ports hypothesis}
In \emph{Circuit lower bounds for Hamiltonian cycle and the
permanent} \cite{H}, OpenAI considers all metric spaces carrying
compatible tensor prices in a given characteristic. That
characteristic \emph{admits ports} if some family of regular
graphs of bounded degree and unbounded order satisfies the following
condition. For every placement of a graph in any of these spaces,
the mean squared distance between two independent uniform vertices
is at most a fixed multiple of the mean squared distance across
a uniform edge. The same constant must work for all placements,
graphs and spaces. The no-ports hypothesis excludes such a family.
In characteristic zero it follows from the variable-count Weak
Exponential Time Hypothesis for $3$-SAT
\cite[Theorem~7.1]{I}, \cite[Corollary~6.34]{Z}.

OpenAI \cite[Theorem~1.1]{H} treats both cases. The bound just
quoted for the permanent also holds for directed Hamiltonian cycle
in every characteristic. Our grid proof uses the no-ports case alone
and leaves both bounds unchanged.

Zhou \cite[Theorem~1.11 and Corollary~6.34]{Z} optimizes Euclidean
placements for weighted graphs and obtains conditional matching
orders for complete graphs and complete uniform hypergraphs.
Here the prescribed graph is a square grid.

\head{Realizing the comparison on the square}
Under the no-ports hypothesis, OpenAI
\cite[Theorems~6.1 and~7.1]{H} places $h$ sites so that, for
each balanced cut, two suppliers starting together can shorten
the total wire length at rate at least $c h/\sqrt{\ln h}$ while
separating at speed at most one. The suppliers' directions may
depend on the cut. The sites are fixed.

To realize these sites as outputs of the grid we build a tree of
balanced partitions and place its blocks in nested rectangles.
A concave function records how the rest of the tree constrains each
block. Theorem~\ref{th:dconefirst} lets us split the block at low
cost. Lemma~\ref{lem:dlarge-square} bounds the total demand on
each grid edge by averaging paths through the rectangles.

We can thus fit $h\asymp r\sqrt{\ln r}$ sites into the square.
Using Zhou's spectral network elimination \cite[Theorem~3.19]{Z}
we obtain an affine projection of the grid polynomial with the
required price. Proposition~\ref{prop:dlarge-price} gives
\begin{equation}\label{eq:large-main}
 \liminf_{q\to\infty}\frac{\log(1+B(r,q))}{\log q}
       \ \ge\ c\,\frac{h}{\sqrt{\ln h}}\ \ge\ c' r .
\end{equation}
The large alphabet enters because elimination uses many copies
of each wire at fixed $r$. Section~\ref{sec:dlarge-eff} makes the
threshold uniform over all characteristics satisfying the hypothesis.

\clearpage
\subsection{Circuit size and coefficient growth}\label{sec:coeffintro}
Over $\C$ we can keep the full degree-$d$ component $F$ of the
circuit output and measure the coefficients used to produce it.
This argument needs no hypothesis on spectral metric spaces.
For a circuit of size $s$, Lemma~\ref{lem:front} gives
$F=\sum_{i=1}^{S}P_iQ_i$ with $S\le s(d+1)$, where the factors
are homogeneous of degrees between $d/3$ and $2d/3$. With the
Euclidean norm on monomial coefficients, put
\[
  K^2=\frac{\sum_i\|P_i\|^2\|Q_i\|^2}{\|Z\|^2},
  \qquad \delta=\frac{\|F-Z\|}{\|Z\|}.
\]
Thus $K$ measures the sizes of the factors before their products
are summed. Rescaling any pair by reciprocal constants leaves
$K$ unchanged. For $\delta<1$, Theorem~\ref{th:stable} gives
\[
                \boxed{\ s(r^2+1)K^2\ge(1-\delta)^2q^r.\ }
\]
This tradeoff holds for every complex circuit. For instance, an
exact binary circuit of size $2^{o(r)}$ would require
$K\ge 2^{r/2-o(r)}$ in every such decomposition.

For complementary balanced degrees, form the matrix indexed by
monomials $u,v$ with entry $[uv]Z$. Its nonzero part splits into
blocks indexed by vertex subsets. Every balanced cut crosses at
least $r$ edges, so each block has operator norm at most
$q^{(e-r)/2}$. As $\|Z\|=q^{e/2}$, Theorem~\ref{th:atomic} gives
\[
  (1-\delta)q^{r/2}\|Z\|
   \le \sum_i\|P_i\|\|Q_i\|
   \le \sqrt S\,K\|Z\|.
\]
The last step is Cauchy--Schwarz. Squaring gives the tradeoff.

\head{Comparison on the same polynomial}
Write $B_L(r,q)$ for the least size for coefficientwise
approximation over $\C$ with $\limsup K\le L$. The row algorithm
has $K\le1$. Hence, for $L\ge1$,
\[
       \frac{q^r}{(r^2+1)L^2}\le B_L(r,q)\le C r^2 q^{r+3}.
\]
For $Z_{n,n}$ the two bounds take the following form.
\[
 \begin{aligned}
   B(n,n)&\ge n^{\Omega((\log n)^{1/12})}
       &&\text{over every field \cite[Theorem~1.1]{G}},\\
   B_L(n,n)&=n^{n+O_a(1)}
       &&\text{over $\C$ for $1\le L\le n^a$ (Theorem~\ref{th:stable})}.
 \end{aligned}
\]
Here $a\ge0$ is fixed. The second estimate determines the size up
to polynomial factors in the restricted model. The unrestricted problem allows
arbitrarily large values of $K$.

\head{The binary case and doubling}
For $1\le L(r,2)\le r^a$ the same argument gives
$B_L(r,2)=2^{r+O_a(\log r)}$. Thus
$f_L(r)=\log(1+B_{L(r,2)}(r,2))$ satisfies
$f_L(2r)\ge2f_L(r)-O_a(\log r)$. For unrestricted circuits, with
$f(r)=\log(1+B(r,2))$, the question remains whether
\begin{equation}\label{eq:ask}
                f(2r)\ge2f(r)-O(\log r).
\end{equation}
By Theorem~\ref{th:boot}, a binary bound $B(r,2)\ge 2^{\Omega(r)}$
would imply \eqref{eq:goal} for all $q$. The block substitution
does not transfer a large-alphabet lower bound back to $q=2$.

\head{What projection loses}
Let $\mathcal M$ retain just the monomials of degree one at
every vertex. For every sufficiently large $r$,
Theorem~\ref{th:one} constructs a single balanced pair with
zero-one coefficients such that $\mathcal M(PQ)=Z_{r,2}$ over
every field. The subset of vertices used by a monomial of $P$
can itself record the interface labels. Counting products after projection therefore misses both the
cost of computing the factors and the need to cancel unwanted
terms of $PQ$.

\head{Further results}
At minimum total coefficient cost, $q^r$ balanced products are
necessary and sufficient (Theorem~\ref{th:atomic-size}).
For the binary grid, any sum of at most $2^{r/200}$ balanced
products incurs a factor $2^{\Omega(r/\log r)}$ in cost, even
with complex coefficients and after projection. Averaging over
changes of basis on the edges gives the lower bound
(Theorem~\ref{th:bands}). One product attains this order of
excess (Corollary~\ref{cor:complex}).
Sections~\ref{sec:contour}--\ref{sec:one} treat support and
cut lengths. The appendices study the motion of the supply sites
and width bounds for adaptive crossings.
\clearpage

\section{From circuits to balanced products and back to blocks}
\label{sec:prelim}

A subset of a finite set is balanced if it and its complement
each contain at least a third of the elements. For $U\subset V$,
write $\partial U$ for the edges having just one endpoint in $U$.
We use the following gate decomposition, in the spirit of
\cite[Lemma~4.2]{G}. We specify the list of products since their
norms will matter.

\begin{lemma}[Balanced decomposition]\label{lem:front}
For $d\ge2$, the degree-$d$ component of a size-$s$ circuit is
a sum of at most $s(d+1)$ products $P_i Q_i$ of homogeneous
polynomials with $d/3<\deg P_i\le 2d/3$ and
$\deg Q_i=d-\deg P_i$. On taking the component of degree one
in each of $d$ tables, each product contributes at most one
rank-one tensor per oriented balanced cut.
\end{lemma}
\begin{proof}
Use pairs $(g,j)$ of a gate and a degree $0\le j\le d$.
Start at the output in degree $d$ with multiplier one.
Propagate backwards through sums and differences. At a product
use the convolution of the two lists of homogeneous components.
In each summand continue through the larger degree, breaking
ties consistently, and multiply the incoming multiplier by the
other factor. Combine all incoming multipliers at a pair before
processing it. Stop whenever the degree is at most $2d/3$.
The degree at the first stop exceeds $d/3$, since a step through
a product retains at least half the current degree. This rules
out a nonzero stopped affine input for $d\ge3$. When $d=2$
the only possible nonzero stops have degree one. In this case
at each degree-two multiplication gate use a single orientation
for its degree-one times degree-one term, so there are at most
$s$ such products. For $d\ge3$ each stopped pair supplies one
$P_i$ and its accumulated multiplier $Q_i$. The ordering of the
gates makes the expansion finite even in the presence of constants.
For a choice of tables $U$ supplying $P_i$, the complementary
tables must supply $Q_i$, which proves the last assertion.
\end{proof}

\begin{theorem}[Change of scale]\label{th:boot}
Let $b,k\ge1$ be integers and $2\le n\le bk$. For integers $p\ge2$ and
$Q\ge p^k$ there is an absolute $C$ such that over every field
\begin{equation}\label{eq:ren}
 \boxed{\quad 1+B(n,p)\le (bQ)^C(1+B(b,Q)).\quad}
\end{equation}
In particular the uniform bound \eqref{eq:goal} for all sufficiently
large $r$ and all $q\ge2$ is equivalent to its binary case.
The equivalence holds both over a fixed field and uniformly in the field.
\end{theorem}
\begin{proof}
First suppose $n=bk$. Divide the grid into $b^2$ squares of side $k$.
Each common side has $k$ crossing edges. Encode their labels by one
state in $[Q]$ using the same injection on both sides. For each
tile and each assignment to its at most four sides, compute the
sum over internal edge labels with this boundary fixed. Set entries
containing unused codes to zero. Assign these polynomials to the
entries of the coarse tables. Every fine labeling is counted exactly
once by the resulting substitution in $Z_{b,Q}$.

There are at most $b^2Q^4$ entries. Each fixed-boundary computation
uses $O(k^2 p^{k+3})$ gates by the row algorithm, with the exterior
labels prescribed. Since $p^k\le Q$ and $k\le\log Q$, their combined
cost is polynomial in $bQ$. For $n<bk$, keep the desired subgrid
and prescribe label one on every discarded edge. At discarded
vertices use one on the prescribed pattern and zero elsewhere.
This gives a unique extension and the same cost bound.

Take a size-$s$ approximating circuit for the coarse grid.
Extract its homogeneous component of degree $b^2$ by storing
components up to that degree and using convolution at products.
This costs $O((s+1)(b^2+1)^2)$ gates. Each affine input can be
formed from the precomputed entries with $O(b^2 Q^4)$ gates.
The map on coarse forms given by the fixed substitution followed
by taking the degree-$n^2$ component is linear and hence Zariski
continuous. This proves \eqref{eq:ren} in the stated border model.

Set $p=2$, $Q=q$, $b=r$, $k=\lfloor\log q\rfloor$ and $n=rk$.
Then
\begin{equation}\label{eq:binary}
 \log(1+B(r,q))\ \ge\
 \log(1+B(r\lfloor w\rfloor,2))-C(\log r+w).
\end{equation}
Since $\lfloor w\rfloor\ge w/2$, a positive linear binary lower
bound gives \eqref{eq:goal} after increasing the threshold on $r$.
The converse is immediate.
\end{proof}

\head{Direction of the implication}
A tile computes highly constrained polynomials in the fine variables.
The coarse circuit uses those polynomials as input. A lower bound
for arbitrary independent coarse table entries need not hold on
these particular inputs. Even an affine realization in the opposite
direction would encounter a dimension obstruction. For $b\ge3$ the
$Q^4$ partial derivatives at an interior vertex of $Z_{b,Q}$ are
linearly independent, since neighboring entries record all four
labels and their supports are disjoint. By the chain rule, an affine
projection from $Z_{bk,p}$ would imply $Q^4\le (bk)^2p^4$.
This inequality persists under Zariski closure by minors. It fails
for $Q=p^k$ as $k$ grows at fixed $b,p$.

\section{The best uniform first-order score}
\label{sec:dconefirst}

A Hadamard space is a complete geodesic $\mathrm{CAT}(0)$ space.
The basic inequality for the point $z_t$ at fraction $t$ of the
way from $z_0$ to $z_1$ is
\[
 \rho(x,z_t)^2\le (1-t)\rho(x,z_0)^2+t\rho(x,z_1)^2
                  -t(1-t)\rho(z_0,z_1)^2.
\]
We give a short uniform upper bound for a first-order optimization
problem in these spaces. Its proof uses only logarithmically
many prescribed cuts. The estimate will control every stage of a
hierarchy of partitions.

\begin{theorem}\label{th:dconefirst}
Let $f_1,\ldots,f_D$ be geodesically concave $B$-Lipschitz
functions on a complete $\mathrm{CAT}(0)$ space with $\sum_jf_j\le0$.
For any $1\le k<D$ there is a $k$-subset $A$ such that
\begin{equation}\label{eq:dconefirst}
   \sum_{j\in A} f_j(y)+\sum_{j\notin A} f_j(z)
       \le \frac{CBD}{\sqrt{\ln D}}
       \qquad(\rho(y,z)\le1).
\end{equation}
For positively homogeneous functions on a metric cone the right
side can be multiplied by $\rho(y,z)$ and the restriction on the
distance omitted.
\end{theorem}

\begin{proof}
Assume $D$ large and put $m=\lfloor(\log D)/2\rfloor$, $p=k/D$.
Form a binary array of $D$ rows and $m$ columns, each column with
exactly $k$ ones, such that the law $\nu$ of a uniformly selected
row differs in total variation from the product Bernoulli law
$\mu$ of parameter $p$ by $O(m2^m/D)$. To do this, round down
$D\mu(b)$ for each word $b$, then fill the unassigned rows
arbitrarily. Each column count is within $2^m$ of its desired
value. Correct the columns one at a time by changing at most this
many bits in each. Denote the resulting row words by $b_j$.

For each column $t$ take arbitrary suppliers $y_{t,0},y_{t,1}$
at distance at most one. For each word $b$ let $z_b$ be the
Cartan barycenter of the uniform distribution on the list
$(y_{t,b(t)})_{t=1}^m$. We use Jensen's inequality for concave
functions and the contraction of the barycenter in mean
distance. Both facts also follow directly from the squared
distance inequality. For Jensen, average independent samples
inductively, moving a fraction $1/l$ of the way from the current
mean to sample $l$. If $z$ is the barycenter and $V$ the mean
squared distance to $z$, then the expected squared distance of
the $l$th mean to $z$ is at most $V/l$. Indeed, condition on the
previous mean $q$ and use that the expected squared distance from
$q$ to a fresh sample is at least $V+\rho(q,z)^2$ by minimality
along the geodesic from $z$ to $q$. The resulting recurrence has
coefficient $(1-1/l)^2$ and additive term $V/l^2$. Apply
concavity at every step and pass to the limit by Lipschitz
continuity. For contraction use coupled samples and convexity
of distance between geodesics at each step. In particular
$\rho(z_b,z_{b'})$ is at most the normalized Hamming distance.

For independent words $b,b'$ with law $\mu$, the coordinate
exchange inequality gives
\[
    \E\rho(z_b,z_{b'})^2
       \le \sum_{t=1}^m\E\rho(z_b,z_{b^{(t)}})^2\le 1/m ,
\]
where $b^{(t)}$ replaces bit $t$ by its independent copy.
For completeness, on any binary cube the mean squared length
of opposite diagonals is bounded by the sum of the mean squared
edge lengths in each coordinate. Split the cube in two, apply
the $\mathrm{CAT}(0)$ quadrilateral inequality to the opposite
pairs in the two faces, and induct. The quadrilateral inequality
follows by joining a diagonal midpoint to the other two vertices
and applying the squared distance inequality twice. Independently
swapping the two realizations in each coordinate reduces the
display to this cube estimate. Since all distances between $z_b$
are at most one, the same expectation for two independent words
of law $\nu$ is at most $1/m+O(m2^m/D)=O(1/m)$.

By Jensen and the sign hypothesis, for an independent word $b'$
of law $\nu$ we have
\[
 \begin{aligned}
 \frac1m\sum_{t=1}^m\sum_{j=1}^D f_j(y_{t,b_j(t)})
 &\le\sum_j f_j(z_{b_j})\\
 &\le B\sum_j\E\rho(z_{b_j},z_{b'})
 \le CBD/\sqrt m .
 \end{aligned}
\]
The choices of supplier pair in different columns are independent
optimization variables. If every column violated
\eqref{eq:dconefirst} for some pair, taking those pairs together
would contradict the display. Homogeneity gives the final assertion
by rescaling, with the case $y=z$ covered by $\sum_j f_j\le0$.
\end{proof}

\begin{corollary}[Numerical form]\label{cor:dconenumber}
If $D=2^m$ and $k=D/2$, the right side of
\eqref{eq:dconefirst} may be replaced by $BD/(2\sqrt m)$.
For arbitrary $D$ and $1\le k<D$, put $p=k/D$ and
$H_2(p)=-p\log p-(1-p)\log(1-p)$. Uniformly in $k$ one may use
\[
    \left(\sqrt{p(1-p)H_2(p)}+o(1)\right)
          \frac{BD}{\sqrt{\log D}}\qquad(D\to\infty).
\]
\end{corollary}

\begin{proof}
Let $z$ be the barycenter of $z_b$ for $b$ of law $\nu$. Applying
the variance inequality and averaging the comparison point over an
independent copy gives
\[
   \E_\nu\rho(z_b,z)^2\le
     \tfrac12\E_{\nu\otimes\nu}\rho(z_b,z_{b'})^2
     \le \frac{p(1-p)}m+C\|\nu-\mu\|_{\rm TV}.
\]
Indeed, under $\mu$ a bit actually changes in the exchange with
probability $2p(1-p)$. In the last display of the preceding proof
use $z$ in place of $z_{b'}$ and apply Cauchy--Schwarz. This gives
$BD$ times the square root of the displayed upper bound. In the
dyadic bisection case use all $m$-bit words once, so $\nu=\mu$.

Write $l=\log D$. Taking $m=\lfloor l-4\log l\rfloor$ in the
original rounding rule makes the total variation error $O(l^{-3})$.
This already gives $(\sqrt{p(1-p)}+o(1))BD/\sqrt l$ uniformly,
which suffices along sequences on which $p$ tends to zero or one.

On any fixed closed interval inside $(0,1)$ take instead
$m=\lfloor(l-l^{3/4})/H_2(p)\rfloor$. Retain the words with
$-\log\mu(b)\le mH_2(p)+l^{3/4}/2$. Their number is at most
$2^{l-l^{3/4}/2}$. The omitted mass is $O(\exp(-c\sqrt l))$ by
the bounded independent summands estimate of Hoeffding, applied
to the $m$ one-bit contributions to $-\log\mu(b)$. The constants
may depend on the interval. Round down $D\mu(b)$ on the retained
words and fill the remaining rows arbitrarily. Their fraction is
at most the omitted mass plus $2^{-l^{3/4}/2}$. As before, correcting
the column counts increases the total variation bound by at most
a factor $m+1$, so the error is $o(1/l)$. The desired estimate
follows. Uniformity follows by taking a convergent subsequence of
$p$ in any sequence of putative exceptions.
\end{proof}

\section{A conditional sharp bound for large alphabets}\label{sec:dlarge}

We now use the upper bound on the first-order score in a different
way. A small score on some split allows us to build a tree with
small capacities. We place that tree in a square and eliminate every
interior variable of a spectral network. What remains is an affine
projection of the grid polynomial with a large price. The price
test on the projected polynomial uses fewer output sites than there
are grid vertices.

\begin{theorem}\label{th:dlarge}
Suppose the characteristic $\chi$ does not admit ports in the sense of \cite{H}. There are absolute constants $c>0$ and $r_0$ such that
for $r\ge r_0$ and $q\ge q_0(r,\chi)$,
\[
                 \log(1+B(r,q))\ge c r\log q .
\]
This holds for unrestricted circuits in the degree-component border
model over every field of that characteristic.
\end{theorem}

The hypothesis concerns the metric spaces that carry compatible
spectral prices. We recall the definition below. The dependence of
$q_0$ on $r$ is essential to the proof, which uses a limit at fixed
network size.

\subsection{From scores to tree capacities}

Let $Y$ be a complete $\mathrm{CAT}(0)$ metric cone with distance
$\rho$ and vertex $0$. Call a list $f_1,\ldots,f_h$ on $Y$ admissible
if the functions are positively homogeneous, geodesically concave
and $1$-Lipschitz, with $\sum_i f_i\le0$ everywhere. Put
\begin{equation}\label{eq:dlarge-beta}
 b_h(Y)=\sup_{(f_i)}\ \min_{A\ {\rm balanced}}\
 \sup_{\rho(y,z)\le1}
 \frac1h\left(\sum_{i\in A}f_i(y)+\sum_{i\notin A}f_i(z)\right),
 \qquad h\ge2 ,
\end{equation}
where balance means that each side has size at least $h/3$.
The inner supremum is between zero and $1/2$. Take both points at
zero for the lower bound. For the upper bound move the smaller side
from the other point, using the sign of the sum. Homogeneity gives
a bound for any two points by multiplying the supremum by their
distance. Taking $k=\lfloor h/2\rfloor$ in
Theorem~\ref{th:dconefirst} gives the uniform estimate
\begin{equation}\label{eq:dlarge-cap}
                  b_h(Y)\le C/\sqrt{\ln(2h)} .
\end{equation}

\begin{lemma}\label{lem:dlarge-tree}
For an admissible list on $[n]$ there is a binary tree of nested
balanced splits down to singletons, with a capacity $c_U$ on the
edge entering each nonroot node $U$, such that
\begin{equation}\label{eq:dlarge-tree}
 \sum_i f_i(z_{\{i\}})\le
 \sum_{U\ne[n]} c_U \rho(z_U,z_{\operatorname{par}(U)})
 \qquad (z_U\in Y).
\end{equation}
One can take
\[
 0\le c_U\le |U|,\qquad
 \frac{c_U}{|U|}\le 6\sum_{P\supsetneq U} b_{|P|}(Y),
\]
where the sum runs over the strict ancestors.
\end{lemma}

\begin{proof}
Keep \eqref{eq:dlarge-tree} valid at each stage, using at a current
leaf $P$ the function $\sum_{i\in P} f_i(z_P)$. The one-node tree
works by admissibility. Give its root incoming capacity zero.
For a leaf $P$ of size $h\ge2$ and incoming capacity $c\le h$,
fix $z_P=z$. Take the supremum of all other leaf scores minus
all current edge costs over the other positions, and call it $F(z)$.
Then
\[
            -c\|z\|\le F(z)\le-\sum_{i\in P} f_i(z),
            \qquad \|z\|=\rho(0,z).
\]
The lower bound uses the all-zero assignment off $P$. The only
dependence on $z$ is through the incoming edge, so $F$ is
$c$-Lipschitz. It is homogeneous by rescaling all positions. It is
concave by joining two nearly optimal assignments coordinatewise by
geodesics and using convexity of distance between geodesics.

The list $(f_i+F/h)/(1+c/h)$ for $i\in P$ is admissible. Choose a
minimizing balanced split $P=A\sqcup B$ in \eqref{eq:dlarge-beta}.
For any proposed positions $z_A,z_B$,
\[
 \sum_{U=A,B}\left(\sum_{i\in U}f_i(z_U)+\frac{|U|}{h}F(z_U)\right)
       \le (h+c)b_h(Y)\rho(z_A,z_B).
\]
Replacing each $F(z_U)$ by $F(z_P)$ costs at most
$c\rho(z_U,z_P)$ before the factor $|U|/h$. The triangle inequality
therefore allows incoming capacities
\[
              c'_U=c|U|/h+(h+c)b_h(Y),\qquad U=A,B.
\]
We may replace $c'_U$ by $c_U=\min(c'_U,|U|)$. Indeed, apply the
uncapped inequality with every affected child at $z_P$, then move
each such child to its specified position using Lipschitz continuity.
This proves the invariant. Since $|U|\ge h/3$,
$c_U/|U|\le c/h+6b_h(Y)$. Iteration proves the assertion.
\end{proof}

\subsection{Placing the tree in the square}

\begin{lemma}\label{lem:dlarge-square}
Fix $0<\eta<1/2$. Suppose $b_h(Y)\le L(n/h)^\eta$ for $2\le h\le n$.
If $r\ge C_\eta\max(\sqrt n,nL)$, every admissible list on $[n]$
has distinct vertices $v_i$ of $G_r$ such that for every map
$z:V(G_r)\to Y$,
\begin{equation}\label{eq:dlarge-square}
            \sum_i f_i(z_{v_i})\le
            \sum_{uv\in E(G_r)}\rho(z_u,z_v).
\end{equation}
\end{lemma}

\begin{proof}
Successive ancestors grow in cardinality by a factor at least $3/2$.
Lemma~\ref{lem:dlarge-tree} thus gives
$c_U\le C'_\eta |U| L(n/|U|)^\eta$. Represent the tree as in Figure~\ref{fig:tree} by nested
rectangles in a square of side $r$, with area $r^2 h/n$ for a node
$P$ of size $h$. Divide the longer side in proportion to the child
sizes. The aspect ratio stays at most three by induction. Round all
boundary coordinates to nearest integers with consistent ties,
identifying grid vertices with unit cells. For $r/\sqrt n$ large
enough the blocks $Q_P$ still partition their parents, and both
side lengths are comparable to $s_P=r\sqrt{h/n}$ and at least two.

For each $P$ independently take a uniform vertex $a_P$ in $Q_P$.
Let $V_P$ be the sum of edge lengths $\rho(z_u,z_v)$ internal to
$Q_P$. For a child $U$ of $P$,
\[
             \E\rho(z_{a_P},z_{a_U})\le C V_P/s_P .
\]
Indeed, among the ordered pairs in $Q_P$ each edge lies on at most
$O(s_P^3)$ paths that first move horizontally and then vertically.
The number of pairs with second point in $Q_U$ is comparable to
$s_P^4$. Thus the expected cost of both child edges of $P$ is at
most
\[
           C''_\eta \frac{nL}{r}(h/n)^{1/2-\eta} V_P .
\]
At depth $j$ the rectangles are disjoint and $h/n\le(2/3)^j$.
Summing the geometric series and taking $C_\eta$ sufficiently
large bounds the expected right side of \eqref{eq:dlarge-tree}
at positions $z_{a_P}$ by $V_{[n]}/2$.

Choose any fixed vertex $v_i$ in each singleton block. The distance
from its image to $z_{a_{\{i\}}}$ is at most $V_{\{i\}}/2$.
Indeed, two distinct vertices in a rectangle of both sides at least
two are joined by two edge-disjoint paths. Use the two orders of
coordinate moves, or detour through an adjacent row or column if
they are aligned. Lipschitz continuity and disjointness of the
singleton blocks give \eqref{eq:dlarge-square} after taking
expectations.
\end{proof}

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=0.55cm,y=0.55cm,font=\footnotesize]
\definecolor{rust}{HTML}{AE5325}
\draw[draw=jade!20,fill=jade!4] (0,0) rectangle (8,8);
\fill[ink!5] (4,0) rectangle (8,8);
\draw[step=0.5,draw=ink!17,very thin] (0,0) grid (8,8);
\draw[ink,line width=0.9pt] (0,0) rectangle (8,8) (4,0)--(4,8);
\draw[ink!70,line width=.65pt] (0,4)--(8,4);
\draw[ink!70] (2,0)--(2,4) (0,6)--(4,6)
 (6,4)--(6,8) (4,2)--(8,2);
\foreach \a/\b/\k in {.75/2.75/1,3.25/.75/2,1.25/5.25/3,3.25/7.25/4,4.75/6.75/5,7.25/4.75/6,5.25/1.25/7,6.75/3.25/8}{
   \fill[jade] (\a,\b) circle (2.4pt);
   \node[anchor=west,text=jade,xshift=2pt] at (\a,\b) {\k};
}
\draw[rust,line width=1.1pt] (5.25,5.25)--(2.75,5.25)--(2.75,3.25);
\fill[rust] (5.25,5.25) circle (2.3pt) (2.75,3.25) circle (2.3pt);
\node[fill=white,inner sep=1.5pt,above,text=rust] at (5.25,5.5) {$a_P$};
\node[fill=white,inner sep=1pt,left,text=rust] at (2.65,3.25) {$a_U$};
\begin{scope}[xshift=5.4cm]
\draw[ink,line width=.75pt] (5,6.9)--(2.45,5.2) (5,6.9)--(7.55,5.2);
\foreach \a in {2.45,7.55} {
 \draw[ink] (\a,5.2)--({\a-1.25},3.35) (\a,5.2)--({\a+1.25},3.35);
 \fill[ink] (\a,5.2) circle (2.2pt);
}
\foreach \a in {1.2,3.7,6.3,8.8}{
 \draw[ink] (\a,3.35)--({\a-.61},1.6) (\a,3.35)--({\a+.61},1.6);
 \fill[ink] (\a,3.35) circle (2.2pt);
}
\foreach \a/\k in {.59/1,1.81/2,3.09/3,4.31/4,5.69/5,6.91/6,8.19/7,9.41/8}{
 \fill[jade] (\a,1.6) circle (2.4pt);
 \node[below,text=jade,yshift=-1pt] at (\a,1.6) {\k};
}
\draw[rust,line width=1.2pt] (5,6.9)--(2.45,5.2);
\fill[rust] (5,6.9) circle (2.5pt) (2.45,5.2) circle (2.5pt);
\node[above,text=rust] at (5,7) {$P$};
\node[left,text=rust] at (2.35,5.2) {$U$};
\node[above left,text=rust] at (3.85,6.08) {$c_U$};
\end{scope}
\end{tikzpicture}
\caption{An example with eight output sites. Each numbered point
lies in its own rectangle. The highlighted edge of the partition tree
is charged to a grid path between a sample from the parent square
and one from the left child. The path is used in an average, so
individual paths need no disjointness condition.}
\label{fig:tree}
\end{figure}

\subsection{The spectral inputs}

We use the conventions of \cite[Sections~2.1--2.2]{H}, with prices
in base two. A spectral space has compatible prices on its finite
subsets $S$ of positive diameter. Each price has the form
$H(T)=\delta(S)\log\phi(T)$, where $\phi$ is a spectral point
and $\delta(S)>0$. Thus $\phi$ adds on direct sums, multiplies on
tensor products, preserves zero and one and is monotone under local
linear maps. A wire of dimension $Q$ between sites $x,y$ has price
$\rho(x,y)\log Q$. One groups factors at coincident sites, and
adding sites with one-dimensional factors preserves prices. In
particular, by \cite[Lemma~2.1]{H},
\begin{equation}\label{eq:dlarge-sum}
 H\left(\sum_{j=1}^m T_j\right)\le\max_j H(T_j)+\delta(S)\log m,
\end{equation}
and the price sublevels are Zariski closed at fixed format and
placement over an algebraically closed field.

Write $\mathcal X_\chi$ for the complete $\mathrm{CAT}(0)$ spaces
carrying these prices in characteristic $\chi$. As in
\cite[Section~2.2]{H} and \cite[Lemma~2.3]{E}, we can use an
uncountable algebraically closed field $K$ of this characteristic.
The characteristic admits ports if some family of regular multigraphs
of a common positive degree and unbounded orders has a uniform
constant $C$ in
\[
      \E_{u,v}\rho(z_u,z_v)^2
            \le C\,\E_{uv\ {\rm arc}}\rho(z_u,z_v)^2
\]
for every assignment into every member of $\mathcal X_\chi$.
The first expectation is over two independent uniform vertices,
the second over a uniform arc, with symmetric multiplicities and
loops allowed.

For a cone $Y$ put
$\langle x,z\rangle=(\|x\|^2+\|z\|^2-\rho(x,z)^2)/2$.
We need the following two results.
\begin{enumerate}
\item Under the no-ports hypothesis, for every $n\ge2$ there is a
cone $Y\in\mathcal X_\chi$ with unit points $x_i$, $1\le i\le n$,
of Cartan barycenter zero. For every balanced $A$ there are points
$y_A,z_A$ at distance at most one with
\begin{equation}\label{eq:dlarge-lamp}
  \sum_{i\in A}\langle x_i,y_A\rangle+
  \sum_{i\notin A}\langle x_i,z_A\rangle
           \ge a n/\sqrt{\ln(2n)}
\end{equation}
for an absolute $a>0$. This is \cite[Theorems~6.1 and~7.1]{H}
applied to the list of all balanced cuts. Their balance condition
allows sides as small as $n/4$.
\item Fix terminal sites of positive diameter in a complete
$\mathrm{CAT}(0)$ spectral space $Y$. On a graph with these terminals
and additional vertices take the product $W$ of wires of dimensions
$2^{k_e}$ for nonnegative integers $k_e$. Contract $W^{\otimes t}$
by one arbitrary functional at each additional vertex, acting jointly
on the $t$ copies there. Write $T$ for the resulting tensor at the
terminals. Spectral network elimination gives
\begin{equation}\label{eq:dlarge-elim}
     \lim_{t\to\infty}\frac1t\sup_T H(T)
          =\min_z\sum_{uv}k_{uv}\rho(z_u,z_v),
\end{equation}
where the additional positions range over $Y$ and the terminal
positions are fixed. See \cite[Definition~3.13 and
Theorems~3.14 and~3.19]{Z}. The supremum over powers in the
definition is a limit by superadditivity, using tensor products of
local functionals. To pass to the stated units divide the price and
distances by $\delta(S)$ for the terminal set $S$, apply the theorem
to the resulting spectral point and multiply back. The canonical
closed convex hull in that theorem agrees with the hull of the
terminals in this realization by \cite[Theorem~3.15(2)]{Z}.
Projection onto it fixes the terminals and cannot increase the
objective. Coincident terminals may be grouped first.
\end{enumerate}

\subsection{An affine projection with large price}

For unit $x_i$ of barycenter zero the functions
$f_i(z)=\langle x_i,z\rangle$ are admissible. In fact
\[
 f_i(z)=\lim_{t\to\infty}\big(t-\rho(t x_i,z)\big),
\]
by the cone law of cosines. This proves Lipschitz continuity and
concavity. Homogeneity follows from the same law, and testing the
barycenter against $\tau z$ as $\tau\downarrow0$ gives
$\sum_i f_i(z)\le0$. The triangle inequality and the elementary
upper bound on a square root give
\begin{equation}\label{eq:dlarge-conedist}
 1-\rho(x_i,z)\le f_i(z),\qquad
 \rho(x_i,\tau z)\le1-\tau f_i(z)+\tfrac12\tau^2\|z\|^2
 \quad(\tau\ge0).
\end{equation}

\begin{proposition}\label{prop:dlarge-price}
Suppose $Y\in\mathcal X_\chi$ is a cone with centered unit points
as above. Suppose \eqref{eq:dlarge-square} holds with
$f_i(z)=\langle x_i,z\rangle$ and that the left side of
\eqref{eq:dlarge-lamp} is at least $D>0$ on every balanced cut,
with $\rho(y_A,z_A)\le1$. Then
\[
         \liminf_{q\to\infty}
                \frac{\log(1+B(r,q))}{\log q}\ge D .
\]
\end{proposition}

\begin{proof}
Place a terminal at each $x_i$ and attach it by one wire to $v_i$.
Use the grid vertices as additional vertices in
\eqref{eq:dlarge-elim}, with $k_e=1$ throughout. The terminal set
has positive diameter since the unit points have barycenter zero.
For any positions of the additional vertices,
\[
      \sum_{uv\in E(G_r)}\rho(z_u,z_v)
                 +\sum_i\rho(x_i,z_{v_i})\ge n
\]
by \eqref{eq:dlarge-square} and \eqref{eq:dlarge-conedist}.
Equality holds when every additional vertex is at zero. Thus there
are contractions $T_t$ of price at least $(n-o(1))t$ for fixed
$r,n$ as $t\to\infty$.

Take $t=\lfloor\log q\rfloor$ and $p=2^t$. The polynomial
\[
         P_t=\sum_{\alpha\in[p]^n}
             (T_t)_\alpha\prod_i X_{i,\alpha_i}
\]
is an affine projection of $Z_{r,q}$. Set entries with an edge
label outside $[p]$ to zero. At an unmarked vertex use the scalar
entries of the chosen functional, indexed by the incident grid
labels. At $v_i$, for incident grid labels $\gamma$, substitute
$\sum_{a=1}^p \ell_{v_i}(\gamma,a)X_{i,a}$ where $\ell_{v_i}$ is
the chosen functional including the attached wire. This realizes
the full joint contraction at every vertex.

For clarity, $B(r,q)$ is unchanged by replacing the algebraic
closure in the model by $K$. For each fixed circuit shape the
coefficient parametrization is polynomial over the prime field.
Its image closure over an algebraically closed extension is defined
by the kernel of substitution in the coordinate ring. The kernel
commutes with extending the field by exactness, and there are only
finitely many shapes at fixed size. The target has prime-field
coefficients.

Let $s=B(r,q)$. Extract the component of degree $r^2$ before
applying the affine projection. The new inputs are affine and the
gate count is $O((s+1)(r^2+1)^2)$. Homogenize through degree $n$
and extract the coefficients with one variable per table. These
operations on the original degree-$r^2$ forms are linear, hence
preserve membership in the corresponding closures. The balanced
decomposition gives $T_t$ in the closure of sums over at most $2^n$
cuts, with rank on each designated cut bounded by
\[
                 R=C(s+1)(r^2+1)^2(n+1)^2 .
\]
Indeed, expand backward through homogeneous gates, continuing at
each product through its larger-degree factor. Accumulate all
multipliers at a gate before expanding it. Stopping at degree at
most $2n/3$ gives at most $R$ products of complementary balanced
degrees. Each contributes at most one outer product per cut upon
coefficient extraction.

For the term on cut $A$, put its rank factorization at suppliers
$\tau y_A,\tau z_A$. A wire of dimension $R$ joins them and wires
of dimension $p$ deliver the indices to their terminals. The local
contractions cost at most the sum of these wire prices. With
$M=\max_A\max(\|y_A\|,\|z_A\|)$, finite at fixed $n$, this is
bounded by
\[
            nt-\tau Dt+\tfrac12 n \tau^2 M^2 t+\tau\log R
\]
by \eqref{eq:dlarge-conedist}. The locations of the suppliers can
vary by cut. The terminal price is common to every term. Applying
\eqref{eq:dlarge-sum} and closedness therefore gives
\[
      (n-o(1))t\le
        nt-\tau Dt+\tfrac12 n \tau^2 M^2 t+\tau\log R+n\delta(S).
\]
For fixed $\tau>0$ let $q\to\infty$, using $t/\log q\to1$ and
$\log R=\log(1+s)+O_{r,n}(1)$. Then let $\tau\downarrow0$ to get
the claimed bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:dlarge}]
Use the sites from \eqref{eq:dlarge-lamp}. By
\eqref{eq:dlarge-cap} and $\ln(2n)=\ln(2h)+\ln(n/h)$ we have
\[
 b_h(Y)\le\frac{C}{\sqrt{\ln(2n)}}(n/h)^{1/4}
                       \qquad (2\le h\le n).
\]
Consequently Lemma~\ref{lem:dlarge-square} works whenever
$r\ge C_0 n/\sqrt{\ln(2n)}$ for an absolute $C_0$.
Choose $n$ maximal subject to this inequality. For all sufficiently
large $r$ we have $n/\sqrt{\ln(2n)}\ge r/(2C_0)$.
Proposition~\ref{prop:dlarge-price} gives the result with any
$c<a/(2C_0)$.
\end{proof}

\subsection{A criterion using sparse scales}\label{sec:dlarge-extra}

Only a power improvement on the Euclidean score at arbitrarily
sparse scales is needed. The reason is that the same extremal
quantity controls both the cost of the tree and the gain in the
circuit test.

Let $\mathcal D$ be a nonempty class of complete
$\mathrm{CAT}(0)$ metric cones in $\mathcal X_\chi$, closed under
completed tangent cones at arbitrary points and finite $\ell_2$
products. Put
\[
           b_h=\sup_{Y\in\mathcal D} b_h(Y).
\]
The following equality of suprema uses the passage from barycenters
to directions in \cite[Section~7.4]{H}.

\begin{lemma}\label{lem:dlarge-centering}
The value $b_n$ is unchanged if one restricts the admissible lists
to functions $\langle x_i,\cdot\rangle$ for unit points of
barycenter zero, provided $\mathcal D$ contains a nontrivial cone.
\end{lemma}

\begin{proof}
First, $b_n>0$. The tangent at an interior point of a nonconstant
ray contains a line through its origin. Products give a Euclidean
flat of dimension $n-1$, in which the vertices of a centered unit
regular simplex have strictly positive score for every nontrivial
cut by taking one supplier at zero and the other in the direction
of the sum on its side. Their barycenter in the cone also equals
zero by projection onto this flat.

Fix $0<\lambda<b_n$ and an admissible list and supplier pairs giving
scores strictly larger than $n\lambda$ on all balanced cuts. For a
probability law on the cuts let $Y_{A,i}$ denote the point of the
pair for $A$ selected by row $i$. Put
\[
 u_i=\operatorname{bar}_A Y_{A,i},\qquad
 p=\operatorname{bar}_i u_i,\qquad
 \sigma^2=n^{-1}\sum_i \rho(p,u_i)^2 ,
\]
where the rows have uniform weight. Jensen's inequality, the sign
condition and Lipschitz continuity give
\[
       n\lambda<\sum_i f_i(u_i)\le\sum_i\rho(p,u_i)\le n\sigma .
\]
In the completed tangent cone at $p$ take
$x_i=\log_p(u_i)/\sigma$ and $Z_{A,i}=\log_p(Y_{A,i})$.
The logarithm preserves radial lengths and contracts distances, so
the two suppliers for each cut are still within unit distance.
First variation of the mean squared distance at $p$ gives
$\sum_i\langle x_i,v\rangle\le0$ on all directions $v$, hence the
$x_i$ have barycenter zero. Their mean squared norm is one. The
variance inequality at $u_i$ yields
\[
 \E_A\rho(p,Y_{A,i})^2\ge
             \rho(p,u_i)^2+\E_A\rho(u_i,Y_{A,i})^2 .
\]
By contraction and the pairing formula this gives
$\E_A\langle x_i,Z_{A,i}\rangle\ge\rho(p,u_i)^2/\sigma$.
The expected total score is thus at least $n\sigma>n\lambda$.

For each law this strict inequality persists on a neighborhood
with its configuration kept fixed. A finite subcover of the
probability simplex and finite minimax give a convex combination
of configurations scoring at least $n\lambda$ on every cut.
Realize the combination in a product of the cones, dilating all
points of each factor by the square root of its weight. Both the
pairings and the squared distances add across factors. Finally
take the equally weighted product of all cyclic relabelings,
simultaneously relabeling the cuts and the rows. The scores persist
and each row now has norm one. This proves equality by taking
$\lambda\uparrow b_n$.
\end{proof}

\begin{theorem}\label{th:dlarge-power}
Suppose for some $0<\eta<1/2$ that $\sup_n n^\eta b_n=\infty$.
Then for all sufficiently large $r$,
\[
          \liminf_{q\to\infty}
                \frac{\log(1+B(r,q))}{r\log q}\ge c_\eta>0 .
\]
\end{theorem}

\begin{proof}
Take successive record values of $n^\eta b_n$. At such an index
$n$ we have $b_h\le b_n(n/h)^\eta$ for $2\le h\le n$, and along
the records $n b_n/\sqrt n\to\infty$. Use
Lemma~\ref{lem:dlarge-centering} to obtain a cone and centered unit
points scoring at least $n b_n/2$ on all balanced cuts. By
Lemma~\ref{lem:dlarge-square} and
Proposition~\ref{prop:dlarge-price}, the side lengths
$R=\lceil C_\eta n b_n\rceil$ satisfy
\[
             \liminf_{p\to\infty}
             \frac{\log(1+B(R,p))}{\log p}\ge c'_\eta R .
\]
For an arbitrary fixed $r$ choose one such $R\ge r$ and set
$k=\lceil R/r\rceil$, $p=\lfloor q^{1/k}\rfloor$. The change
of scale in Theorem~\ref{th:boot} gives
\[
      \liminf_{q\to\infty}
         \frac{\log(1+B(r,q))}{\log q}
             \ge c'_\eta R/k-C\ge c'_\eta r/2-C.
\]
This suffices after increasing the lower threshold on $r$.
\end{proof}

In particular scores of order $n^{1/2+\epsilon}$ for any fixed
$\epsilon>0$ on an unbounded sequence suffice. The class supplied
by \cite[Theorem~6.1]{H} under the no-ports hypothesis gives such
a class of cones by taking its cone members. Completed tangent
cones belong to it by the pointed limit and closed convex subspace
argument of \cite[Section~7.4]{H}. The criterion itself assumes no
Poincar\'e inequality or failure of one.

\section{A computable alphabet threshold}\label{sec:dlarge-eff}

We can make the threshold in Theorem~\ref{th:dlarge} uniform over
the characteristics under consideration. The argument gives a
terminating algorithm with no practical bound on its running time.

\begin{theorem}\label{th:dlarge-effective}
In \eqref{eq:dlarge-elim} suppose the terminal diameter is at most
two. Given the finite graph with its marked terminals, integer
weights and a rational $\epsilon>0$, one can compute an integer $N$
such that for every $t\ge N$ there is a contraction with
\[
             H(T)\ge t\left(\min_z\sum_{uv}
                           k_{uv}\rho(z_u,z_v)-\epsilon\right).
\]
The bound is independent of the field and the spectral space.
We use the convention that a zero tensor has price $-\infty$.
\end{theorem}

\begin{proof}
Put $K_0=2\sum_e k_e$. The minimum is at most $K_0$ by placing
all additional vertices at a terminal. We first produce a bound
$J$ for a single successful power with error $\epsilon/2$.
Here are the details of the proof search.

Use first-order logic with two sorts, a field for tensor entries
and an ordered field for numerical values. Write down all formal
iterated midpoints of the terminal symbols, including the terminals.
For each pair of these expressions introduce a numerical constant
for its distance. Require a pseudometric of diameter at most two,
with the midpoint identities, the midpoint inequality
\[
 \rho(x,m(y,z))^2+\rho(y,z)^2/4
          \le (\rho(x,y)^2+\rho(x,z)^2)/2
\]
and $\rho(m(x,y),m(u,v))\le(\rho(x,u)+\rho(y,v))/2$.
Introduce a number $a\in[0,K_0]$ and require that every placement
of the additional vertices at formal expressions has cost at least
$a$. These conditions hold on the midpoint set of any instance
with $a$ equal to its minimum.

For every finite ordered tuple of expressions of length at least
two and every tensor format on it introduce functions of the entries
giving a spectral point $\phi$ and the price $H$ on nonzero tensors.
Use zero as a dummy price at the zero tensor. Impose the spectral
point axioms, including monotonicity under arbitrary local matrices.
The scale $\delta$ on a tuple is the price of its full binary
diagonal. Require $0\le\delta\le 2k$ for a tuple of length $k$,
and require binary wire prices to be the indicated distances.
For every nonzero tensor impose $H\ge0$, $1\le\phi\le\prod_i d_i$
in dimensions $d_i$, and for all integers $b\ge0$, $c\ge1$ impose
\[
 \phi^c\le 2^b\ \Longrightarrow\ cH\le b\delta,\qquad
 \phi^c\ge 2^b\ \Longrightarrow\ cH\ge b\delta .
\]
Require compatibility of prices under permutations, padding by
trivial factors and grouping coincident expressions, with price
zero for nonzero tensors at just one site. Also impose
\[
     |H(T;x)-H(T;y)|\le \sum_i d_i \rho(x_i,y_i)
\]
for changes of placement. All these conditions hold in the given
spaces. The scale bound follows by sharing a label along a tree,
the bound on $\phi$ by expansion in coordinates, and the last
inequality by transporting indices. On a tuple of diameter zero
take $\delta=0$ and use any flattening spectral point.

Finally for every integer $j\ge1$ require that every nonzero
contraction of the $j$th power at the specified terminals satisfies
\[
                       H(T)\le j(a-\epsilon/2).
\]
This is a recursively enumerable theory. Indeed each operation on
a fixed format, including contraction by arbitrary functionals,
uses polynomial expressions in entries of the first sort. The
displayed bounds use only ordered field operations in the second.

We claim that this theory has no model. In a purported model take
the standard part of every bounded number in the ordered field,
using the supremum of its rational lower bounds in $\R$. This
preserves sums, products and weak inequalities for bounded numbers.
All values in use are bounded at each fixed format by the indicated
bounds and the rational comparisons. Quotient the midpoint set by
zero standard distance and complete. The midpoint operation extends
by continuity, and the squared distance inequality makes the
completion a complete $\mathrm{CAT}(0)$ space by the midpoint
criterion. Every placement there still costs at least the standard
part of $a$, by density.

Keep the tensor field of the model. Standard parts of $\phi$ give
spectral points, and the rational comparisons force the resulting
price to be $\delta\log\phi$ on nonzero tensors. Prices descend to
the quotient by the transport bound and extend continuously to
the completion for each tensor. In particular grouping is valid
even for positions identified by taking standard parts, since one
may move both to the same representative. On any limiting tuple
of positive diameter the scale is positive, as it dominates each
wire distance by restriction. Thus $2^{H/\delta}$ there is a
pointwise limit of spectral points on nonzero tensors and still
obeys the axioms, setting its value to zero at zero. This supplies
compatible spectral prices on the completion. If the terminals
all coincide, the standard part of $a$ is zero and pinning all
internal labels gives a nonzero contraction, contradicting the
last bound. Otherwise that bound contradicts
\eqref{eq:dlarge-elim} over the tensor field of the model.

By the completeness theorem for first-order logic, enumeration of
formal proofs from the theory eventually finds a contradiction.
Take $J$ to be the largest power used in its last family of axioms,
or one if none is used. Interpreting the other axioms in an actual
instance gives some $j\le J$ with price greater than
$j(a-\epsilon/2)$. Repeat its contraction $\lfloor t/j\rfloor$
times, using any nonzero contraction for the remainder. The latter
has nonnegative price, so $N=J+\lceil 2K_0J/\epsilon\rceil$
suffices.
\end{proof}

\begin{corollary}\label{cor:dlarge-q}
The threshold $q_0(r,\chi)$ in Theorem~\ref{th:dlarge} can be
replaced by one computable function $q_0(r)$.
\end{corollary}

\begin{proof}
Compute the maximum $N_r$ of the preceding bounds with
$\epsilon=1/n$ over $2\le n\le r^2$ and all choices of distinct
marked grid vertices for the attached terminals. Take
$q_0(r)=2^{N_r+r^8}$. In the proof of
Proposition~\ref{prop:dlarge-price} we now have
$H(T_t)\ge(n-1/n)t$. By \cite[Theorem~7.1]{H}, with at most
$2^n$ layouts, $M\le C\sqrt n$. Also $\delta(S)\le 2n$ and
$D=a n/\sqrt{\ln(2n)}$. Choose
$\tau=D/(2nM^2)$. The final price comparison gives
\[
       \frac{\log R}{t}\ge \frac34D-
             \frac{1/n+2n^2/t}{\tau}\ge \frac12D
\]
for all sufficiently large $r$, since $\tau D\ge c/\ln(2n)$ and
$t\ge r^8$. The remaining logarithmic overhead is negligible.
\end{proof}

The proof gives a modulus for approximating the elimination
minimum by the best contraction price. It does not evaluate an
unspecified spectral point or compute asymptotic rank or circuit
size, questions discussed in \cite[Problems~8.5--8.6]{Z}.

\section{Doubling with a bound on coefficient growth}
\label{sec:front}

We return to binary grids and, more generally, to arbitrary $q$.
Over $\C$ give homogeneous polynomials the Euclidean norm of their
ordinary monomial coefficients. In particular $\|Z\|=q^{e/2}$.
A \emph{balanced product} is $PQ$ with $P,Q$ homogeneous of
complementary degrees between $d/3$ and $2d/3$, inclusive. No
condition is imposed on the sets of variables they use.

\begin{theorem}[Exact cost]\label{th:atomic}
For $r,q\ge2$,
\begin{equation}\label{eq:atomic}
  \min_{Z=\sum_iP_i Q_i} A(P,Q)
 =q^{(e+r)/2},
\end{equation}
where $A(P,Q)=\sum_i\|P_i\|\|Q_i\|$ and the minimum ranges over
balanced products. More generally,
$\|F-Z\|\le\delta\|Z\|$ and $F=\sum_i P_iQ_i$ imply
$A(P,Q)\ge(1-\delta)q^{(e+r)/2}$.
\end{theorem}
\begin{proof}
For each balanced degree $k$ use the matrix indexed by ordinary
monomials $a,b$ of degrees $k,d-k$, with entry $[ab]Z$, the
coefficient of $ab$. Its pairing with the coefficient vectors of
$P,Q$ computes the pairing of $PQ$ with $Z$. Nonzero rows use
distinct vertices in some $U$ of size $k$, and the corresponding
columns use precisely the complementary vertices. Thus the matrix
is a direct sum over $U$, apart from zero rows and columns.

Across each $U$ the boundary labels must agree. For every choice
of these labels the block is an all-ones matrix of size
$q^{|E(U)|}\times q^{|E(U^c)|}$ after deleting inconsistent
indices, where $E(U)$ consists of the edges inside $U$. Its
nonzero singular value is $q^{(e-|\partial U|)/2}$. Every balanced
$U$ has $|\partial U|\ge r$. Indeed, a full and an empty row force
at least one transition per column. All rows partial give at least
one per row. In the remaining case complement if necessary to
obtain an empty row and no full row. If $m$ rows and $n$ columns
are occupied they are all partial, and $m+n\ge2\sqrt{mn}\ge2r/\sqrt3$.
Therefore
\[
            |\langle Z,PQ\rangle|\le
            q^{(e-r)/2}\|P\|\|Q\|.
\]
Summing proves the lower bounds. For equality fix the labels on
the interface after $\lfloor r/2\rfloor$ rows. The $q^r$ products
of the two corresponding partial state sums each have norm product
$q^{(e-r)/2}$.
\end{proof}

\subsection{The coefficient cost of a circuit}

Apply Lemma~\ref{lem:front} at the output degree $d$. For its
list of $S$ products define
\[
       K^2=\frac{\sum_{i=1}^S\|P_i\|^2\|Q_i\|^2}{q^e}.
\]
Inverse rescaling of the factors leaves $K$ unchanged. It measures
a specific perturbation. Let $\epsilon_i$ be independent uniform
unit complex numbers, and for each $i$ let $\omega_i$ be a vector
of such numbers, independently sampled for every variable and
every $i$. With coordinatewise multiplication of arguments,
\[
 \E\left\|\sum_i\epsilon_i P_i(\omega_i X)Q_i(X)\right\|^2
               =K^2\|Z\|^2 .
\]
The $\epsilon_i$ remove cross terms between products. Within
a product, distinct monomials of $P_i$ have orthogonal characters
of $\omega_i$, and multiplication by a fixed monomial preserves
coefficient norm.

\begin{theorem}[Circuit tradeoff and doubling]\label{th:stable}
For a size-$s$ circuit whose degree-$d$ component is $F$ with
$\|F-Z\|\le\delta\|Z\|$, $0\le\delta<1$, one has
\begin{equation}\label{eq:trade}
                 s(d+1) K^2\ge(1-\delta)^2 q^r.
\end{equation}
For $L\ge1$ define $B_L(r,q)$ as the least size for coefficientwise
approximation over $\C$ with $\limsup K\le L$. One may choose ties
in the decomposition. Then
\begin{equation}\label{eq:stable}
       \frac{q^r}{(r^2+1)L^2}\le B_L(r,q)
                           \le C r^2 q^{r+3} .
\end{equation}
Consequently if $1\le L(r,2)\le r^a$ and
$f_L(r)=\log(1+B_{L(r,2)}(r,2))$, then
\[
                  f_L(2r)\ge 2 f_L(r)-O_a(\log r).
\]
\end{theorem}
\begin{proof}
Cauchy--Schwarz gives
$A(P,Q)\le\sqrt S K\|Z\|$. Use Theorem~\ref{th:atomic} and
$S\le s(d+1)$, then pass to a limit. For the upper bound use the
row algorithm, storing homogeneous partial sums. Each transition
multiplies a partial sum by a single vertex variable and adds the
results leading to the same new state. All coefficients are
nonnegative, including those of the backward multipliers. Thus
\[
 \sum_i\|P_i\|^2\|Q_i\|^2\le
 \sum_i\|P_iQ_i\|^2\le\|Z\|^2.
\]
The first inequality expands a convolution of nonnegative
coefficients and the second expands their sum. This proves the
upper bound with $K\le1$. For binary labels
$f_L(r)=r+O_a(\log r)$, giving the last assertion.
\end{proof}

\head{Scope}
Every complex circuit of size $2^{o(r)}$ computing the binary
grid to relative error bounded away from one would have
$K\ge2^{r/2-o(r)}$ at every such decomposition. The condition in
Theorem~\ref{th:stable} concerns the size of intermediate
coefficient vectors. It does not follow from a bound on the number
of gates. A polynomial bound on $K$ for a polynomial-size
simulation of optimal circuits would suffice for the exponential
lower bound. It would take more care to obtain doubling for the
original size measure from such a simulation.

\subsection{An algebraic symmetry condition over arbitrary fields}

There is also a version that uses no norm. At the two ends of
each edge act on its label by $g$ and $g^{-\mathsf T}$,
respectively, for $g\in\mathrm{GL}_q(\overline F)$. This induces
linear substitutions on the vertex tables and fixes $Z$. Allow
the edge actions independently and denote their product group by
$\mathcal G$. For the stopped homogeneous gate values $P_i$ in
Lemma~\ref{lem:front}, set
\[
        W=\operatorname{span}_{\overline F}
                  \{g P_i:g\in\mathcal G,\ 1\le i\le S\}.
\]

\begin{proposition}\label{prop:gauge}
If the degree-$d$ component has a nonzero coefficient at any
monomial of $Z$, then $\dim W\ge q^r$. In particular, if the
stopped gate span is invariant, the size is at least $q^r/(d+1)$.
The latter estimate persists on the Zariski closure of circuits
satisfying the invariance condition.
\end{proposition}
\begin{proof}
Choose one contributing $P_iQ_i$ and a contributing monomial of
$P_i$. It uses precisely one variable at each vertex of a balanced
set $U$. Project to this vertex component and fix every interior
half-edge coordinate to its value in the monomial. The resulting
linear map on polynomials intertwines the action of the boundary
edge groups with the action on the tensor product of
$|\partial U|$ copies of the defining representation or its dual.
The image of $P_i$ is nonzero. Its orbit spans this entire product
space. Indeed the linear span of the invertible matrices contains
every matrix unit over the infinite field $\overline F$, by
subtracting suitable scalar shifts, and the same holds in the dual.
Thus $\dim W\ge q^{|\partial U|}$. In the invariant case
$\dim W\le S\le s(d+1)$. Below the size threshold every coefficient
on the support of $Z$ is zero, a closed condition.
\end{proof}

The row algorithm has invariant stopped span when the states for
a fixed processed prefix are taken together. All boundary
assignments are stored, and the group acts linearly on these
assignments while the interior pairs are invariant. The conclusion
for general circuits would require control on how much the orbit
enlarges the span.

\subsection{Triangular changes of basis and loss of rank}
\label{sec:dborel}

In Proposition~\ref{prop:gauge} one may use only invertible upper
triangular changes of basis, at a constant loss in the exponent.
A triangular-invariant space can always be reached by taking a
limit. We quantify how much rank must then be lost if the original
circuit was small.

Orient horizontal edges alternately by row and vertical edges
alternately by column. For $A\subseteq V$ the difference between
the numbers of outgoing and incoming edges is the sum of the
divergences on $A$. Interior divergences vanish. On each of the
four sides the contribution is an alternating sum of the indicators
of $A$, counting both contributions at corners. Its absolute value
is at most one plus half the number of transitions on that side,
by breaking the ones into runs. Thus the number of incoming edges
is at least $|\partial A|/4-2$. In particular this is at least
$r/4-2$ when both sides of the cut have size at least $d/4$,
by the perimeter proof of Theorem~\ref{th:atomic}.

On each edge choose the label $q$ if the head carries the defining
representation and $1$ if it carries the dual. Suppose a polynomial
has a monomial using one variable per vertex of $A$ and no other
variables, with these labels on $h$ incoming edges. Its triangular
orbit spans dimension at least $q^h$. Indeed, project to the vertex
component for $A$ and fix every half-edge coordinate except those
$h$ coordinates as in that monomial. The projection intertwines
the selected edge groups. Their diagonal matrices separate all
basis vectors by distinct characters, so the projected orbit span
contains the indicated basis vector. Upper triangular matrices
send the last defining vector, or the first dual vector, to a
spanning family. This proves the claim. Applying it to a monomial
contributing to the indicated labeling of $Z$ gives the bound
$q^{r/4-2}/(d+1)$ for circuits with triangular-invariant stopped
span, including their border by closedness of coefficient vanishing.

\head{The multiplication map}
Work over $\overline F$. Fix $0\le l\le r/32$ mutually nonadjacent
interior vertices, for sufficiently large $r$. Delete these tables
and let $S$ be the polynomial ring in the remaining ones. For a
degree-$d$ component $F_0=\sum_i P_iQ_i$ from Lemma~\ref{lem:front},
form a graded space $W\subset S$ from both lists of factors.
Take derivatives once in each member of any subset of at most $l/2$
deleted tables, choosing one variable per table, then set the
deleted variables to zero. Span all the resulting forms, including
the empty choice. Given circuit size at most $s$, we have
\begin{equation}\label{eq:dborel-dim}
   \dim W\le 2s(d+1)\sum_{j\le l/2}\binom lj q^{4j}
             \le 2s(d+1)q^{3l}.
\end{equation}
Put $m=d-l$ and record the image $I$ and rank $b$ of
\[
  \mu_W:\bigoplus_j W_j\otimes S_{m-j}\longrightarrow S_m,\qquad
                  P\otimes Q\longmapsto PQ .
\]
For each choice $\alpha$ of one variable in every deleted table
let $\partial_\alpha$ denote their mixed derivative followed by
setting the deleted variables to zero. Then $\partial_\alpha F_0$
lies in $I$. Indeed one factor in every Leibniz term receives at
most $l/2$ derivatives.

\begin{theorem}\label{th:dborel}
Suppose $B(r,q)\le s$. Record $(W,I)$ for approximants as above,
fixing the graded dimensions and $b$ on a stratum whose output
closure contains $Z$. Take any joint limit over $Z$, then any
limit $(W_*,I_*)$ under triangular changes on the surviving edges
with $W_*$ triangular-invariant. Such limits exist. If
\[
                      \dim W<q^{r/4-2-4l},
\]
then
\begin{equation}\label{eq:dborel-rank}
            b-\operatorname{rank}\mu_{W_*}\ge q^{4l}.
\end{equation}
For an exact circuit the initial limit over $Z$ can be omitted.
\end{theorem}

\begin{proof}
There are finitely many dimension choices. For the chosen stratum
take the closure of the triples $(F_0,W,I)$, recording subspaces
in Grassmannians. Projectivity makes the projection to the first
coordinate closed. In the fiber over $Z$ we retain
$\operatorname{im}\mu_W\subseteq I$ and
$\partial_\alpha Z\in I$ by closed incidence. These inclusions
persist under the indicated changes and limits, since every
$\partial_\alpha Z$ is fixed by the surviving edge groups.

For existence of an invariant limit, one can use the elementary
triangular case of the Borel fixed point theorem. Process the
one-parameter groups $1+tE_{ij}$ for $i<j$ in decreasing order
of $j-i$, then the diagonal coordinate groups. Each normalizes
the subgroup already processed, by matrix multiplication.
At each step take the limit at infinity in projective coordinates.
The leading coefficients of the Pl\"ucker coordinates give the
limit. Translating $t$ by a constant, or scaling it for a diagonal
group, preserves that projective limit. Thus the new group fixes
the point and all earlier invariances persist.

The $q^{4l}$ choices of $\alpha$ specify arbitrary labels on the
deleted edges. In $\partial_\alpha Z$ choose the monomial with
the prescribed head labels above on all surviving edges. Its
coefficient is one and it occurs in no other derivative, since
each deleted edge has a surviving endpoint. Hence projection onto
these $q^{4l}$ monomials has full rank on $I_*$.

The same projection vanishes on $\operatorname{im}\mu_{W_*}$.
Otherwise some form in $W_*$ has a monomial dividing one of the
chosen monomials. Its vertex set $A$ has size between $d/3-l/2$
and $2d/3$ by the construction of $W$. At least $r/4-2-4l$
incoming edges survive. The triangular orbit estimate contradicts
the dimension hypothesis. This proves \eqref{eq:dborel-rank}.
\end{proof}

For example, set $l=\lfloor(r-8)/32\rfloor$. If the loss of rank
in one such degeneration is at most $L\dim W$, with $L\ge1$,
then \eqref{eq:dborel-dim} and Theorem~\ref{th:dborel} give
\[
                        s\ge \frac{q^l}{2L(d+1)} .
\]
For subexponential binary circuits the necessary loss would thus
be exponentially larger than the dimension of the generating
space. Controlling this loss is an additional condition.

\subsection{The cost of using fewer products}
\label{sec:atomic-stability}

Work over $\mathbb C$. A straight cut separates the first $j$ rows
or columns from the rest. We consider it only when it is balanced.
The interfaces of the distinct unordered straight cuts are disjoint
sets of edges, each of size $r$.

\begin{theorem}[Size at minimum cost]\label{th:atomic-size}
Among exact representations $Z=\sum_{i=1}^S P_i Q_i$ by balanced
homogeneous products with $A(P,Q)=q^{(e+r)/2}$, the minimum of $S$
is exactly $q^r$.
\end{theorem}
\begin{proof}
A straight cut gives the upper bound. For the converse, discard zero
products. Equality in the coefficient norm estimate forces each
factor to be a sum of squarefree vertex components supported on
balanced sets $U$ with $|\partial U|=r$. Each such component lies
in the span of the partial sums $h_{U,a}$, one for each assignment
$a$ of labels to $\partial U$, obtained by summing over the edges
internal to $U$. Indeed these are precisely the maximizing singular
spaces of the corresponding blocks.

Every such cut is straight. If there are a full and an empty row,
all $r$ crossings must be vertical, hence the rows are constant and
there is one transition. If all rows are partial, there is one
crossing per row and none between rows. Otherwise, after complementing
if necessary, the set has an empty row and no full row. If it occupies
$m$ rows and $n$ columns, then $m+n\le r$ and
$|U|\le mn\le r^2/4$, a contradiction.

Retain the component of degree one at every vertex and group products
by unordered cut. For a straight interface $J=\partial U$ the contribution
has the form $h_U^{\mathsf T} C_J h_{U^c}$. In edge coordinates this
is $C_J$ tensored with identity matrices on all edges outside $J$.
Their sum is the identity on all edges. Since the interfaces are
disjoint, contracting every edge outside $J$ by normalized trace
shows that $C_J$ is scalar. Fix one with $C_J=\lambda I\ne0$.

If $|U|\ne d/2$, each product contributes at most one rank to $C_J$.
For $|U|=d/2$, replace the components on $U$ and $U^c$ in each factor
by the corresponding linear forms in formal vectors $u$ and $v$,
respectively, and discard all other components. The mixed part of
the resulting sum of products is $\lambda u^{\mathsf T}v$. Its pure
$u$ part vanishes after substituting $u=h_U$, since only two components
on $U$ can contribute to degree two there and zero elsewhere.
There are no quadratic relations among the entries of $h_U$.
Indeed any vector supported on two boundary words can be realized.
Fix all internal labels except those on the path through the boundary
vertices of the strip. Use two labels on that path to transmit a
common choice of word, enforcing equality at each intermediate
vertex and prescribing the corresponding boundary letter at every
vertex. Put the desired two coefficients at the first vertex.
Testing on these vectors determines every quadratic coefficient.
The same reasoning applies to $v$. Thus the formal quadratic is
$\lambda u^{\mathsf T}v$, of symmetric matrix rank $2q^r$.
Each product has symmetric rank at most two.
\end{proof}

\begin{theorem}[Stability]\label{th:atomic-stability}
Let $r\ge 27$ and $F=\sum_{i=1}^S P_iQ_i$ be a sum of balanced
homogeneous products. With $\eta=\|F-Z\|/q^{e/2}$ one has
\begin{equation}\label{eq:atomic-stability}
 \frac{A(P,Q)}{q^{(e+r)/2}}
 \ \ge\
 \frac{1-4S/q^r-\eta}{q^{-1/2}+\sqrt{8S/q^r}} .
\end{equation}
In particular, for $S=o(q^{r-1})$ and $\eta=o(1)$ the cost is at
least $(1-o(1))q^{(e+r+1)/2}$.
\end{theorem}
\begin{proof}
Write $y$ for the unit coefficient tensor of $Z/q^{e/2}$,
a product of pairs $I_q/\sqrt q$ over the edges. Retain the component
of $F$ of degree one at every vertex. The resulting tensor is a sum
of products across balanced cuts whose total cost is at most $A(P,Q)$
by Cauchy--Schwarz over complementary vertex sets in each product.
Here and below we use the operator norm of the matrix of a tensor
across a cut to bound its pairing with products on that cut.

\smallskip\noindent\textit{Removing the straight contributions.}
At each straight interface $J$ contract the two sides of every
product assigned to that cut against all its internal pairs
$I_q/\sqrt q$. Let $\Pi_J$ be the orthogonal projection killing the
span of the resulting first-side vectors and acting as the identity
on the orthogonal complement. Orient the two indices of each pair
on $J$ in the same order as the sides. The tensor obtained by replacing
$I_{q^r}/q^{r/2}$ on $J$ by $\Pi_J/q^{r/2}$ in $y$ pairs to zero
with all products assigned to this cut.

Let $T_H$ be obtained by making these replacements on all horizontal
interfaces (between rows), and $T_V$ the analogous tensor for vertical
interfaces. Write $a=\|T_H-y\|^2$ and $b=\|T_V-y\|^2$. By orthogonality,
$a=1-\prod_{J\text{ horizontal}}(\operatorname{rank}\Pi_J/q^r)$,
and similarly for $b$. Each $P_i$ has a fixed degree, so at most four
sets supporting its components are sides of balanced straight cuts.
Consequently
\[
 a+b\le q^{-r}\sum_J \operatorname{rank}(I-\Pi_J)\le 4S/q^r .
\]
The test tensor $T=T_H+T_V-y$ satisfies
$\langle T,y\rangle=1-a-b$ and
$\|T\|^2=1-a-b+2ab\le1$, since the two groups of interfaces use
disjoint edges.

\smallskip\noindent\textit{Bounds across an arbitrary cut.}
For a balanced $U$, let $h$ and $v$ count the horizontal and
vertical edges of $\partial U$, and let $f_i$ count the vertices of
$U$ in row $i$. Denote the operator norm across $U$ by
$\|\cdot\|_{U}$. We claim
\begin{equation}\label{eq:atomic-ops}
 \|T_H-y\|_{U}\le\sqrt a\,q^{-h/2},
 \qquad
 \|T_H\|_{U}\le
 q^{-(h+\sum_{i=1}^{r-1}|f_{i+1}-f_i|)/2}.
\end{equation}
The first bound factors out all unchanged horizontal pairs and
uses the coefficient norm on the remaining tensor. For the second,
consider the $r$ edges between two consecutive rows. Let $k$ cross
the cut, with $s$ crossing in the less frequent orientation.
Before normalization the projection, or the unchanged identity,
has operator norm at most one. Choose the overall orientation
agreeing with the majority. The $r-k$ edges with both endpoints on
one side each cost a factor at most $\sqrt q$ when moving one index
of the matrix to the opposite side. Indeed stacking $q$ blocks
vertically or horizontally increases the maximum block norm by
at most $\sqrt q$. Each reversed crossing moves two indices.
After normalization the bound is $q^{-k/2+s}$, with
$k-2s=|f_{i+1}-f_i|$. Multiplying proves \eqref{eq:atomic-ops}.
The column versions follow by symmetry.

\smallskip\noindent\textit{Combining the two directions.}
We bound the pairing with each unit product assigned to $U$ by
\[
             q^{-r/2}\bigl(q^{-1/2}+\sqrt a+\sqrt b\bigr).
\]
If there are a full and an empty row then $v\ge r$, so
$T_V-y$ contributes at most $\sqrt b\,q^{-r/2}$. The row variation
is at least $r$, hence $T_H$ suffices for the remaining estimate
when $h\ge1$. When $h=0$ the variation is either at least $2r$
or the cut is straight. In the straight case the replacement on
its own interface annihilates the assigned products. All other
horizontal interfaces are internal to the sides. The difference
caused by those other replacements has operator norm at most
$\sqrt a\,q^{-r/2}$, by factoring out the interface projection
and taking the coefficient norm on the remaining edges. The same
argument works for a full and an empty column.

In the remaining cases, if all rows are partial use
$\|T_H-y\|_U\le\sqrt a\,q^{-r/2}$. Otherwise, complementing if
necessary, there is an empty row and no full row. With $m$ occupied
rows and maximum occupancy $n$ we have
$h+\sum_i|f_{i+1}-f_i|\ge m+n\ge 2r/\sqrt3$ by balance.
Thus $\|T_H\|_U\le q^{-r/\sqrt3}$. Apply the corresponding alternative
to the columns. If both directions are all partial then
$\|y\|_U\le q^{-r}$. If neither is all partial then
$\|y\|_U\le q^{-r/\sqrt3}$, since $v$ dominates the row variation.
In the mixed case write $T$ as one difference plus the other tensor.
The asserted bound follows from $3q^{-r/\sqrt3}\le q^{-(r+1)/2}$
for $r\ge27$.

Pairing with the retained component of $F$ now gives
\[
 (1-a-b-\eta)q^{e/2}\le
 q^{-r/2}\bigl(q^{-1/2}+\sqrt a+\sqrt b\bigr)A(P,Q).
\]
This proves \eqref{eq:atomic-stability}.
\end{proof}

\begin{corollary}[Near equality]\label{cor:atomic-near}
As $r\to\infty$, allow $q$ to vary. If $\eta=o(1)$ and
$A(P,Q)\le(1+o(1))q^{(e+r)/2}$, then
\[
 S\ge
 \begin{cases}
 (1-o(1))q^r & \text{if $r$ is odd},\\
 (1/2-o(1))q^r & \text{if $r$ is even}.
 \end{cases}
\]
The first bound also holds when no product has two factors of
degree $d/2$.
\end{corollary}
\begin{proof}
Use the preceding proof and assume $S\le q^r$. Write the retained
tensor of $F/q^{e/2}$ as $q^{r/2}\sum_j c_j u_j\otimes v_j$
with unit factors, $c_j\ge0$ and $\sum_j c_j\le1+o(1)$.
The scores $t_j=q^{r/2}\operatorname{Re}\langle y,u_j\otimes v_j\rangle$
satisfy $t_j\le1$ and $\sum_j c_jt_j\ge1-\eta$. Thus
$\sum_j c_j(1-t_j)=o(1)$. Off straight cuts $t_j\le1/\sqrt2$,
so their total weight is $o(1)$. On a straight cut project both
factors onto the partial-sum spaces used in Theorem~\ref{th:atomic-size}.
Each projected norm is at least $t_j$, so each change of vector has
norm at most $\sqrt{2(1-t_j)}$. By Cauchy--Schwarz the weighted sum
of the changes is $o(1)$.

Write $m_H,m_V$ for the weights on the two straight orientations,
so $m_H+m_V=1+o(1)$. Pair with $T_H$. Its operator norm on every
balanced cut is at most $q^{-r/2}$ by \eqref{eq:atomic-ops} and
the row cases above. Thus discarding the other cuts and projecting
the factors costs $o(1)$. On horizontal cuts the projected products
pair to zero by construction. On vertical cuts the altered edges
are internal to the sides, so pairing with the projected products
equals pairing with $y$ times $1-a$. Taking real parts gives
$1-a=(1-a)m_V+o(1)$, hence $(1-a)m_H=o(1)$.
Likewise $(1-b)m_V=o(1)$.

Consequently $\min(1-a,1-b)=o(1)$. Put
$\rho_J=\operatorname{rank}(I-\Pi_J)/q^r$.
Since $\prod_J(1-\rho_J)=o(1)$ and $\sum_J\rho_J\le4$,
some $\rho_J$ is $1-o(1)$. Indeed if $\rho_J\le1-\delta$
throughout, the product is at least $\exp(-4/\delta)$.
Each original product contributes at most one first-side vector
at this interface, except when both degrees are $d/2$, when it
contributes at most two. This gives the bounds.
\end{proof}

\section{A growing cost penalty for short sums}
\label{sec:bands}

Theorem~\ref{th:atomic-size} counts the products needed to attain
minimum cost. We now quantify how much that cost increases for
shorter sums. Write $\mathcal M$ for projection onto the monomials
of degree one at each vertex.

\begin{theorem}[A cost penalty for short sums]\label{th:bands}
Work over $\C$ and let $r$ be sufficiently large, $q\ge2$. Put
\[
  \delta=10^{-4}\min\{1,\ln q/\ln r\}.
\]
Suppose $F=\sum_{i=1}^S P_i Q_i$ is a sum of balanced homogeneous
products with $1\le S\le q^{r/200}$. The factor degrees may vary
arbitrarily within the balanced range. For
$\eta=\|\mathcal M F-Z\|/q^{e/2}$ one has
\begin{equation}\label{eq:bands}
 \boxed{\qquad
 \frac{A(P,Q)}{q^{(e+r)/2}}
 \ \ge\ \frac{1-\eta-o(1)}{12}\,q^{\delta r/802}.
 \qquad}
\end{equation}
The error is uniform in $q$. The estimate also holds with
$\eta=\|F-Z\|/q^{e/2}$.
\end{theorem}

For $\eta\le1/2$ the penalty over minimum cost is at least
$2^{\Omega(r/\ln r)}$ for $q=2$ and $q^{\Omega(r)}$ for $q\ge r$.
The proof occupies the rest of this section.

\head{Strategy}
A cut of nearly minimum length crosses the square in a narrow
window. We use two overlapping bands, so each window fits in at
least one band. A projection there must annihilate the product
even while the indices in the opposite band are free. To limit
the dimension that this costs, we first average the input over
changes of basis that fix the grid tensor. On internal edges
this suppresses components involving many traceless matrices.
On crossing edges the same average admits a short expansion up
to a small error. Both estimates will be needed.

\subsection{Operators on vertical edges}

Let $y$ again denote the product of the normalized pairs
$I_q/\sqrt q$ on all edges. Retain the component of $F$ of
degree one at every vertex. Across each unordered balanced cut
$U\mid U^c$ this gives at most $2S$ products $p\otimes z$,
including the two possible assignments of the factors. Over all
cuts the sum of $\|p\|\,\|z\|$ is at most $A(P,Q)$ by
Cauchy--Schwarz.

Call these tensor products the \emph{assigned products} of the
cut. Zero products may be ignored.

Orient vertical edges downwards. For any collection $D$ of such
edges set $\mathcal H_D=(\mathbb C^q)^{\otimes D}$ and
$N_D=q^{|D|}$. For an operator $M$ on this space let $Y_D(M)$
be obtained from $y$ by replacing the pairs on $D$ by the entries
of $M/\sqrt{N_D}$. The upper terminals are row indices and the
lower terminals are column indices. Write
\[
 \tau_D(M)=\frac{\operatorname{Tr} M}{N_D},\qquad
 |M|_2=\tau_D(M^*M)^{1/2}.
\]
Thus $\|Y_D(M)\|=|M|_2$. We extend operators by identities
without further notation. These extensions preserve both norms
$|\cdot|_2$ and $\|\cdot\|_{\rm op}$ and give the same tensor.

For a cut $U$ write $K_D$ for the number of crossing edges
outside $D$, and $\nu_D$ for the number of edges of $D$ leaving
$U$ minus the number entering $U$. For the operator norm of the
flattening across $U$, we have
\begin{equation}\label{eq:band-op}
 \|Y_D(M)\|_U\le
 \min\left\{|M|_2 q^{-K_D/2},\
   \|M\|_{\rm op} q^{-(K_D+|\nu_D|)/2}\right\}.
\end{equation}
Indeed, factor out the untouched crossing pairs. The first bound
uses the coefficient norm on $D$. For the second, interchange
the sides if necessary to have $\nu_D\ge0$. If $k_D$ edges of
$D$ cross and $s$ enter $U$, passing to the cut flattening moves
$|D|-k_D+2s$ indices to the opposite side of $M$. Each move
increases the norm by at most $\sqrt q$, by stacking $q$ blocks
whose norms are at most the initial norm. Including normalization
gives the claimed factor since $k_D-2s=\nu_D$.

\subsection{The cuts close to minimum length}

Write $h,v$ for the horizontal and vertical crossing counts,
$k=h+v$. Call a balanced cut short if $k\le(1+\delta)r$.
Every short cut has a full and an empty row, or a full and an
empty column. To see this, if every row and column is partial
then $k\ge 2r$. Otherwise, after transposition and complementation
if necessary, there is an empty row. If there is no full row, the
number of occupied rows is at most $h$ and the number of occupied
columns at most $v$, giving $|U|\le hv\le k^2/4<r^2/3$.

Call short cuts having a full and an empty row horizontal cuts.
Then $v\ge r$ and $h\le\delta r$. Full and empty rows cannot
alternate, since two transitions would give $v\ge2r$. Orient the
cut so the full rows precede the empty ones. From the last full
row to the first empty row is a window of at most $h+1$ interfaces,
containing at least one downward crossing in every column. There
are at most $\delta r$ crossings left after selecting one such
edge in each column. By balance and the bound of $h$ on the number
of partial rows, both ends of this window lie between
$(1/3-\delta)r-1$ and $(2/3+\delta)r+1$.

Some column has exactly one crossing. Its position and that
crossing, together with all horizontal crossing edges and one
initial bit, determine the cut. In particular the number of
these horizontal cuts is bounded by
\begin{equation}\label{eq:band-count}
  2r^2 \sum_{j\le\delta r}\binom{r^2}{j}\le q^{0.001r}
\end{equation}
for large $r$, uniformly in $q$. Indeed the sum is at most
$(r+1)r^{2\delta r}$ and $\delta\ln r\le10^{-4}\ln q$.

\head{The two bands}
The interface of index $i$ consists of the vertical edges between
rows $i$ and $i+1$. Leave the columns $1,201,401,\ldots$ untouched
by the band operators. In the other columns define the following
sets of vertical edges by their interface indices,
\[
 A:\ 0.315r\le i<0.46r,\qquad
 C:\ 0.46r\le i<0.54r,\qquad
 B:\ 0.54r\le i<0.685r.
\]
Write $AC=A\cup C$, $CB=C\cup B$, $J=A\cup C\cup B$.
A window lies in a band when its interface indices do.
Since the overlap has width $0.08r$ up to rounding and each
window has length at most $\delta r+1$, every short horizontal
window lies in at least one of $AC,CB$. Assign it to one such
band $D$, breaking ties arbitrarily. In particular a window
straddling the boundary between $A$ and $C$ is assigned to $AC$,
even if almost all its crossings occur in $C$. Counting one
selected crossing per column and at most $\delta r$ extra
crossings gives, for large $r$,
\begin{equation}\label{eq:band-geometry}
             K_D\le 0.0052r,\qquad \nu_D\ge0.9948r.
\end{equation}

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=.83cm,y=.42cm,font=\footnotesize]
\fill[jade!12] (0,2) rectangle (4.35,4);
\fill[ink!17] (4.35,2) rectangle (6.75,4);
\fill[jade!12] (6.75,2) rectangle (11.1,4);
\draw[ink] (0,2) rectangle (11.1,4) (4.35,2)--(4.35,4) (6.75,2)--(6.75,4);
\foreach \a/\k in {2.175/A,5.55/C,8.925/B}
 \node at (\a,3) {$\k$};
\foreach \a/\k in {0/.315,4.35/.46,6.75/.54,11.1/.685}
 \node[below] at (\a,2) {$\k r$};
\draw[jade,thick] (0,4.25)--(0,4.8)--(6.75,4.8)--(6.75,4.25);
\node[text=jade,fill=white,inner sep=2pt] at (3.375,4.8) {$L$ on $AC$};
\draw[jade,thick] (4.35,.45)--(4.35,0)--(11.1,0)--(11.1,.45);
\node[text=jade,fill=white,inner sep=2pt] at (7.725,0) {$R$ on $CB$};
\end{tikzpicture}
\caption{Row interfaces indexed from top to bottom. The operator
$E_0$ acts on the overlap $C$. Normalized partial traces on the
two outer intervals control the interaction of $L$ and $R$.}
\label{fig:bands}
\end{figure}

\subsection{Averaging on edges}\label{sec:edgeaverage}

Orient edges downwards or to the right. Use the tail and head as
row and column of a $q\times q$ matrix with Hilbert--Schmidt norm.
On the standard basis indexed by $\Z/q\Z$ let
\[
    W_{ab}e_j=\exp(2\pi\mathrm i bj/q)e_{j+a},
    \qquad  a,b\in\Z/q\Z .
\]
The matrices $W_{ab}/\sqrt q$ form an orthonormal basis, with
$W_{00}/\sqrt q$ the normalized identity. A tensor product of
these basis elements on a set of edges is called a Weyl word.
Its weight is the number of factors with $(a,b)\ne(0,0)$.

\begin{lemma}[One average for all cuts]\label{lem:band-noise}
Put $\beta=2\cdot10^{-5}$. There is a convex average $\Phi$ of
the maps $M\mapsto W_{ab} M W_{ab}^*$ with the following properties.
\begin{enumerate}
\item It fixes the identity and acts diagonally on the Weyl basis.
Every multiplier except that of the identity has modulus at most
$q^{-\beta}$.
\item For $r\le k\le1.0001r$, the average $\Phi^{\otimes k}$ has
an expansion in product conjugations in which at most $q^{0.035r}$
terms carry all but at most $q^{-\beta r/3}$ of the mass.
\end{enumerate}
\end{lemma}

\begin{proof}
Conjugation by $W_{ab}$ multiplies $W_{cd}$ by
$\exp(2\pi\mathrm i(bc-ad)/q)$. For $(c,d)\ne(0,0)$ this character
has mean zero over $a,b$, also for composite $q$. Thus the uniform
average $\Omega$ projects onto the identity direction.

For $\ln q\le400$ take $u=\beta\ln q\le0.008$ and
$\Phi=(1-u)\mathrm{id}+u\Omega$. The nonconstant multiplier is
$1-u\le q^{-\beta}$. In the tensor power let $N$ count the edges
using $\Omega$. Since $\E 2^N=(1+u)^k$,
\[
   \Prb(N>2uk)\le \exp\big(-(2\ln2-1)uk\big)
                       \le q^{-\beta r/3}.
\]
Expanding the uniform averages for $N\le2uk$ uses at most
\[
 \sum_{j\le2uk}\binom kj q^{2j}
 \le (k+1)\exp\big(2uk\ln(\mathrm e/(2u))\big)q^{4uk}
 \le q^{0.035r}
\]
terms. For the last inequality use $k/r\le1.0001$,
$4u\le0.032$ and $2\beta\ln(\mathrm e/(2\beta\ln2))<0.0005$.

For $\ln q>400$ take the empirical average of
$m=\lfloor q^{0.03}\rfloor$ independent uniform conjugations.
The probability that some nonconstant multiplier exceeds
$q^{-\beta}$ in modulus is at most
\[
       4q^2\exp(-m q^{-2\beta}/4)<1.
\]
Indeed, each real or imaginary part is an average of independent
mean-zero variables in $[-1,1]$. For such a variable $V$, convexity
gives $\E e^{tV}\le\cosh t\le e^{t^2/2}$. Apply the exponential
bound to each sign with threshold $q^{-\beta}/\sqrt2$ and take a
union bound. The strict inequality follows from
$q^{0.03-2\beta}/8>2\ln q+\ln4$ in this range. Fix a successful
sample. Its $k$th power uses at most $m^k\le q^{0.035r}$ terms
with no discarded mass.
\end{proof}

Set $\Psi=\Phi^{\otimes E}$, acting once on the two terminals
of each grid edge. Every conjugation acts on the two ends by
$W_{ab}$ and $\overline{W}_{ab}$ separately. Thus $\Psi$ fixes
$y$ and is a contraction in coefficient norm. For every cut it is
a convex average of unitaries acting separately on the two sides.
In particular, for any test tensor $T$,
\begin{equation}\label{eq:band-average}
 |\langle T,\Psi(p\otimes z)\rangle|
            \le\|T\|_U\|p\|\,\|z\|.
\end{equation}

\head{Truncation for a short cut}
Put $w=\lfloor80\delta r\rfloor$ and $\lambda=q^{-\delta r/802}$.
Expand the average on the $k$ crossing edges using
Lemma~\ref{lem:band-noise}. Keep its indicated terms, with their
original weights. For each such term the remaining averages are
internal to the two factors. In each factor expand on its internal
edges in Weyl words, leaving all crossing indices free, and keep
only weights at most $w$. Call the resulting weighted sum of
products $G_U(p,z)$.

On either side the omitted internal component has norm at most
$q^{-\beta(w+1)}$ times the original factor norm, by orthogonality
and the multiplier bound. This is at most $\lambda$ times that
norm since $80\beta>1/802$. Both truncated factors have norm at
most their original norm. Telescoping their product, then adding
the discarded crossing mass $q^{-\beta r/3}\le\lambda$, gives
\begin{equation}\label{eq:band-discard}
 \big|\langle T,\Psi(p\otimes z)-G_U(p,z)\rangle\big|
 \le 3\lambda\,\|T\|_U\,\|p\|\,\|z\|.
\end{equation}
This estimate precedes any fixing of labels. It incurs no factor
for the number of terms because their weights sum to at most one.

Each retained factor is a sum of at most
\begin{equation}\label{eq:band-words}
 \sum_{j\le w}\binom ej(q^2-1)^j
 \le (w+1)(2r^2q^2)^w\le q^{0.033r}
\end{equation}
Weyl words with vector coefficients on the crossing terminals.
Indeed $2w\le0.016r$ and $2w\ln r/\ln q\le0.016r$, while
$w\ln2/\ln q\le0.008r\ln2/\ln r=o(r)$ uniformly.

\subsection{Projections with the opposite indices free}

We construct $X=LE_0R$ on $J$, where $L$ acts on $AC$, $R$ on
$CB$ and $E_0$ on $C$. For each short horizontal cut and each
assigned product $p\otimes z$, we require
\[
             \langle Y_J(X),G_U(p,z)\rangle=0 .
\]
In this subsection we work with one retained product in $G_U(p,z)$.
After contracting the internal pairs outside $J$ and fixing the
labels of the $K_J$ crossings outside $J$, let $W$ be its full
matrix on $J$, with upper terminals as row indices. The pairing is
a sum of multiples of $\operatorname{Tr}(X^*W)$.

\head{Why the full matrix matters}
For a window in $AC$, contraction on $B$ gives a partial trace.
The condition $L\operatorname{Tr}_B W=0$ alone would not justify
$LW=0$. For instance, $W=P\otimes H$ with $H$ a nonzero
traceless matrix has zero partial trace for every $P$, even when
$LP\ne0$. An operator on $CB$ can detect the entries removed by
that contraction. We therefore impose conditions before tracing
over $B$.

\head{The left projection}
Suppose the cut is assigned to $D=AC$. Write the retained factor
on $U$ as
\[
             \sum_{\alpha} W_\alpha^{\mathrm{int}(U)}
                      \otimes a_\alpha .
\]
Here $W_\alpha^{\mathrm{int}(U)}$ is a single Weyl word on the
edges internal to $U$, and $a_\alpha$ is a vector on the $U$
ends of the crossing edges. For each word fix the $U$ ends of
all crossings outside $D$ in all $q^{K_D}$ ways. On $D$ the
remaining matrix $P$ of this factor is the product of its
internal word on $D$ and the remaining crossing array, with
indices put in row and column order. If $a$ edges in $D$ are
internal to $U$ and $k_+,k_-$ leave and enter $U$, then $P$
has $q^{a+k_+}$ rows and $q^{a+k_-}$ columns. Thus
\[
 \operatorname{col}(P)\otimes
  \{\text{all row coordinates on the $U^c$ side of $D$}\}
\]
occupies a fraction at most $q^{-\nu_D}$ of the row space on $D$.

Remove the span of these subspaces for all the indicated words,
labels, retained products and cuts assigned to $AC$. Let
$\Delta_A$ project onto this span and $L=I-\Delta_A$.
Then $LW=0$ for every such $W$. Indeed, fix \emph{both} the row
and the column indices on $B$. Each internal word on $B$ now
contributes only a scalar. The resulting slice on $AC$ is a
linear combination of $P\otimes Q$ up to index permutations,
where $Q$ is supplied by the other factor. Its column space
was removed for every possible $Q$. This also explains why the
word count in \eqref{eq:band-words} enters only once.

\head{The right projection}
For $D=CB$ perform the same construction on $W^*$ using the
factor on $U^c$. In the adjoint, the ratio of row to column
dimensions for that factor is again $q^{\nu_D}$. This gives
$R=I-\Delta_B$ with $WR=0$ even when the indices on $A$ are free.

There are at most $2S$ assigned products per cut, at most
$q^{0.035r}$ retained crossing terms per product, and at most
$q^{0.033r}$ words on the chosen side of each term. By
\eqref{eq:band-count} and \eqref{eq:band-geometry},
\begin{equation}\label{eq:band-outer}
 \tau_{AC}(\Delta_A),\ \tau_{CB}(\Delta_B)
 \le 2S q^{(0.001+0.035+0.033+0.0052-0.9948)r}
 \le q^{-0.91r}.
\end{equation}

For \emph{any} orthogonal projection $E_0$ on $C$ the required
vanishing now follows by cyclicity,
\begin{equation}\label{eq:band-zero}
 \operatorname{Tr}(X^*W)=\operatorname{Tr}(RE_0LW)
             =\operatorname{Tr}(E_0LWR)=0.
\end{equation}
The first trace on the right vanishes when $LW=0$ and the
second when $WR=0$. Neither case requires the window to lie
in both bands.

\head{The middle projection}
The choice of $E_0$ controls the interaction of the outer
projections on longer cuts. Set
\[
  D_A=(\tau_A\otimes\mathrm{id}_C)(\Delta_A),\qquad
  D_B=(\mathrm{id}_C\otimes\tau_B)(\Delta_B).
\]
Take $E_0$ to be the spectral projection of $D_A$ for eigenvalues
less than $q^{-0.11r}$. Positivity and \eqref{eq:band-outer} give
\[
       \tau_C(I-E_0)\le q^{-0.80r},\qquad
       E_0D_AE_0\le q^{-0.11r}I .
\]
Thus $\|X\|_{\rm op}\le1$ and $|X-I|_2\le3q^{-0.40r}$ by
telescoping. Cyclicity and idempotence followed by the two partial
traces give
\begin{equation}\label{eq:band-mixed}
 |\Delta_A E_0\Delta_B|_2^2
  =\tau_C(E_0D_AE_0D_B)
  \le q^{-0.11r}\tau_C(D_B)\le q^{-1.02r}.
\end{equation}

\subsection{Estimates for the averaged input}
Put $T_H=Y_J(X)$. We first record a geometric estimate that
will apply to both short and long cuts.

\head{Cuts with a full row above $J$ and an empty row below it}
Let $v_j$ be the vertical crossing count in column $j$, and
let $I_0$ be the set of untouched columns. Each $v_j\ge1$.
Between the two indicated rows, the signed number of downward
crossings is one in every column. In each column outside $I_0$,
the unsigned count outside $J$ plus the signed count inside
$J$ is therefore at least one. Summing and taking absolute value
of the total signed count if needed gives
\[
   K_J+|\nu_J|\ge r+h+\sum_{j\in I_0}(v_j-1).
\]
Neighboring values of $v_j$ differ by at most twice the number
of horizontal crossings between their columns, since each differing
entry can change at most two vertical comparisons. Group the
columns into intervals starting at the members of $I_0$, each
of length at most $200$. Comparing to the initial value on each
interval gives
\[
 k-r=h+\sum_j(v_j-1)
   \le 401h+200\sum_{j\in I_0}(v_j-1).
\]
Consequently
\begin{equation}\label{eq:band-strong}
 K_J+|\nu_J|\ge r+(k-r)/401,\qquad
 \|T_H\|_U\le q^{-(r+(k-r)/401)/2}
\end{equation}
by \eqref{eq:band-op}.

\head{Short cuts}
For a short horizontal cut, there are a full row above $J$ and
an empty row below it. Indeed the window is inside $J$ in
interface indices, and each exterior side has more than $h$
rows. Thus $\|T_H\|_U\le q^{-r/2}$. Equations
\eqref{eq:band-zero} and \eqref{eq:band-discard} give
\begin{equation}\label{eq:band-short}
 |\langle T_H,\Psi(p\otimes z)\rangle|
       \le 3\lambda q^{-r/2}\|p\|\,\|z\|.
\end{equation}
For a short cut of the other orientation, $h\ge r$ and
$K_J\ge h$, so \eqref{eq:band-op} gives
$\|T_H-y\|_U\le |X-I|_2q^{-r/2}\le q^{-1.01r/2}$ for large $r$.

\head{Long cuts}
Suppose $k>(1+\delta)r$. If $K_{AC},K_{CB}\ge0.10r$ and
$K_C\ge0.21r$, expand
\[
 X-I=-\Delta_A E_0-E_0\Delta_B+(E_0-I)+\Delta_A E_0\Delta_B .
\]
The first three terms are supported on $AC,CB,C$, respectively.
By \eqref{eq:band-op} and \eqref{eq:band-outer}, the first two
contribute at most $q^{-(0.91+0.10)r/2}$ each to the flattening
norm. The third contributes at most $q^{-(0.80+0.21)r/2}$.
Using \eqref{eq:band-mixed} on the last term gives
$\|T_H-y\|_U\le4q^{-1.01r/2}$.

Otherwise let $D$ be a band failing its indicated lower bound.
The rows strictly between its end rows number at most
$0.225r+2$ for $AC,CB$ and at most $0.08r+2$ for $C$.
Since all horizontal crossings are outside $D$, the number of
partial rows is at most $h\le K_D$. Together the indicated
interior rows and all partial rows number less than $r/3$, as
$0.225+0.10<1/3$ and $0.08+0.21<1/3$. Balance forces a full
and an empty row among the exterior rows, including the end
rows. They must be on opposite sides of $D$, since otherwise
there would be at least $r$ vertical crossings outside $D$.
Each exterior side of $J$ has more than $0.30r$ rows, hence
more than $h$. Each therefore has a nonpartial row of the type
forced on that side of $D$. After complementation we may apply
\eqref{eq:band-strong}, giving
$\|T_H\|_U\le \lambda q^{-r/2}$.

\head{Combining the two orientations}
Construct $T_V$ by transposition, using the same edge average
$\Psi$ throughout. Indeed, reflection in the main diagonal carries the
downward orientation to the rightward one and preserves $\Psi$. Put $T=T_H+T_V-y$.
Then $\|T-y\|=o(1)$ uniformly in $q$. On short cuts use
\eqref{eq:band-short} and \eqref{eq:band-average} for the correction
in the other orientation. On a long cut either construction has
norm at most $5\lambda q^{-r/2}$, since $\|y\|_U=q^{-k/2}$ and
$q^{-1.01r/2}\le\lambda q^{-r/2}$. Hence, for all sufficiently
large $r$, every assigned product satisfies
\[
 \left|\left\langle \frac{T}{\|T\|},\Psi(p\otimes z)\right\rangle\right|
       \le 12\lambda q^{-r/2}\|p\|\,\|z\|.
\]
Finally $\Psi$ fixes $Z=q^{e/2}y$ and contracts the error, so
$\|\Psi(\mathcal M F)-Z\|\le\eta q^{e/2}$. Pairing with
$T/\|T\|$ and summing the last bounds gives
\[
 (1-\eta-o(1))q^{e/2}\le 12\lambda q^{-r/2} A(P,Q).
\]
This proves Theorem~\ref{th:bands}.

\section{The alphabet threshold under a support condition}
\label{sec:contour}

We measure how much information can be conveyed by the choice of a
cut. Write $Y$ for the coefficient tensor of $Z_{r,q}$, with one
index for each vertex table. Its support is the set of locally
consistent labelings, meaning that the two copies of each edge
label agree. For $U\subseteq V$ let $\partial U$ be the set of
edges with exactly one endpoint in $U$. In this section we count
each unordered balanced cut just once.

Let $R_+(r,q)$ be the least $R$ such that over the reals
\begin{equation}\label{eq:positive-cut}
 Y=\sum_U\sum_{a=1}^R P_{U,a}\otimes Q_{U,a}
\end{equation}
with nonnegative factors on $U$ and $U^c$, respectively.
Here and below $x_+=\max(x,0)$.
Zero terms are permitted. Over an arbitrary field, we also
consider a relaxation in which each cut contributes an arbitrary
tensor $T_U$ of ordinary matrix rank at most $R$ across that
cut, subject to $\supp T_U\subseteq\supp Y$. We allow Zariski
closure of the sums in this relaxation, retaining the support
condition on each summand before taking the closure.

\begin{theorem}[Sharp transition for the rank allowed on each cut]
\label{th:contour}
Uniformly over integers $q\ge2$ as $r\to\infty$,
\begin{equation}\label{eq:contour-profile}
 \boxed{\quad
 \frac{\ln R_+(r,q)}{r\ln q}
 =\left(1-\frac{r}{q^4\ln q}\right)_++o(1).
 \quad}
\end{equation}
The same formula holds for the relaxation over every field.
For each fixed $0<\eps<1$, if $q^4\ln q\le(1-\eps)r$ then
$R_+(r,q)=1$ for all sufficiently large $r$.
The upper bounds are given by disjoint decompositions with
zero-one factors, valid over the integers and hence over every
field. In particular, even one product per balanced cut suffices
for binary grids of sufficiently large side.
\end{theorem}

\begin{proof}
\head{A covering inequality}
Nonnegativity forces every product in \eqref{eq:positive-cut} to
be supported inside $\supp Y$, and their sum for one cut has rank
at most $R$. For either model, split the rows and columns for a cut
by the labels visible on $\partial U$. The support condition makes
$T_U$ block diagonal in these labels. At most $R$ blocks can be
nonzero, since each nonzero block contributes at least one to
matrix rank. A fixed boundary labeling accounts for a fraction
$q^{-|\partial U|}$ of the support of $Y$. The possible choices
of blocks at all cuts are finite. For each choice the sums lie
in a coordinate subspace supported on the union of the selected
blocks. The finite union of these subspaces is Zariski closed.
Consequently in both models
\begin{equation}\label{eq:contour-cover}
            1\le R\sum_{U} q^{-|\partial U|}.
\end{equation}

\head{Counting contours}
We prove that, for large $r$ and $q\ge 8$,
\begin{equation}\label{eq:contour-est}
 \ln\sum_U q^{-|\partial U|}
 \le -r\ln q+O(r)+(r-2)^2 q^{-4+16/r}
                         +O(r^2q^{-9/2}).
\end{equation}
Use the dual lattice whose vertices are square faces, with an
individual exit edge to a new endpoint at each outer boundary
edge. The dual edges crossing $\partial U$ have even degree at
every square face. Split them into edge-disjoint simple cycles
and simple paths between exits, choosing a decomposition by a fixed
rule. Call each piece a contour and denote its length by $\ell$.
A collection determines $\partial U$, hence the cut up to complement.
Each individual contour is also the boundary of a vertex set.
Indeed the corresponding primal edges meet every unit square in
even parity. The unit squares generate the cycle space modulo two,
as one sees by filling the inside of a simple cycle. Thus the
parity of crossings on a path from a fixed vertex determines a
consistent binary vertex label.

If $\ell<r$, one side of this last cut has at most $\ell^2/4$
vertices. A full and an empty row would force a crossing in every
column, and having all rows partial would force one in every row.
Choose the side with an empty row and no full row. If it has
$a$ nonempty rows and $b$ nonempty columns, all of these are
partial. Hence $a+b\le\ell$ and its size is at most $ab$.
Put $g(\ell)=\min(\ell,\ell^2/r)$. Every balanced cut satisfies
\[
                       \sum_{\rm contours}g(\ell)\ge r .
\]
This is immediate if a contour has length at least $r$. Otherwise
the symmetric difference of the small sides gives $U$ or $U^c$.
Hence $\sum \ell^2/4\ge r^2/3$, as required.

Tilt the weight of each contour to
$z_\ell=q^{-\ell}(q/8)^{g(\ell)}$.
The sum in \eqref{eq:contour-cover} without $R$ is at most
$(8/q)^r\prod_C(1+z_{|C|})$, with the product over all possible
contours. Paths of length $\ell$ have at most $Cr4^\ell$ choices
and cycles at most $Cr^2 4^\ell$, by specifying a start and
successive steps. Since $z_\ell\le8^{-\ell}$, the sum of path
weights is $O(r)$ and the sum of cycle weights for $\ell\ge r/10$
is $O(r^2 2^{-r/10})$. For $5\le\ell<r/10$ use
$z_\ell\le q^{-9\ell/10}$ and sum a geometric series.
There are exactly $(r-2)^2$ cycles of length four, one about each
interior vertex, and none shorter. Using $\ln(1+x)\le x$ proves
\eqref{eq:contour-est}.

\head{An encoding by moving vertices}
We next construct the decomposition. First assume
\begin{equation}\label{eq:contour-window}
          q^4\ln q/r\longrightarrow \rho\in(0,\infty).
\end{equation}
Thus $\ln q\sim (\ln r)/4$. Begin with the cut $H$ consisting of
the first $\lfloor r/2\rfloor$ rows, whose boundary has $r$ edges.
A move toggles a vertex between the two sides. We will move
mutually nonadjacent interior vertices, away from the boundary
of $H$, so each move adds exactly the four edges incident to that
vertex. We call these four edges its star.

Let $h=\lceil(\ln r)^4\rceil$. Prepare $h$ disjoint batches of $M$
candidate vertices each, with
$M=(1-o(1))r^2/h$, such that vertices from distinct batches are
never adjacent. For example, exclude the outermost rows and columns,
the two rows meeting the boundary of $H$, and an extra five rows
near the top. Divide the remaining columns into $h$ strips of equal
integer width separated by a column, dropping any leftovers. Use
the same allowed rows in every strip.
Put
\[
       k=\lfloor M/q^4\rfloor,\qquad
       s=\lceil 4k\log q\rceil .
\]
Here $k=\Theta(r/(\ln r)^3)$ and $s=o(r)$. Reserve $s$ further
vertices as switches in an excluded interior row near the top,
spaced two columns apart and away from every candidate and from
the boundary of $H$.

Each batch offers at least
\[
 N=\left\lfloor\frac{1}{k!}\prod_{j=0}^{k-1}(M-5j)\right\rfloor
\]
independent $k$-subsets, since a chosen vertex rules out at most
five candidates including itself. By Stirling's formula and
$k/M\to0$,
\[
  \ln N\ge k\bigl(\ln(M/k)+1\bigr)
             -O(k^2/M+\ln k)
          \ge 4k\ln q+(1-o(1))k.
\]
Consequently we can encode $4k+u$ symbols in $[q]$ by the choice
of an independent $k$-subset of each batch, where
$u=\lfloor(\ln N)/\ln q\rfloor-4k$ satisfies
\begin{equation}\label{eq:contour-payload}
       hu\ge(1-o(1))\frac{r^2}{q^4\ln q},
       \qquad 4s=o(r).
\end{equation}
Indeed $k/\ln q\to\infty$, so rounding $u$ loses a negligible
fraction. Fix an injective code in each batch and use fixed orders
on vertices and the four edges of each star.

Set $p=\min(r,hu-4s)$, positive for large $r$ in
\eqref{eq:contour-window}. Given a labeling of all edges, read
$p$ prescribed boundary labels of $H$ and all $4s$ switch-star
labels. Pad by fixed symbols to $hu$ symbols and split this word
into $h$ consecutive packets of $u$ symbols each.
\begin{enumerate}
\item In the first batch choose the $k$-subset encoding the
first packet together with $4k$ fixed dummy symbols. Move its
vertices and read the $4k$ labels on their stars.
\item In each subsequent batch choose the $k$-subset encoding
its packet together with the preceding batch's $4k$ star labels.
Move its vertices and read their star labels.
\item Encode the last $4k$ labels by a subset of the $s$ switches
using a fixed injection, possible since $2^s\ge q^{4k}$.
Move just these switches.
\end{enumerate}
The total number of moves is at most $hk+s=O(r\ln r)=o(r^2)$,
so every resulting cut is balanced. The orientation is recovered
from the unchanged top left corner, which lies in $H$. Comparing
the oriented cut with $H$ recovers every chosen subset. Decoding
the subsets recovers every queried label, including the labels of
switches that did not move.

For any cut attained by the procedure, its fiber consists of
exactly the labelings agreeing with these recovered labels.
Indeed any such labeling makes the same choices successively.
Only $r-p$ crossing labels remain free. Fixing those labels as
well makes every constraint local to one side or the other.
In particular the queried stars of unmoved switches are now
fixed internal edges. On each side use the indicator of agreement
with the fixed labels and consistency on all internal edges.
Their product represents the fiber with the additional fixed
crossing labels. The resulting zero-one products are disjoint and
cover $\supp Y$ exactly, with at most $q^{r-p}$ per cut.

\head{The asymptotics}
Under \eqref{eq:contour-window}, equations
\eqref{eq:contour-cover}--\eqref{eq:contour-est} yield the
normalized lower bound $1-1/\rho-o(1)$, since $q^{16/r}=1+o(1)$.
Also $R\ge1$. The construction and \eqref{eq:contour-payload}
give the matching upper bound, with $p=r$ whenever $\rho<1$.
If $q^4\ln q/r\to\infty$, the error in \eqref{eq:contour-est}
is $o(r\ln q)$, by considering $\ln q\le r$ and $\ln q>r$
separately. The cut $H$ alone gives $R\le q^r$.

Finally fix $0<\eps<1$ and let $q_*$ be the largest integer with
$q_*^4\ln q_*\le(1-\eps/2)r$. Then $q_*^4\ln q_*/r\to1-\eps/2$
by the ratio of successive values. The one-product construction
at $q_*$ restricts to every $q\le q_*$ by retaining only the first
$q$ labels on each edge. This proves the claimed exact assertion
and also handles sequences with ratio tending to zero. Since
every sequence of ratios has a subsequence converging in
$[0,\infty]$, the asymptotic formula is uniform.
\end{proof}

The proof separates two kinds of information. The choice of cut
can record labels that would otherwise have to pass across a rank
factorization. On a binary grid it can record all of them. The
support hypothesis is essential to the covering argument. Over a
field, arbitrary summands can cancel outside the support of $Y$.

\subsection{How many edge constraints can a summand violate?}

For an assignment of separate labels to the two ends of each edge,
a crossing error for $U$ is an edge of $\partial U$ with unequal
labels. Let $R_h$ be the least common rank bound on the summands
$T_U$ over any field in the preceding closure model when each
$T_U$ is supported on assignments with at most $h$ crossing errors.
There is no constraint on the errors within either side. Here $h$
is a nonnegative integer. The support restriction is imposed on
the entire summand associated with a cut, so cancellation is
permitted inside any rank factorization.

\begin{proposition}\label{prop:contour-errors}
Write $m_U=|\partial U|$ and
$V_q(m,h)=\sum_{j=0}^{\min(h,m)}\binom mj(q-1)^j$. Then
\begin{equation}\label{eq:error-cover}
          1\le R_h\sum_U q^{-m_U} V_q(m_U,h).
\end{equation}
For each cut one may replace $V_q(m_U,h)$ by the smaller of
itself and $Q^{\min(h,m_U)}$ for any prime power
$Q\ge\max(q,m_U)$. In particular, if $q$ is a prime power and
$q\ge 2r(r-1)$, then
\[
              1\le R_h q^h \sum_U q^{-m_U}.
\]
Whenever $h=o(r)$ the profile \eqref{eq:contour-profile} holds
unchanged for $R_h$, uniformly over the coefficient field.
\end{proposition}
\begin{proof}
For one cut, let $S$ consist of the boundary words of length $m_U$
appearing in at least one nonzero entry of $T_U$ that is consistent
on every edge. For each word choose one such entry. Any subfamily
with pairwise Hamming distances greater than $h$ gives a nonsingular
diagonal minor. Indeed, the row of one chosen entry and the column
of another have more than $h$ crossing errors. Greedily choosing
words and deleting their radius-$h$ balls thus gives
$|S|\le R_h V_q(m_U,h)$. The finite union of coordinate subspaces
argument in \eqref{eq:contour-cover}, applied just to the entries
on $\supp Y$, proves \eqref{eq:error-cover} also on the closure.

For the other estimate, inject the alphabet into the field
$\mathbb F_Q$ and choose distinct $a_1,\ldots,a_{m_U}$ there.
Give a word $z$ the color
\[
 \left(\sum_{j=1}^{m_U}a_j^i z_j\right)_{0\le i<\min(h,m_U)} .
\]
Two distinct words of the same color differ at more than $h$
positions, since the first $b$ equations on a difference supported
on $b\le h$ positions give an invertible Vandermonde system.
Thus each color contributes at most $R_h$ words. This auxiliary
field only colors words and may be unrelated to the coefficient
field.

When $q^4\ln q/r$ is bounded below by a positive constant, one has
$\ln q\ge c\ln r$. Thus for $h=o(r)$,
\[
      V_q(m_U,h)\le(h+1)(2r^2 q)^h=q^{o(r)} .
\]
The lower bound follows from \eqref{eq:contour-est}. The disjoint
upper bounds of Theorem~\ref{th:contour} use no errors and also
settle the small-alphabet regime.
\end{proof}

\subsection{A norm bound on cancellation}

Consider now arbitrary real or complex summands, with no constraint
on their supports. Give coefficient tensors their Euclidean norm
$\|\cdot\|_2$. Count the squared norms after grouping the terms
assigned to the same cut. Define
\[
 \kappa^2=\frac{\sum_U\|T_U\|_2^2}{\|Y\|_2^2}.
\]
The disjoint decompositions above have $\kappa=1$.

\begin{proposition}\label{prop:contour-cancel}
If $\rk_U T_U\le R_U$ and
$\|Y-\sum_U T_U\|_2\le\delta\|Y\|_2$ with $0\le\delta<1$, then
\begin{equation}\label{eq:cancel-cover}
  (1-\delta)^2\le
      \kappa^2\sum_U\min(1,R_U q^{-m_U}).
\end{equation}
Thus for any fixed $\delta<1$ and any allowed bound
$1\le K=q^{o(r)}$ on $\kappa$, the least common rank $R$ in
this approximation model again has profile
\eqref{eq:contour-profile}. In particular if
$q^4\ln q/r\to\infty$ and $R_U\le q^{(1-\eta)r}$ for
some fixed $0<\eta<1$, then $\kappa\ge q^{(\eta/2-o(1))r}$.
\end{proposition}
\begin{proof}
The flattening of $Y$ on $U$ has $q^{m_U}$ equal nonzero singular
values, since each crossing edge supplies an identity matrix and
all other edges supply vectors. For the orthogonal projection $P$
onto the column space of the same flattening of $T_U$, it follows
that
\[
 |\langle Y,T_U\rangle|
 \le \|P Y\|_2\|T_U\|_2
 \le \sqrt{\min(1,R_U q^{-m_U})}\,\|Y\|_2\|T_U\|_2 .
\]
Sum and use Cauchy--Schwarz. The approximation hypothesis gives
$|\langle Y,\sum_U T_U\rangle|\ge(1-\delta)\|Y\|_2^2$.
This proves \eqref{eq:cancel-cover}. The assertions follow from
\eqref{eq:contour-est} and the disjoint constructions.
\end{proof}

These two estimates quantify different restrictions on cancellation.
For example, above the transition by a fixed factor, a bound
$R=q^{o(r)}$ would require summands with order $r$ or more crossing
errors. In the complex norm model it would also require
$\kappa=q^{\Omega(r)}$. An unrestricted Zariski border computation
provides no bound on $\kappa$.

\subsection{The location of the transition to within a power of the logarithm}
\label{sec:refine}

The leading term in Theorem~\ref{th:contour} comes from moving
isolated interior vertices. Near the transition three further
contributions are visible. One can vary the interface, move
neighboring pairs of vertices and move vertices on the perimeter.

\begin{theorem}\label{th:refine}
Suppose $q^4\ln q/r$ stays in a compact subinterval of $(0,\infty)$.
Put
\[
  \mathfrak D(r,q)=r\ln q-\frac{r^2}{q^4}-\frac{2r}{q}
                     -\frac{2r^2}{q^6}-\frac{14r}{3q^3}.
\]
For either rank parameter $R$ in Theorem~\ref{th:contour},
\begin{equation}\label{eq:refine}
 (\mathfrak D(r,q)-C(\ln r)^5)_+\le \ln R
                  \le (\mathfrak D(r,q)+C(\ln r)^5)_+
\end{equation}
for a constant depending only on the chosen interval.
In particular, put
\[
       r_0(q)=q^4\ln q-2q^3-2q^2\ln q-\tfrac23 q .
\]
In this range $R=1$ for $r\ge r_0(q)+C'(\ln q)^4$ and $R>1$
for $r\le r_0(q)-C'(\ln q)^4$, for sufficiently large $q$.
\end{theorem}

\begin{proof}
Write $L=\ln r$. Throughout the proof $\ln q\asymp L$ and
$r/q^4\asymp L$. We use
\[
    z=\sum_{a\in\Z}q^{-|a|}=\frac{q+1}{q-1},\qquad
    B=\frac{r^2}{q^4}+\frac{2r^2}{q^6}+\frac{4r}{q^3}.
\]
Since $\ln z=2/q+2/(3q^3)+O(q^{-5})$,
\begin{equation}\label{eq:refine-d}
            r\ln q-r\ln z-B=\mathfrak D(r,q)+O(L).
\end{equation}

\head{Small contours}
Use the dual contours of Theorem~\ref{th:contour}.
The sum of $q^{-|C|}$ over all individual contours $C$
is $B+O(L^2)$. There are $(r-2)^2$ cycles of length four and
$2(r-2)(r-3)$ cycles of length six, since the latter surround
adjacent pairs. All other cycles contribute $O(r^2/q^8)$
by the geometric bound on their number. There are four paths of
length two around corners, and $4r+O(1)$ of length three. Indeed
the latter start and end on the same side at consecutive exits,
apart from a bounded number near the corners. The remaining
paths contribute $O(r/q^4)$.

\head{Cuts with no path between opposite sides}
For every cycle or path with exits on the same or adjacent sides,
the bound $|U_C|\le |C|^2/4$ of Theorem~\ref{th:contour} holds
for a suitable side $U_C$ at every length. For a cycle choose
the side avoiding the perimeter. For a path take the side whose
perimeter vertices form the arc confined to the one or two
specified sides. This leaves an entire row and an entire column
outside $U_C$, so all occupied rows and columns are partial.
Put $b=2r/\sqrt3$ and $g(\ell)=\min(\ell,\ell^2/b)$.
The symmetric difference argument now gives $\sum_C g(|C|)\ge b$
for each balanced cut in this class. Applying the same tilt as
in \eqref{eq:contour-est}, with $b$ in place of $r$ in $g$, bounds
the logarithm of its total weight by
\[
             -b\ln q+r^2/q^4+o(r\ln q).
\]
Indeed $q^{16/b}=1+o(1)$ and $r^2q^{-9/2}=o(r\ln q)$.
Since $b>r$ by a fixed factor, this is smaller than
$-r\ln q+r\ln z+B$ for all large $r$.

\head{Paths between opposite sides}
Orient a path from left to right, allowing the other axis by
symmetry. Its first and last steps are eastward. If it has $v$
westward steps, it has $r+v$ eastward steps, including the two
exits. Between successive horizontal steps it travels a signed
vertical distance $a$ at cost $q^{-|a|}$, since a simple path
cannot reverse while moving vertically. A change of horizontal
direction requires $a\ne0$. Thus the sum of path weights is at most
\begin{equation}\label{eq:refine-path}
 2r q^{-r} z^{r-1}
 \left(1+\sum_{v\ge1} u^v
   \sum_{j=1}^v \binom{r+v-1}{j}\binom{v-1}{j-1} w^{2j}\right),
 \qquad u=(z/q)^2,\quad w=(z-1)/z .
\end{equation}
Here $j$ counts the runs of westward steps, the two binomials
count the positive run lengths in each direction and the $2j$
changes each cost a factor $w$. We have dropped all constraints on
vertical positions. For $v\le r$ replace the first binomial by
$(2r)^j/j!$ and use
$\sum_{v\ge j}\binom{v-1}{j-1}u^v=(u/(1-u))^j$.
Including the initial one gives at most
$\exp(2rw^2u/(1-u))=\exp(O(r/q^4))$. For $v>r$ bound the
number of direction words by $2^{r+2v}$, giving a vanishing tail.
After distinguishing one path between opposite sides, the
remaining contours cost at most $\exp(B+O(L^2))$ by the product
bound. Combining both classes and using \eqref{eq:contour-cover}
and \eqref{eq:refine-d} proves the lower estimate.

\head{A variable interface}
For the matching construction, a cut initially contains the first
$h_i$ vertices of column $i$, with $h_1=\lfloor r/2\rfloor$.
The interface crosses one vertical edge in each column and
$|h_i-h_{i-1}|$ horizontal edges on entering column $i>1$.
We first use the choice of these heights to encode some of the
crossing labels.

Reserve a prefix of $n_0=\lceil 16^3 r/q^3\rceil$ columns at
constant height and split the rest into three successive groups
of lengths
\[
  n_1=\lceil 16^2 r/q^2\rceil,\qquad
  n_2=\lceil 16r/q\rceil,\qquad
  n_3=r-n_0-n_1-n_2.
\]
These lengths are positive for large $q$. For a group of length
$n$, set $z_3=1+2\sum_{j=1}^3 q^{-j}$ and allow, in any order,
exactly $\lfloor n q^{-j}/z_3\rfloor$ increments of each of the
two signs of $j$, $1\le j\le3$, filling the other positions with
zeros. Every order returns to the starting height. Write $a(n)$
for the sum of absolute increments and $N(n)$ for the number of
orders. The multinomial estimate gives
\[
 a(n)\ln q+n\ln z_3-O(L)\le \ln N(n)
                      \le a(n)\ln q+n\ln z_3 .
\]
For the lower bound apply Stirling's formula to the seven counts.
Rounding changes each term $x\ln x$ by $O(\ln(2n))$, taking
$0\ln 0=0$, and changes $a(n)\ln q$ by $O(L)$. The upper bound
follows by summing $q^{-a(n)}$ over the orders as part of the full
product $z_3^n$.

The choice of order encodes $m(n)=\lfloor\ln N(n)/\ln q\rfloor$
symbols. As $a(n)\le (2+o(1))n/q$, we have $m(n)\le4n/q$.
For each successive group read this many labels on the crossing
vertical edges of the preceding group, starting with the prefix.
The lengths ensure there are enough. These edges are already
determined and are used just once. Choose the order by a fixed
injective code. The resulting path stays within $O(r/q)$ of the
middle. The number $f$ of crossing labels still to be encoded is
fixed and satisfies
\begin{equation}\label{eq:refine-interface}
 f\ln q=\left(r+\sum_{i=1}^3(a(n_i)-m(n_i))\right)\ln q
          = r\ln q-r\ln z+O(L),
\end{equation}
since $r(\ln z-\ln z_3)=O(r/q^4)$ and $n_0\ln z=O(r/q^4)$.

\head{Batches of moves}
The remaining code uses changes to the cut at isolated vertices
and at pairs of adjacent vertices. In each pair both vertices
change sides together. Their six outgoing edges become crossing
edges, while the edge between them remains internal. All the
chosen singletons and pairs will be mutually nonadjacent, at
distance at least three from every endpoint of an interface edge.
The resulting dual boundary therefore has just one path between
opposite sides, disjoint even at dual vertices from the contours
of the changes. This recovers the original interface and permits
the available positions for the changes to depend on that
interface.

Batch zero uses noncorner perimeter vertices, excluding those
within the specified distance of the interface. There are
$M_0=4r-O(1)$ candidates, since only the two ends of the path
approach the perimeter. Use $k_0=\lfloor M_0/q^3\rfloor$
mutually nonadjacent candidates, contributing $b_0=3k_0$ new
crossing labels. The greedy count of Theorem~\ref{th:contour}
gives at least $N_0$ choices with
\[
                \ln N_0\ge b_0\ln q+4r/q^3-O(L).
\]

For the other batches set $\lambda=1-1/(100\ln q)$ and
$H=\lceil1000 L^2\rceil$. Use vertical strips of successive widths
\[
  w_i=\left\lfloor(r-H-10)(1-\lambda)\lambda^{i-1}\right\rfloor,
       \qquad 1\le i\le t ,
\]
stopping before the first width less than $L^2$. Then $t\le H$,
$w_t=O(L^2)$ and $\sum_i w_i=r-O(L^3)$ by the geometric series.
Leave a column between successive strips and two unused columns
at each side. In each strip exclude the first seven rows, the
last two rows and all vertices at distance less than three from
the endpoints of the interface edges. Reserve row four for
switches, away from the first and last three columns.
Thus distinct batches and the switches cannot touch.
There are $M_i=r w_i-O(w_i)$ available vertices and
$D_i=2r w_i-O(r+w_i)$ adjacent pairs among them. Indeed the jumps
of size at most three exclude only a bounded number of vertices
per column. In all counts one may use fixed lower estimates
independent of the interface, discarding excess candidates in a
fixed order.

Choose $k_i=\lfloor M_i/q^4\rfloor$ singletons and
$d_i=\lfloor D_i/q^6\rfloor$ pairs, so
$b_i=4k_i+6d_i$ new labels are exposed. A chosen singleton or pair
forbids only a bounded number of further vertices or pairs.
Selecting singletons first, then pairs, and dividing the greedy
count by $k_i!d_i!$ gives at least $N_i$ choices with
\begin{equation}\label{eq:refine-batches}
 \ln N_i\ge b_i\ln q+M_i/q^4+D_i/q^6
          -O\left(L+\frac{(k_i+d_i)^2}{M_i}\right).
\end{equation}
Indeed, replacing the number of available choices at each step
by its starting value costs $O((k_i+d_i)^2/M_i)$ in the
logarithm, since $D_i\asymp M_i$. Apply Stirling's formula as
before, allowing zero counts.

\head{Using the code}
Put $b_{-1}=0$. Each batch $0\le i\le t$ can encode the
$b_{i-1}$ labels exposed in the preceding batch and
\[
           u_i=\lfloor\ln N_i/\ln q\rfloor-b_{i-1}
\]
further symbols. We check that $u_i\ge0$. This is immediate at
$i=0,1$ since $b_0=O(r/q^3)$ and $k_1\asymp r$. For $i\ge2$,
the widths give
$w_{i-1}/w_i\le1+1/(100\ln q)+O(L^{-2})$.
Also $k_i\ge cL^3$,
$k_i=(r w_i/q^4)(1+O(L^{-3}))$ and $d_i/k_i=O(q^{-2})$.
It follows that $b_{i-1}-b_i\le k_i/(10\ln q)$ for all large
$q$, whereas \eqref{eq:refine-batches} allows at least
$k_i/(2\ln q)$ symbols beyond $b_i$.

Finally $b_t=O(L^3)$. Preselect $s=\lceil b_t\log_2 q\rceil$
nonadjacent switches in the reserved row. Read their $4s$
incident labels and $p=\min(f,\sum_{i=0}^t u_i-4s)$ of the
remaining interface labels. This capacity is positive for large
$r$, as the sum below shows. Pad the word to $\sum_i u_i$
symbols. As in Theorem~\ref{th:contour}, in order choose the
moves in each batch by encoding its packet and the preceding
batch's exposed labels. Use the subset of switches to encode
the final $b_t$ labels. The number of changed vertices is
$O(rL)=o(r^2)$ and every interface lies within $O(r/q)$ rows
of the middle. All cuts are balanced and the unchanged top left
corner fixes their orientation.

The unique path recovers the initial height choices. Comparing
with that cut then recovers the moves, since singletons and pairs
are distinct connected components of the changed vertices.
Decoding recovers every queried label. Conversely agreement on
these labels forces exactly the same choices at every step.
After fixing the $f-p$ remaining interface labels this again
gives disjoint products of zero-one factors, with at most
$q^{f-p}$ per cut.

Summing \eqref{eq:refine-batches} and the batch zero estimate,
the $b_i$ terms telescope, leaving a nonnegative $b_t\ln q$.
We obtain
\[
            \left(\sum_{i=0}^t u_i-4s\right)\ln q
                       \ge B-O(L^5).
\]
Indeed the total omitted area is $O(rL^3)$ and the number of
omitted adjacent pairs is $O(rL^3)$. The summed greedy errors are
$O(HL+r^2/q^8)$, rounding the capacities costs $O(HL)$ and
$s\ln q=O(L^5)$. Equations \eqref{eq:refine-d} and
\eqref{eq:refine-interface} give the upper bound in
\eqref{eq:refine}. Finally
\[
 \mathfrak D(r,q)=r(q^{-4}+2q^{-6})
 \left(\frac{q^4\ln q-2q^3-14q/3}{1+2/q^2}-r\right).
\]
The fraction is $r_0(q)+O(\ln q)$ and the prefactor is
comparable to $\ln q$, proving the last assertions.
\end{proof}

\section{A single product after taking the vertex component}
\label{sec:one}

Let $\mathcal M$ retain just those monomials of degree one at
every vertex. We now determine the cost of hiding the boundary
labels in the choice of a vertex set. In particular, we require
one fixed pair of homogeneous degrees before applying $\mathcal M$.
Throughout this section, a product on a cut is a tensor product
of nonnegative real arrays on opposite sides.

Let $T(r,q)$ be the minimum number of products covering $Y$
exactly, with at most one per unordered balanced cut. Let
$D(r,q)$ be the infimum of $\|P\|\|Q\|/\|Z\|$ over balanced
homogeneous pairs with nonnegative real coefficients satisfying
$\mathcal M(PQ)=Z$. Use infinity for an empty class.

\begin{theorem}[The price of recording labels in the cut]\label{th:one}
Fix $\eps>0$ and let $2\le q\le r^{1/4-\eps}$. Uniformly in this
range put $s_*=4r\ln q/(\ln r-4\ln q)$. Then
\begin{equation}\label{eq:one}
 \log_q T(r,q)=r+(1+o(1))s_*,
 \qquad
 2\log_q D(r,q)=r+(1+o(1))s_* .
\end{equation}
In particular, for fixed $q$ the excess over $r$ in both estimates
is asymptotic to $4(\ln q)r/\ln r$. For all sufficiently large $r$ there are zero-one homogeneous
polynomials $P,Q$ giving $\mathcal M(PQ)=Z$ over every field.
\end{theorem}

\begin{proof}
\head{An encoding of constant degree}
Let $H$ be the first $\lfloor r/2\rfloor$ rows. Use only interior
vertices of $H$ away from its interface, chosen on one parity of
the grid so they are mutually nonadjacent. We will
move several vertices in each batch, so that rounding the packet
length costs a negligible fraction even when $q$ grows with $r$.
Set $k=\lceil(\ln r)^2\rceil$ and
\[
 b=\lceil4k\log q\rceil,\qquad
 M=\lfloor kr/(\ln r)^2\rfloor,\qquad
 u=\left\lfloor\log_q\binom Mk\right\rfloor-4k,\qquad
 l=\left\lceil\frac{r+8b}{u}\right\rceil.
\]
The bounds $(M/k)^k\le\binom Mk\le(\exp(1)M/k)^k$ give
\[
 u=(1+o(1))k\,\frac{\ln r-4\ln q}{\ln q},\qquad
 l M+2b=o(r^2),\qquad 4kl+8b=(1+o(1))s_* .
\]
In particular $u>0$ for large $r$. Reserve $2b$ vertices in $b$
pairs as switches and $l$ batches with $M$ candidates in each.

Read the $r$ interface labels and the $8b$ switch-star labels.
Pad and split them into $l$ packets of $u$ labels. In batch $j$
move the $k$ candidates encoding packet $j$ and the $4k$ star
labels of the previous batch's moved vertices. A fixed injection
into the $k$-subsets exists by the choice of $u$. Use $4k$ fixed
symbols to start. Encode the last $4k$ star labels by moving one
vertex of each switch pair, possible since $2^b\ge q^{4k}$.
Every cut obtained this way has one side $U\subset H$ of size
$|H|-kl-b$, with $r+4kl+4b$ crossing edges. As in the proof of
Theorem~\ref{th:contour}, the cut recovers all queried labels
and its fiber is exactly one rectangle. All fibers are disjoint,
and each accounts for a fraction $q^{-(r+4kl+8b)}$ of the support.
There are therefore $N=q^{r+4kl+8b}$ different cuts.

Write their indicator products as $P_U Q_{U^c}$, using the
corresponding vertex variables. Take $P=\sum_U P_U$ and
$Q=\sum_U Q_{U^c}$. A term from $U$ multiplied by a term from
$V\setminus W$ uses every vertex once if and only if $U=W$.
This proves the assertion over every field. The polynomials are
homogeneous, with coefficients zero or one. Over the reals one can
scale each pair inversely so that the two norms are equal. By
orthogonality of different vertex sets the resulting norm product is
\[
 \sum_U\|P_U\|\|Q_{U^c}\|=N\sqrt{q^e/N}=\sqrt N\,\|Z\|.
\]
This proves both upper bounds.

\head{Near-minimal interfaces}
Write $N_s$ for the number of unordered balanced cuts with
perimeter at most $r+s$. We need
\begin{align}
  \ln N_s&\le (s/4)\ln r+O(r) &&(s\ge0),\label{eq:manycoarse}\\
  \ln N_s&\le (s/4)\ln r+o(r) &&(s=o(r)).\label{eq:manyfine}
\end{align}
For the first inequality apply \eqref{eq:contour-est} with real
weight parameter $r^{1/4}$, then multiply the sum by
$r^{(r+s)/4}$. The contour proof uses only real weights.

For the second, such a cut has a full and an empty row or a
full and an empty column. Indeed if all rows and columns are
partial then the perimeter is at least $2r$. Otherwise orient and
rotate to have an empty row. In the absence of a full row, the
number of occupied rows plus the number of occupied columns is at
least $2r/\sqrt3$ by balance, and all are partial. Assume now that
there is a full row and an empty row. In the strip between them
the dual boundary contains a path from the left exit side to the
right one. The number of exits on the left is odd by parity, and
the boundary cannot cross the full or empty row. Pairing exits by
paths proves the claim. Such a path has length at least $r$, with
at most $s$ steps other than steps to the right. The number of
choices is at most
\[
       2r(s+1)\sum_{j=0}^s\binom{r+s}j3^j=\exp(o(r)),
\]
including the other orientation. The remaining contours have total
length at most $s$. For $s\ge1$ put $z=(s/r^2)^{1/4}$. Using the
path and cycle counts of Section~\ref{sec:contour}, their number of
collections is at most
\[
 z^{-s}\prod_C(1+z^{|C|})
 \le \exp\left(\tfrac s4\ln(r^2/s)+O(rz^2+r^2z^4)\right).
\]
Here paths have length at least two and cycles at least four.
Since $s\ln(r/s)=o(r)$, this gives \eqref{eq:manyfine}. For
$s=0$ the path alone suffices.

\head{Mass on longer interfaces}
Fix $0<\delta<1$ and put $a=\lfloor(1-\delta)s_*\rfloor$.
The total fraction of support coverable with one rectangle per
oriented cut of perimeter at most $r+a$ is at most
\[
             2\sum_{s=0}^a N_s q^{-(r+s)}=o(1).
\]
Indeed the logarithm of each summand is bounded by
$-r\ln q+a(\ln r/4-\ln q)\le-\delta r\ln q$, up to an $O(r)$
error if $q\to\infty$ and an $o(r)$ error for bounded $q$ by
\eqref{eq:manyfine}. These two cases suffice by subsequences.
All other rectangles cover at most the fraction $q^{-(r+a)}$ each.
This proves the lower estimate for $T$.

In $\mathcal M(PQ)$ there is at most one product per oriented cut.
Every such product is supported on consistent labelings and has
entries at most one by nonnegativity. The sum of their entries on
cuts of perimeter greater than $r+a$ is at least $(1-o(1))q^e$.
On each such cut the sum of entries is at most
$q^{(e-r-a)/2}\|P_U\|\|Q_{U^c}\|$ by Cauchy--Schwarz on its
support. Orthogonality of the vertex components and a second
Cauchy--Schwarz give
$\|P\|\|Q\|\ge(1-o(1))q^{(e+r+a)/2}$. Let $\delta$ decrease to
zero. This proves \eqref{eq:one}.
\end{proof}

The map $\mathcal M$ in this theorem is essential to the identity.
In $PQ$ all unmatched pairs of vertex sets are present as well.
A computation of $Z$ as a full polynomial must account for each
of their coefficients.

\begin{corollary}[Excess cost with complex coefficients]
\label{cor:complex}
Let $D^{\C}_S(r,q)$ be the infimum of $A(P,Q)/\|Z\|$ over sums
of at most $S$ balanced homogeneous products with complex
coefficients agreeing with $Z$ after applying $\mathcal M$.
For fixed $0<\epsilon<1/4$, uniformly for
$2\le q\le r^{1/4-\epsilon}$ and $1\le S\le q^{r/200}$,
\begin{equation}\label{eq:complex}
 \log_q D^{\C}_S(r,q)
       =r/2+\Theta_\epsilon(r\ln q/\ln r).
\end{equation}
In particular $\log_2 D^{\C}_S(r,2)=r/2+\Theta(r/\log r)$
throughout $1\le S\le 2^{r/200}$, with no restriction on the
number of distinct factor degrees.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{th:bands} with $\eta=0$ and take logarithms
to base $q$. The excess over $r/2$ is at least
$10^{-4}r\ln q/(802\ln r)-O(1)$.
The single product obtained by inverse rescaling in the proof of
Theorem~\ref{th:one} gives an excess of at most $(1+o(1))s_*/2$.
Now $\ln r-4\ln q\ge4\epsilon\ln r$.
\end{proof}

The order of the excess in \eqref{eq:complex} thus persists under
cancellation. Theorem~\ref{th:one} determines its leading constant
for one nonnegative product.

\subsection{The cost of restricting the length of every cut}
\label{sec:short}

There is a matching lower bound with arbitrary signs if one measures
the longest interface used. It holds over every field and survives
Zariski closure. The argument uses a single matrix flattening that
separates the two ends of each edge.

Let $R_{\rm short}(r,q,s)$ denote the least $R$ such that $Y$ lies
in the Zariski closure of sums $\sum_U T_U$ over the unordered
balanced cuts with $|\partial U|\le r+s$, with
$\rk_U T_U\le R$. Here $s$ is a nonnegative integer. The summands
have no support or norm restrictions.

\begin{theorem}\label{th:short}
For $q=r^{o(1)}$, put $a=4r\log q/\log r$. Uniformly in $s$ and
in the field,
\begin{equation}\label{eq:short-profile}
 \frac{\log R_{\rm short}(r,q,s)}{r\log q}
             =\left(1-\frac{s}{a}\right)_++o(1).
\end{equation}
The least $s$ allowing rank one per cut is $(1+o(1))a$. In
particular, for binary grids the shortest possible maximum perimeter
is
\[
                  r+(4+o(1))\,r/\log r .
\]
The upper bounds are attained by exact, disjoint zero-one products
with all cut sides of one common size after orientation.
\end{theorem}

\begin{proof}
Orient every horizontal edge to the right and every vertical
edge downwards. Regard an array on the vertex indices as a matrix,
using the labels at the tails of the edges as row indices and
the labels at the heads as column indices. The matrix of $Y$
is the identity of size $q^e$. Write $\nu(U)$ for the number of
edges leaving $U$ minus the number entering $U$. In this matrix
format a product across $U$ has rank at most $q^{e-|\nu(U)|}$.
Indeed if $U$ has $p$ tail indices and $b$ head indices, the
two factors have matrix ranks at most $q^{\min(p,b)}$ and
$q^{\min(e-p,e-b)}$. Their Kronecker product gives the desired
bound since $p-b=\nu(U)$. By subadditivity and closedness of
matrix rank sublevels we obtain
\begin{equation}\label{eq:short-flatten}
                   1\le R\sum_U q^{-|\nu(U)|}.
\end{equation}

It suffices first to take $s\le 2a=o(r)$. As in the proof of
\eqref{eq:manyfine}, every cut under consideration has a full
and an empty row or a full and an empty column. In the first
case select in every column one crossing between these two rows
in their common direction of transition. This gives $r$ crossings
contributing the same sign to $\nu(U)$. At most $s$ others can
oppose them. The column case is identical. Thus $|\nu(U)|\ge r-s$.
Equations \eqref{eq:short-flatten} and \eqref{eq:manyfine} give
\[
        \log R\ge (r-s)\log q-\tfrac{s}{4}\log r-o(r),
\]
proving the lower estimate.

For the converse use the constant-degree code in
Theorem~\ref{th:one} with the same $k,b,M,u$ as there, but with
the number of batches equal to
\[
          j=\min\!\left\{l,            \max\!\left(0,\left\lfloor\frac{s-4b}{4k}\right\rfloor\right)
                    \right\}.
\]
If $ju\le8b$, use the straight cut with rank $q^r$. Otherwise
read only $p=\min(r,ju-8b)$ of the interface labels together
with the $8b$ switch labels. The same code with padding gives
perimeter $r+4kj+4b\le r+s$. Fix the other $r-p$ crossing labels
separately, giving at most $q^{r-p}$ products per cut. In the
straight case set $p=0$. Since $b,u=o(r)$,
$u/(4k)=(1+o(1))r/a$ and $bu/k=o(r)$, in both cases
$p/r=\min(1,s/a)+o(1)$ for $0\le s\le2a$. For $s\ge2a$ the
unmodified code already has rank one, as its excess perimeter
$4kl+4b$ is $(1+o(1))a$. This also proves the rank-one assertion,
using the lower estimate for $s\le (1-\eps)a$ for each fixed
$\eps>0$.
\end{proof}

The length condition has a direct consequence for a projected
product representation. If a sum of $S$ balanced homogeneous
products yields $Z$ after applying $\mathcal M$, each unordered
cut receives at most $2S$ outer products. Thus for binary grids
and $S=2^{o(r)}$, the contributing cuts must include one of
perimeter at least $r+(4-o(1))r/\log r$. The same obstruction
holds for limits of representations confined to shorter cuts.
Theorem~\ref{th:one} attains this scale with a single product
after projection.

\appendix
\section{A bound on the actual saving in nonpositive curvature}
\label{sec:dcone}

We give a dimension-free obstruction to a comparison which charges
a separate summand for every balanced cut. It allows unrelated
terminal positions, several terminals at each vertex and arbitrary
positive weights. The estimate concerns the optimized delivery cost
itself, including the case of a free connection between suppliers.

Let $(X,\rho)$ be a complete $\mathrm{CAT}(0)$ space. A finite list
of terminals $x_i\in X$ with weights $w_i>0$ is divided into $D$
groups. Write $g(i)$ for the group of terminal $i$ and put
\[
 B=\max_j\sum_{g(i)=j}w_i,\qquad
 L=\operatorname{diam}\{x_i\},\qquad
 M(A)=\inf_{y\in X}\sum_{g(i)\in A}w_i\rho(x_i,y).
\]
Empty groups are allowed. The quantity $M([D])$ is the cost of
delivery from one supplier.

\begin{theorem}[Two suppliers in a Hadamard space]\label{th:dcone}
There are absolute constants $c,C>0$ such that for every sufficiently
large $D$ and every integer $D/3\le k\le 2D/3$, at least $2^{cD}$
distinct $k$-subsets $A$ satisfy
\begin{equation}\label{eq:dcone}
      M([D])-M(A)-M(A^c)\le C B L.
\end{equation}
\end{theorem}

For a graph, group the two terminals of each edge at their respective
vertices and give them the weight of the edge. The target price
$H_0=\sum_e w_e\rho(x_{e,1},x_{e,2})$ satisfies $H_0\le M([D])$
by the triangle inequality. If a link between the two suppliers
has any nonnegative charge, the saving $\Delta_A$ from $H_0$ is
therefore at most $CBL$ on the cuts in \eqref{eq:dcone}. In particular
for any selector scale $W\ge L$ with $W>0$,
\begin{equation}\label{eq:dconeprice}
     \sum_{|A|=k}2^{-\Delta_A/W}\ge 2^{cD-CB}.
\end{equation}
Counting a cut and its complement only once costs a factor of at
most two. This explains the obstruction for bounded incident loads,
even when the suppliers can move freely in a nonlinear space.
The argument applies to the all-cuts comparison and places no
restriction on an arbitrary circuit decomposition with fewer cuts.

\subsection{Rounding at a prescribed cardinality}

We first describe the sampling rule used in the proof. Groups are
given an order, to be specified later. Set $p=k/D$ and $t_j=jp-\lfloor
jp\rfloor$. Starting from $b_0=0$, generate a bit $b_j$ of mean $t_j$
by the following transition, using an independent uniform random
variable $U_j$ at each step.
\begin{itemize}
\item If $t_j=t_{j-1}+p$, retain a one and turn a zero into a one
with probability $p/(1-t_{j-1})$.
\item Otherwise retain a zero and keep a one with probability
$t_j/t_{j-1}$.
\end{itemize}
Set $N_j=\lfloor jp\rfloor+b_j$ and $\xi_j=N_j-N_{j-1}$.
The transitions show inductively that $\E b_j=t_j$. They give
$\xi_j\in\{0,1\}$, $\E\xi_j=p$ and $\sum_j\xi_j=k$.

Use common uniforms for two chains starting at opposite bits. Once
the bits coincide they stay together. The probability of staying
apart at the next step is at most $a=2/3$, since the two transition
laws differ in total variation by at most $1-p$ or $p$, respectively.
Consequently
\[
   |\operatorname{Cov}(\xi_j,\xi_l)|\le C a^{|j-l|}.
\]
Every output string has probability at most $2^{-c_0D}$ for large
$D$. Indeed, given the past through time $s$, the marginal of
$\xi_{s+6}$ differs from $p$ by at most $a^5$. Prescribing just
the bits at multiples of six proves the assertion.

If $U_s$ is independently resampled, either nothing changes or the
output bits at $s$ and one later position $l$ are interchanged.
This follows by differencing the two paths of $N_j$, whose
difference is constant while the bits are apart and zero after
they meet. They meet by time $D$, since $t_D=0$. The probability
of a specified such interchange is at most $a^{l-s-1}$.
It follows in particular that a statistic $Y$ changing by at most
$K_{sl}$ under that interchange satisfies
\begin{equation}\label{eq:dconevar}
    \Var Y\le C\sum_{s<l}a^{l-s}K_{sl}^2 .
\end{equation}
Indeed, expose the independent uniforms successively, sum the
squared martingale differences in expectation and bound each by
the expected squared resampling difference using conditional Jensen.
All these conclusions hold for the complementary bits as well.

\begin{lemma}[A stability estimate]\label{lem:dconestab}
Let $f_j$ be Lipschitz, geodesically concave functions with
$\sum_j f_j\le0$ on a closed ball of radius $r$ in a complete
$\mathrm{CAT}(0)$ space. On that ball write $K_{sl}$ and $J_{sl}$
for upper bounds on the Lipschitz constant and absolute value of
$f_s-f_l$, respectively. If $Y=\sup_y\sum_j\xi_j f_j(y)$ there, then
for any $\lambda>0$,
\[
  \E\max(0,Y)\le
  C\left(\lambda r^2+
   \lambda^{-1}\sum_{s<l}a^{l-s}K_{sl}^2+
     \Big(\sum_{s<l}a^{l-s}J_{sl}^2\Big)^{1/2}\right).
\]
\end{lemma}
\begin{proof}
For center $u$ maximize
$\sum_j\xi_j f_j(y)-\frac\lambda2\rho(y,u)^2$ on the ball and
denote the maximizer by $y_*$. The squared distance inequality
in a $\mathrm{CAT}(0)$ space makes this objective strongly concave.
A maximizing sequence is Cauchy by the midpoint inequality, and
the loss at any $y$ is at least $\frac\lambda2\rho(y,y_*)^2$ by
applying the inequality along a geodesic from $y_*$ to $y$.
After resampling $U_s$, call the new maximizer $y_*'$. Adding the
two loss bounds on an interchange of $s,l$ gives
$\rho(y_*,y_*')\le K_{sl}/\lambda$.

Let $d_{sj}$ be the change in conditional expectation of $\xi_j$
when exposing $U_s$ in order. Then $d_{sj}=0$ for $j<s$,
$\sum_jd_{sj}=0$, and $|d_{sj}|\le Ca^{j-s}$ for $j\ge s$
by the same coupling. The random function
$G_s=\sum_j d_{sj}(f_j-f_s)$ has Lipschitz constant at most
$C\sum_{j>s}a^{j-s}K_{sj}$. Since $y_*'$ uses no $U_s$,
$\E G_s(y_*')=0$ by conditioning on the other uniforms and
the replacement. Hence
\begin{align*}
 \E\sum_j(\xi_j-p)f_j(y_*)
 &=\sum_s\E\big(G_s(y_*)-G_s(y_*')\big)\\
 &\le \frac C\lambda\sum_s
       \Big(\sum_{j>s}a^{j-s}K_{sj}\Big)^2
 \le \frac{C'}\lambda\sum_{s<j}a^{j-s}K_{sj}^2 .
\end{align*}
The left side bounds $\E Y-\lambda r^2/2$ from above because
$\sum_j f_j\le0$. Use \eqref{eq:dconevar} with $J_{sl}$ and
$\E\max(0,Y)\le\max(0,\E Y)+\sqrt{\Var Y}$.
\end{proof}

\subsection{A centered cone estimate}

Let $X_0$ be a complete $\mathrm{CAT}(0)$ metric cone with norm
$|y|$ equal to distance from its tip. Its pairing is
$\ang{x}{y}=(|x|^2+|y|^2-\rho(x,y)^2)/2$. For unit vectors this
is the cosine of their angular distance in $[0,\pi]$.
For a unit vector $x$, the function $y\mapsto\ang{x}{y}$ is
concave along geodesics. Indeed, the squared norm satisfies equality
in the squared distance inequality along a cone geodesic, and
$\rho(x,\cdot)^2$ satisfies the inequality. The function is also
one-Lipschitz by the cone cosine formula and the angular triangle
inequality.

Use terminal functions $a_i(y)=\ang{x_i}{y}$ for unit vectors
$x_i$. We also allow $a_i(y)=-|y|$, for a terminal at the original
center. Normalize $B=1$, let $n=\sum_iw_i$ and put
\[
 f_j(y)=\sum_{g(i)=j}w_i a_i(y),\qquad
 f_A=\sum_{j\in A}f_j,\qquad f=f_{[D]} .
\]
For unit $v$ define
\[
 h_i(v)=1-a_i(v)^2,\qquad
 h_A(v)=\sum_{g(i)\in A}w_i h_i(v),\qquad h=h_{[D]} .
\]
We use the centering hypothesis $f(y)\le0$ for every $y$.

\begin{lemma}\label{lem:dconecenter}
There is an ordering of the groups such that with probability at
least $1/2$ the sampled set and its complement both satisfy
\begin{equation}\label{eq:dconescore}
       f_A(v)\le C\sqrt{1+h_A(v)}
       \qquad \text{for every unit }v .
\end{equation}
\end{lemma}

\begin{proof}
All constants below are absolute. We may suppose $n$ sufficiently
large since $|f_A(v)|\le n$. The proof separates directions in
which the terminal functions are almost all close to $1$ or $-1$
from those with substantial transverse cost $h_A(v)$.

\head{A bounded list of centers}
Fix $\delta=1/50$. Among unit vectors $v$ whose $\delta$-ball
contains weight at least $n/20$ of the actual unit vectors $x_i$,
take a maximal collection of points $p_b$ separated by more than
$2\delta$. There are at most twenty by disjointness. For each
point let $I_b$ be the terminals with $\rho(x_i,p_b)\le 4\delta$,
omitting the functions $-|y|$. Write $m_b=\sum_{i\in I_b}w_i$
and
\[
 V_b=m_b^{-1}\sum_{i,l\in I_b}w_iw_l\rho(x_i,x_l)^2.
\]
Choose $u_b$ among these $x_i$ with
$\sum_{i\in I_b}w_i\rho(x_i,u_b)^2\le V_b$, by averaging.
Put $H_b=1+h(u_b)-f(u_b)\ge1$.

\head{One ordering for all the centers}
Choose $u_*$ from the list minimizing $H_b$ and order the groups
by the numbers $s_j=f_j(u_*)$ in increasing order. If the list is
empty use any order and omit all assertions indexed by $b$.
For every $b$ there is $\sigma_b\in\{-1,1\}$ such that
\begin{equation}\label{eq:dconesign}
       \sum_j |f_j(u_b)-\sigma_b s_j|\le C H_b.
\end{equation}
If $\rho(u_b,u_*)\le1/2$, take the plus sign. For each $i$ the
two values differ by at most $1/2$, so their difference in absolute
value is at most $C(h_i(u_b)+h_i(u_*))$, as is seen by separating
equal and opposite signs. Otherwise take the minus sign.
The positive part of $a_i(u_b)+a_i(u_*)$ is at most
$C(h_i(u_b)+h_i(u_*))$. Indeed, if the two signs differ this
follows from $1-|a|\le1-a^2$, and if both are positive their
distances from $1$ cannot both be less than $1/32$, by the
triangle inequality for $x_i,u_b,u_*$. The total negative part is
the total positive part minus $f(u_b)+f(u_*)$, giving
\eqref{eq:dconesign}.

Here and below write $\mathcal Q(z)=\sum_{s<l}a^{l-s}(z_s-z_l)^2$
for a real list $z$. The range of the sorted list $(s_j)$ is at
most two and $\mathcal Q((s_j))\le C$, since at lag $t$ the
sum of absolute increments is at most $2t$. Also
$\mathcal Q(z)\le C\sum_j z_j^2$. Thus \eqref{eq:dconesign}
and boundedness give $\mathcal Q((f_j(u_b)))\le C H_b$.

\head{Local estimates}
For $0<r\le1/4$ consider the ball about $u_b$ of radius $r$.
On it the function $a_i(y)-a_i(u_b)|y|$ has Lipschitz constant
$O(\sqrt{h_i(u_b)}+r)$ and absolute value
$O(r\sqrt{h_i(u_b)}+r^2)$. To verify this, normalize $y$ to a unit
vector. Normalization is Lipschitz on this ball, and angular distance
between unit vectors is at most $\pi/2$ times their cone distance.
The angle to $x_i$ changes by $O(r)$, so the absolute derivative of
its cosine is at most $\sqrt{h_i(u_b)}+O(r)$. Multiplying back by
$|y|$ proves both bounds. For $-|y|$ the difference vanishes.

Write $m_j'=\sum_{g(i)=j}w_i\le1$ and
$h'_j=\sum_{g(i)=j}w_i h_i(u_b)$. For group $j$ the corresponding
bounds for $f_j(y)-f_j(u_b)|y|$ are
$C(\sqrt{h'_j}+r m_j')$ and $C(r\sqrt{h'_j}+r^2 m_j')$ by
Cauchy--Schwarz. Therefore in Lemma~\ref{lem:dconestab} one can take
\[
 \sum_{s<l}a^{l-s}K_{sl}^2\le C(H_b+n r^2),\qquad
 \sum_{s<l}a^{l-s}J_{sl}^2\le C(H_b+n r^4).
\]
Here the terms from $f_j(u_b)|y|$ are controlled by $\mathcal Q$,
and $\sum_j(m_j')^2\le n$. Since $H_b\le 1+2n$, using
$\lambda=\sqrt n$ gives
\begin{equation}\label{eq:dconelocal}
   \E\max\left(0,\sup_{\rho(y,u_b)\le r} f_A(y)\right)
          \le C(\sqrt{H_b}+\sqrt n\,r^2).
\end{equation}
On the entire unit ball about the tip the same lemma gives
$\E\sup_{|y|\le1}f_A(y)\le C\sqrt n$ by using
$K_{sl}=J_{sl}=m_s'+m_l'$.

For each $b$ take radii $r=2^t\sqrt{H_b/n}$, $t=0,1,\ldots$,
up to $1/4$. Divide \eqref{eq:dconelocal} by $\sqrt n\,r$ and sum.
The bound is absolute, since $\sum_t(2^{-t}+r)=O(1)$.
Thus, except with any fixed small probability, simultaneously
for the sampled set and its complement,
\begin{equation}\label{eq:dconeballs}
  \sup_{|y|\le1}f_A(y)\le C\sqrt n,\qquad
  \sup_{\rho(y,u_b)\le r} f_A(y)\le C\sqrt n\, r
\end{equation}
for every listed center and radius, by Markov's inequality.

\head{Locating the relevant ball}
Use $p_A=k/D$ for the sampled side and $1-k/D$ for its complement.
With arbitrarily high fixed probability the following estimates
also hold simultaneously on both sides, for an absolute $c_1>0$.
\begin{align*}
 &\sum_{g(i)\in A}w_i\ge n/4,\qquad
   \sum_{i\in I_b,\ g(i)\in A} w_i\ge c_1 n,\\
 &h_A(u_b)\ge c_1 h(u_b)-C,\qquad
   |f_A(u_b)-p_A f(u_b)|\le C\sqrt{H_b},\\
 &V_{b,A}:=m_b^{-1}
   \sum_{\substack{i,l\in I_b\\g(i),g(l)\in A}}
           w_iw_l\rho(x_i,x_l)^2\ge c_1 V_b-C .
\end{align*}
For the mass and $h$ sums, \eqref{eq:dconevar} bounds the variance
by a constant times the corresponding full sum because the group
loads are at most one. For $f_A(u_b)$ use its $\mathcal Q$ bound.
For the last estimate, write $V_{b,A}=\sum_{j,l}c_{jl}\xi_j\xi_l$
using the selected bits of that side. The symmetric matrix is
nonnegative, its sum is $V_b$ and its row sums $c_j$ are at most
four. Also $c_{jl}\le 4m'_{b,j}m'_{b,l}/m_b$, where $m'_{b,j}$
is the mass in $I_b$ at group $j$. The covariance bound gives
$\E V_{b,A}=p_A^2V_b+O(1)$, since $m'_{b,j}\le1$ and
$\sum_j m'_{b,j}=m_b$. Interchanging $s,l$ changes the quadratic
sum by at most $2(c_s+c_l)$, so its variance is $O(V_b)$ by
\eqref{eq:dconevar}. Chebyshev's inequality gives the assertions
because the list has bounded length. Choose the constants so that
all these estimates and \eqref{eq:dconeballs} hold with probability
at least $1/2$.

Fix such an outcome. For a unit $v$ we need only consider
$f_A(v)>0$ and $h_A(v)\le c_2n$ with $c_2$ a sufficiently small
absolute constant, by the first bound of \eqref{eq:dconeballs}.
The weight of positive values $a_i(v)$ on this side is at least
$(n/4-h_A(v))/2$, since $\sum_{g(i)\in A}w_i|a_i(v)|
\ge n/4-h_A(v)$. The positive values outside the $\delta$-ball
about $v$ have weight at most $2h_A(v)/\delta^2$, since there
$h_i(v)\ge1-a_i(v)\ge\delta^2/2$. Consequently this ball contains
mass at least $n/20$ and some $p_b$ lies within $2\delta$ of $v$.
All $x_i$ in $I_b$ are within $6\delta$ of $v$, where
$\rho(x_i,v)^2\le2h_i(v)$. By the triangle inequality,
$V_{b,A}\le 8h_A(v)$. Hence $V_b\le C(1+h_A(v))$ and
\[
    n\rho(u_b,v)^2\le C(V_b+h_A(v))\le C(1+h_A(v)),
\]
by averaging over the selected mass of $I_b$.

The angular triangle inequality gives
$\sqrt{h_i(u_b)}\le\sqrt{h_i(v)}+C\rho(u_b,v)$, also for the
functions $-|y|$. Thus $h(u_b)\le C(1+h_A(v))$ by the empirical
lower bound on $h_A(u_b)$. The cosine estimate used in
\eqref{eq:dconelocal}, or the same mean value bound for unit
vectors, yields
\[
 |f_A(v)-f_A(u_b)|\le C\big(h_A(v)+n\rho(u_b,v)^2\big).
\]
Since $f_A(v)>0$, the estimate at $u_b$ now gives
$-f(u_b)\le C(1+h_A(v)+\sqrt{H_b})$. Absorbing the square root
in the definition of $H_b$ proves
\[
       H_b+n\rho(u_b,v)^2\le C(1+h_A(v)).
\]
Use the smallest listed radius covering $v$. It is at most twice
$\max\{\sqrt{H_b/n},\rho(u_b,v)\}$, so \eqref{eq:dconeballs}
proves \eqref{eq:dconescore}. If there is no such radius, that
maximum exceeds $1/8$ and the global bound suffices.
\end{proof}

\subsection{From the cone to delivery costs}

\begin{proof}[Proof of Theorem~\ref{th:dcone}]
We can assume $B,L>0$ and rescale to $B=L=1$. Take a geometric
median $o$, minimizing the full weighted distance. It can be chosen
in the closed convex hull of the terminals, hence at distance at
most one from each. For clarity, projection onto a nonempty closed
convex set exists by the midpoint inequality and decreases distances
to its points by the squared distance inequality. Thus one may
minimize in this bounded hull. The closed convex sublevel sets
approaching the infimum have nonempty intersection. Indeed, the
projections of a fixed point to these nested sets are Cauchy, since
the squared distance between successive or later projections is at
most the increase in squared distance to the fixed point.

Use the completed tangent cone at $o$. We recall the standard
facts about angles and tangent cones in \cite[Ch.~II.3]{BH}.
This is a complete $\mathrm{CAT}(0)$ metric cone. The logarithm
from $o$ preserves distance to $o$ as norm and contracts all
distances, since the angle at $o$ is at most the comparison angle.
For a noncentral terminal let $x_i'$ be the unit direction of its
logarithm and set $a_i(y)=\ang{x_i'}{y}$. For a terminal at $o$
set $a_i(y)=-|y|$. First variation of distance along an initial
unit direction $v$ gives derivative $-a_i(v)$ in both cases.
Consequently $\sum_iw_i a_i(v)\le0$ by minimality, first on
geodesic directions and then on all directions by continuity.

For a proposed supplier let its logarithm be $tv$ with $v$ unit,
$t\ge0$. At an individual terminal the saving from the initial
position $o$ is at most
\[
             1-\sqrt{1+t^2-2t a_i(v)}.
\]
Indeed, contraction gives this expression with the first two
unit radii replaced by $r_i=\rho(o,x_i)$, that is,
$r_i-\sqrt{r_i^2+t^2-2r_it a_i(v)}$. Increasing $r_i$ to one
can only increase the expression by the triangle inequality.
At a central terminal the displayed bound equals $-t$.
For $t>2$ it is nonpositive. For $0\le t\le2$, subtracting the
axial component from the square root and rationalizing gives
\[
    1-\sqrt{1+t^2-2t a_i(v)}
    \le t a_i(v)-\tfrac16t^2 h_i(v).
\]
The denominator is at most six, and the inequality holds directly
when $h_i(v)=0$. Thus on either side supplied by
Lemma~\ref{lem:dconecenter} the total saving is at most
\[
       C t\sqrt{1+h_A(v)}-\tfrac16t^2 h_A(v)\le C'
\]
uniformly over all suppliers. Add the two estimates. Success
probability at least $1/2$ and the point probability bound of
the rounding rule give at least $2^{cD}$ distinct sets.
\end{proof}

\begin{corollary}[Convex transport at a centered placement]\label{cor:dconeconvex}
Suppose $x_1,\ldots,x_D$ are unit vectors in a complete
$\mathrm{CAT}(0)$ cone with barycenter at the tip. Let the cost per
row at distance $r$ be a common convex function $F(r)$ with
nonnegative subgradient $w$ at one. For each prescribed balanced
cardinality there are at least $2^{cD}$ cuts on which replacing the
initial cost $DF(1)$ by two optimally located suppliers saves at
most $Cw$, even without a link charge.
\end{corollary}
\begin{proof}
Expanding the squared distances along every ray shows that the
barycenter condition is precisely $\sum_i\ang{x_i}{v}\le0$ for
every unit vector $v$. Thus the tip minimizes the sum of ordinary
distances as well, by $1-\rho(x_i,tv)\le t\ang{x_i}{v}$. Apply
Theorem~\ref{th:dcone} with one terminal of unit weight per group
and use $F(1)-F(r)\le w(1-r)$.
\end{proof}

For example, the transport function
$F(r)=r\ln\sum_{a\in V}\exp(t_a/r)$, extended continuously at
zero, satisfies these hypotheses with $w\le\ln|V|$. Indeed,
it is the maximum over probability vectors $p$ of
$\sum_a p_at_a+r\sum_a p_a\ln(1/p_a)$, as follows by normalizing the
exponentials. The site diameter is at least $\sqrt2$ by centering,
taking $v=x_1$. Thus a sum over all balanced cuts at any selector
scale at least the diameter requires $D=O(\ln|V|)$ to certify a
positive lower bound by this comparison. Furthermore a link
charge $\beta\rho(y,y')$ with $\beta\ge Dw$ rules out any saving
by the triangle inequality and the same supporting line for $F$.
The resulting ceiling on $\beta$ is $O((\ln|V|)^2)$.

\head{Consequence for link budgets}
For the graph above, pass to the tangent cone at a geometric median.
The cone functions in Lemma~\ref{lem:dconecenter}, before
normalization, are $B$-Lipschitz. They majorize the actual saving
from the median at any supplier, by the supporting line for the
distance. The distance between logarithms is at most the distance
between suppliers. Thus \eqref{eq:dconefirst} precludes a positive
saving on every $k$-cut once
$\beta\ge CBD/\sqrt{\ln D}$ for a link charge equal to $\beta$
times supplier distance. For a comparison requiring
$\sum_{|A|=k}2^{-\Delta_A/W}<1$ with $W\ge L$,
\eqref{eq:dconeprice} also gives $D=O(B)$ for $B\ge1$. Together
these bounds imply
\[
               \beta\le C\frac{B^2}{\sqrt{\ln(2+B)}} .
\]
The same conclusion holds for the common convex transport model
of Corollary~\ref{cor:dconeconvex} with $B=\max(1,w)$, by the
supporting line at one. This argument uses no Euclidean coordinates.

\section{What shifted crossings can achieve}
\label{sec:cross}

A natural way to try to beat row contraction is to replace pairs
of wires by their shifted crossings \cite[Theorem~4.1]{E} and to
choose a different contraction order in each summand. The following
inequality controls this operation in every Hadamard space. There
is no tensor spectrum in its proof.

For a weighted graph $G$ with some vertices fixed at points of a
Hadamard space $X$, define its cost
\[
                  C_X(G)=\inf_z\sum_{ij}w_{ij}\rho(z_i,z_j)
\]
over placements extending those points. Here weights are nonnegative.
A crossing takes two edges $x_+x_-$ and $y_+y_-$ of weights $t,u$.
In the plus graph join $x_+,y_+$ to a new vertex and $x_-,y_-$
to another, retaining the weights $t,u$ on these incident edges.
Join the two new vertices by an edge of weight $b_+$. In the
minus graph switch the roles of $y_+,y_-$ and use weight $b_-$.
Take $b_\pm\ge0$ with $b_+^2+b_-^2=2(t^2+u^2)$.
This describes the leading logarithmic widths in the shifted
crossing identity, allowing the endpoint values for the shift.

\begin{theorem}[Crossing comparison]\label{th:catcross}
For any fixed terminal positions and either choice of free or
fixed positions for each of the four original ends,
\[
                 C_X(G)\le\max\{C_X(G_+),C_X(G_-)\}.
\]
The two new vertices in each graph are free. All other free
vertices may be optimized independently in the two graphs.
\end{theorem}
\begin{proof}
Take any two placements. Denote the new points by $A,B$ in
the first and $C,D$ in the second. Write $[P,Q]$ for the point
at fraction $\beta$ on $PQ$, with $\alpha=1-\beta$.
In the original graph interpolate every old vertex between its
two placements with these weights. Fixed vertices stay fixed.
Convexity bounds the cost on all untouched edges by the weighted
mean. To estimate the two original edges route them through
\[
  [A,C], [B,D]\quad\text{and}\quad [A,D], [B,C],
\]
respectively. Convexity charges the outside pieces to the four
spokes in each graph with weights $\alpha,\beta$.

Write $p=\rho(A,B)$, $m=\rho(C,D)$ and let $a,b$ be the lengths
of the two remaining middle pieces. The squared distance inequality
applied twice gives
\[
 \begin{split}
 a^2&\le\alpha^2p^2+\beta^2m^2+\alpha\beta H,\\
 b^2&\le\alpha^2p^2+\beta^2m^2-\alpha\beta H,\\
 H&=\rho(A,D)^2+\rho(B,C)^2-\rho(A,C)^2-\rho(B,D)^2 .
 \end{split}
\]
The mixed terms cancel. Hence
\[
          ta+ub\le
     \sqrt{b_+^2+b_-^2}\sqrt{\alpha^2p^2+\beta^2m^2}.
\]
Choose the weights so that $(\alpha p,\beta m)$ is a nonnegative
multiple of $(b_+,b_-)$. The last expression is then
$\alpha b_+p+\beta b_-m$, precisely the amount available for the
middle pieces. If $p$ or $m$ vanishes, give weight one to that
placement. If both new weights vanish then $t=u=0$ and the
result is immediate. The original cost is bounded by a convex
combination of the two costs. Take nearly minimizing placements
and pass to the infima.
\end{proof}

\head{A consequence for adaptive hierarchies}
Start with the unit grid, preserving the original vertices as
distinguished vertices. At each node of a finite decision tree
make a shifted crossing, retaining both branches. Splitting or
merging parallel edge weights is allowed, as are identifications
that preserve all distinguished vertices as distinct points.
In the latter operation the minimum can only increase. At a leaf
take a tree of maximum degree three with leaves the vertices of
that graph. Its width is the maximum total edge weight crossing
a bipartition induced by a tree edge. The width of the strategy
is the maximum over the leaves of the decision tree. Width
measures the size of separators in this specified contraction
procedure.

\begin{corollary}\label{cor:cross}
Suppose the class of all Hadamard spaces has no family of regular
multigraphs of fixed positive degree and unbounded orders satisfying
the uniform squared-distance Poincar\'e inequality of
Section~\ref{sec:dlarge}. Then the minimum width of the above
strategies is $\Theta(r)$. More generally the same conclusion holds under
the assumptions of Theorem~\ref{th:dlarge-power} for a class
$\mathcal D$ of Hadamard cones with the stated geometric closure
properties, without requiring spectral realizability.
\end{corollary}
\begin{proof}
The metric theorem \cite[Theorem~7.1]{H} applies directly to the
class of all Hadamard spaces under the stated hypothesis
on expansion. Use the unit points and designated vertices $v_i$
from the proof of Theorem~\ref{th:dlarge}. That construction
through \eqref{eq:dlarge-square} uses only the geometry of the
cone. As before attach a new fixed terminal $x_i$ by an edge of
weight one to each $v_i$. Leave these extra edges untouched.
The initial cost is $n$. At every crossing follow a branch of
cost at least the current cost by Theorem~\ref{th:catcross}.

At the resulting leaf, choose a tree edge giving a balanced cut
of the $n$ marked vertices. Such an edge exists by walking towards
any component containing more than half the marks until reaching
a centroid. Some incident component then contains between a third
and half the marks. If the width is $W$, place each side at the
corresponding supplier $\tau y_A$ or $\tau z_A$ of
\eqref{eq:dlarge-lamp}. As in \eqref{eq:dlarge-conedist}, this gives
\[
                   n\le n-\tau D+O_n(\tau^2)+\tau W,
                  \qquad D\ge c r .
\]
Let $\tau\downarrow0$. A path of successive row prefixes with a
leaf attached for each vertex gives width at most $\max(r+1,4)$
without any crossings. 

Under the more general assumption, the proof of
Theorem~\ref{th:dlarge-power} gives an unbounded sequence of
sides $R$ for which the marked construction has score $D\ge c R$
and $n=o(R^2)$ marks, one in each final rectangle. For fixed
large $r$ choose such an $R\ge r$, pad to side $rk$ with
$k=\lceil R/r\rceil$ and group into squares of side $k$.
Identifying vertices of each square can only increase the minimum
cost. Padding with extra edges also cannot decrease it. Parallel
weights now give the side-$r$ grid with all weights $k$. The
terminal edges retain weight one, and we keep their endpoints
even when several are attached to the same vertex. Each tile
meets at most $C(1+k\sqrt n/R)^2$ final rectangles. Indeed all
have side lengths comparable to $R/\sqrt n$, and those meeting
the tile lie in a square enlarged by this order on each side.
For sufficiently large $r$ and then large $R$ this quantity is
less than $n/3$. The weighted centroid argument thus gives a
balanced split even with the repeated marks. Run the proposed
strategy at side $r$ with all its widths multiplied by $k$ and
its shifts multiplied by $k^2$. The same comparison gives
$kW\ge cR$ and hence $W\ge cr/2$.
\end{proof}

Corollary~\ref{cor:cross} concerns a combinatorial procedure with both
branches retained. The comparison alone does not turn
a metric on terminal positions into a spectral point.

\begin{proposition}[An unconditional estimate for arbitrary crossing trees]
\label{prop:cross-hilbert}
In the model of Corollary~\ref{cor:cross}, every strategy has
width at least $c r/\sqrt{\ln(2r)}$, without any hypothesis on
expansion or the number of crossings.
\end{proposition}
\begin{proof}
Let $L$ be the grid Laplacian and $L^\dagger$ its inverse on
the mean-zero subspace, extended by zero on constants. In the
Euclidean space $\R^V$ put
\[
        H_{uv}=L^\dagger(e_u-e_v),\qquad
        z_u=e_u-d^{-1}{\bf1}.
\]
Here $e_u$ is the coordinate vector. Then
$\sum_{v\sim u}H_{uv}=z_u$ and $\|H_{uv}\|\le C\sqrt{\ln(2r)}$.
For the bound use the orthonormal path eigenvectors
$r^{-1/2}{\bf1}$ and
$\sqrt{2/r}\cos(\pi j(x-1/2)/r)$ for $1\le j<r$.
Substitution and finite geometric sums verify the eigenvalues
$4\sin^2(\pi j/(2r))$ and orthonormality. Their products at
frequencies $j,k$ have grid eigenvalues at least
$c(j^2+k^2)/r^2$ and edge differences at most
$C\sqrt{j^2+k^2}/r^2$. Thus the squared norm is at most
$C\sum_{0<j^2+k^2\le2r^2}(j^2+k^2)^{-1}=O(\ln(2r))$,
by grouping according to $\max(|j|,|k|)$.

Put $M=C\sqrt{\ln(2r)}$ for this norm bound. Attach to each
vertex $u$ a fixed terminal at $z_u/\|z_u\|$ with weight
$\|z_u\|/M$. The minimum cost is the sum of these weights,
attained by putting all original vertices at zero. Indeed the
saving on the attachments from moving to $p_u$ is at most
\[
  \frac1M\sum_u\langle z_u,p_u\rangle
    =\frac1M\sum_{uv\in E}\langle H_{uv},p_u-p_v\rangle
    \le \sum_{uv\in E}\|p_u-p_v\| .
\]
Follow a branch preserving this cost as before. On the final
balanced cut $U$ of original vertices move its side a distance
$\tau$ in the direction $\sum_{u\in U}z_u$ and keep the other
side at zero. The right derivative of the total cost at zero
is nonnegative, so the width is at least
\[
        M^{-1}\Big\|\sum_{u\in U}z_u\Big\|
        =M^{-1}\sqrt{|U|(1-|U|/d)}
        \ge c r/\sqrt{\ln(2r)} .
\]
\end{proof}

\section{A sharp width bound with bounded lookahead}
\label{sec:dmart}

We give a different argument without a hypothesis on expansion.
We begin with a single evolving bridge, allow a changing
orientation and permit pruning at zero width. Theorem~\ref{th:many}
then allows arbitrarily many bridges to split and merge. The final balanced
cut can depend on the entire history. The key step is to lift
a martingale of vertex functions to a martingale of edge flows.

Let $V=[r]^2$, $r\ge2$, and orient its nearest-neighbor edges $E$
arbitrarily. Write $(Df)_{xy}=f_x-f_y$ and
$\operatorname{div}=D^{\mathsf T}$. Norms on vertices and edges use
counting measure. A set $U\subset V$ is balanced if
$r^2/3\le |U|\le 2r^2/3$.

\subsection{The model}

Use a finite binary tree of depth $n$. At a node just before
step $t$, choose an oriented bundle $Y_t\in\R^E$ with width
$\|Y_t\|_1$ and a shift $\delta_t\in\R$. Both may depend on the
previous signs. The current bridge starts at width $b_0=0$.
On the two branches $\sigma_t=\pm1$ update the width by
\begin{equation}\label{eq:dmartupdate}
         b_t^2=b_{t-1}^2+\|Y_t\|_1^2+\sigma_t\delta_t\ge0.
\end{equation}
Take nonnegative square roots. This is the width rule of the
shifted crossing of \cite[Theorem~4.1]{E}, with endpoints allowed.
We impose no total supply constraint on the bundles. Early leaves
can be padded by constant steps. Leaves of width zero may be
discarded, with at least one leaf retained.

At each retained leaf require a balanced $U$ and numbers
$\tau_1,\ldots,\tau_n$ with $\tau_{n+1}=0$ such that
\begin{equation}\label{eq:dmarttest}
   \left\|D{\bf1}_U-\sum_{t=1}^n\sigma_t\tau_tY_t\right\|_1+
       \sum_{t=1}^n b_t|\tau_t-\tau_{t+1}|\le W .
\end{equation}
For lookahead $k\ge0$, the value $\tau_t$ may depend on the first
$\min(n,t+k)$ signs. This means it agrees at any two retained
leaves sharing these signs. There is no such constraint on $U$.

The values $-1,0,1$ represent the oriented difference of the
two sides of a separator on the bridge after step $t$. A change
of that difference incurs a charge of the width of the old bridge
times the magnitude of the change, by the triangle inequality
on its two endpoint connections. The final difference is charged
on the final bridge itself. For every absorbed piece of an original
wire, the discrepancy between its terminal difference and
$\sigma_t\tau_t$ times its orientation is charged to the two
spokes. Unused pieces are charged at their ordinary cut cost.
Summing yields the first term of \eqref{eq:dmarttest} by the
triangle inequality. The model even allows arbitrary real
$\tau_t$. The condition on lookahead is a genuine restriction
on how the separator is specified.

\begin{theorem}\label{th:dmart}
Every strategy satisfying \eqref{eq:dmartupdate}--\eqref{eq:dmarttest}
with lookahead $k$ has
\[
                      W\ge c r/\sqrt{k+1}.
\]
For bounded lookahead the order is sharp by taking all bundles
zero and a straight cut. The order $r$ also holds if all
$\tau_t$ on a leaf agree up to time $n$, with their common
value in $\{-1,0,1\}$ allowed to depend on the complete history.
\end{theorem}

In the last assertion changing $U$ to its complement negates
$D{\bf1}_U$. The case of a common sign $\pm1$ thus reduces to
$\tau_t=1$ throughout. A zero common value directly costs at
least $r$. We prove the theorem using the following lemma.

A martingale in
what follows lives on a finite tree with arbitrary transition
probabilities. Leaves can be padded to a common depth by constant
steps. Use $\Delta M_t=M_t-M_{t-1}$, $t\ge1$.

\begin{lemma}[Lifting a bounded martingale]\label{lem:dmartlift}
Let $g_t$ be a martingale of functions on the vertices, with $\sum_x g_t(x)=0$
and $|g_t(x)|\le1$. There is a martingale of flows $h_t$ with
\[
 \operatorname{div}h_t=g_t,\qquad
  \mathbb E\sum_t\|\Delta h_t\|_\infty^2\le C r^2,\qquad
 \mathbb E\max_t\|h_t\|_\infty^2\le C r^2 .
\]
\end{lemma}

\begin{proof}
First suppose $r$ is a power of two. Identify vertices with unit
squares of a planar square of side $r$, and flows with signed fluxes
across their shared sides. Outer boundary flux is zero.

\emph{Resolving one increment.}
For a mean-zero array $w$, let $w_B$ be its Haar component on a
dyadic square $B$. On each of the four children it is the average
there minus the average on $B$, and off $B$ it vanishes. For a unit
square put $w_B=0$. With $a_B=\|w_B\|_2$ and side length $L_B$,
\[
 w=\sum_B w_B,\qquad \sum_B a_B^2=\|w\|_2^2,\qquad
 \|w_B\|_\infty\le 2a_B/L_B .
\]
At every nonunit square designate as preferred a child $B'$ maximizing
$\sum_{A\subseteq B'}a_A^2$ over dyadic descendants, including $B'$
itself. Break ties in a fixed order. For each nonunit $B$, start
at $B$ and follow preferred children down to a unit square. Write
$p_B$ for its centre.

Construct on $B$ a vector field $F_B$ with divergence $w_B$, zero
outward normal component, continuous normal component across the
internal interfaces, and $F_B(p_B)=0$. In the coordinates of $B$
rescaled to $[0,1]^2$, on each closed quadrant separately it will have
\begin{equation}\label{eq:dmartlip}
 \sup |F_B|+\operatorname{Lip}(F_B)\le C a_B .
\end{equation}
One-sided values are used on quadrant boundaries. In these coordinates
the prescribed divergence is $L_B w_B$, a function of the form
$\alpha s(x)+\beta s(y)+\gamma s(x)s(y)$ where $s$ takes the
values $1,-1$ on successive half intervals and the three coefficients
are bounded by $2a_B$. Put $T(x)=\min(x,1-x)$. A preliminary field is
\[
 F(x,y)=\big(T(x)(\alpha+\gamma s(y)),\,T(y)\beta\big).
\]
To cancel its first component $u$ at the rescaled point $p=(p_1,p_2)$,
put $d=T(p_1)>0$. Thus $|u|\le C a_Bd$. Fix a smooth cutoff $\eta$
supported in $(-1,1)$, equal to one near zero, and set
\[
 \psi(x,y)=u\,(y-c)\,
       \eta((x-p_1)/d)\eta((y-p_2)/d).
\]
If $(p_2-d,p_2+d)$ contains an endpoint of $[0,1]$, take $c$
to be that endpoint. Otherwise take $c=p_2$. Then $\psi$ vanishes
on the boundary, and $(\partial_y\psi,-\partial_x\psi)$ is
divergence free, equals $(u,0)$ at $p$ and has Lipschitz constant
$O(|u|/d)$. Subtract this field, and perform the same construction
with coordinates exchanged for the second component. This proves
\eqref{eq:dmartlip} with all required properties. Integrating normal
components on the grid edges and extending by zero outside $B$ gives
a flow with the required discrete divergence, by integration over
each unit square.

Denote the sum of these flows by $R(w)$. For a fixed edge follow
the dyadic ancestry of one incident unit square. Only ancestors
containing both incident squares can contribute. If the first $k$
descents from $B$ on this path are preferred, the edge and $p_B$
are within $C2^{-k}$ in rescaled coordinates and, for $k\ge1$, in
the closure of the same quadrant. Thus the contribution is bounded
by $C2^{-k}a_B$ by \eqref{eq:dmartlip}, also valid for $k=0$.
Within a consecutive run of preferred descents the geometric factors
sum to at most two, and each other descent at least halves the
remaining sum of squared Haar norms. Consequently
\begin{equation}\label{eq:dmartR}
 \operatorname{div} R(w)=w,\qquad
 \|R(w)\|_\infty\le C\|w\|_2,\qquad R(cw)=cR(w)\quad(c\in\mathbb R).
\end{equation}
Homogeneity holds because all preferred-child choices use squared
norms, with the same tie rule.

\emph{Accumulating increments.}
Take $h_0=R(g_0)$ and set
\[
        \Delta h_t=R(\Delta g_t)-
                  \E[R(\Delta g_t)\mid\mathcal F_{t-1}].
\]
Center each individual field in the construction the same way.
Since the conditional mean of the divergence increment is zero,
\eqref{eq:dmartR} gives the claimed divergence. By conditional
Jensen and orthogonality,
\[
    \E\sum_t\|\Delta h_t\|_\infty^2
      \le C\E\sum_t\|\Delta g_t\|_2^2
      \le C\E\|g_{\rm end}\|_2^2\le Cr^2 .
\]

For each fixed $B$ of side $L$ and each time $s$, write
$a_B(t)=\|(\Delta g_t)_B\|_2$. Conditional orthogonality and the
bound on the terminal values give
\begin{equation}\label{eq:dmartbmo}
  \mathbb E\left[\sum_{t>s} a_B(t)^2\,\middle|\,\mathcal F_s\right]
    \le L^2,\qquad a_B(t)\le 2L .
\end{equation}
Indeed, projection to a Haar component bounds the norm by that of
the increment restricted to $B$.

Here is the elementary maximal estimate we use. If the increments
of a scalar martingale starting at zero are bounded by $A$, and at
every node the expected sum of future squared increments is at most
$A^2$, its absolute maximum has tail at most $C\exp(-c u/A)$ at $u$.
From each node the probability of a subsequent displacement of
magnitude at least $2A$ is at most $1/4$, by stopping at the first
such displacement and using the second moment. Each stopped
displacement is at most $3A$. Iteration proves the estimate.
The maximum over $N$ such martingales therefore has $L^2$ norm
at most $C A(1+\log N)$ by the union bound and tail integration.

At spatial level $i$ there are $4^i$ squares of side $L=r2^{-i}$.
In each rescaled closed quadrant take dyadic nets of mesh
$2^{-j-1}$ for $j\ge0$, connecting each point to a nearest point
of the preceding net. At $j=0$ use the value itself. For every
such pair evaluate a coordinate difference of the accumulated
fields from the increments $\Delta g_t$. This is a scalar martingale
to which the maximal estimate applies with $A=C2^{-j}L$, by
\eqref{eq:dmartlip}--\eqref{eq:dmartbmo}. Centering the increments at most doubles their absolute bound
and only decreases their conditional second moments. There are at most
$C4^{i+j}$ choices including coordinates and quadrants. The $L^2$
norm of their maximum over time is at most
$C(i+j+1)2^{-i-j}r$. Summing first in $j$, using continuity on
each closed quadrant, bounds the maximum of the fields at level $i$.
The bound also applies to their unit-edge fluxes, since squares of
the same level have disjoint interiors and zero outer flux.
Summing in $i$ and including $h_0$ gives the last assertion.

For general $r$, extend the arrays by zero to the next dyadic side
length, less than $2r$. Reflect the excess rows and columns back
into the grid and add the resulting oriented flows, dropping loops.
Divergences add over fibres. Each original grid edge has at most
four preimages, so this changes the bounds by an absolute factor.
\end{proof}

\subsection{Balancing the stopped paths}

\begin{proof}[Proof of Theorem~\ref{th:dmart}]
We may assume $n\ge1$, since the case of no steps is the ordinary
perimeter bound. Write $d_t=\tau_t-\tau_{t+1}$.
We first construct a probability law $\lambda$ on retained leaves
and a finite positive measure $\mu$ on pairs $(\omega,s)$ consisting
of any leaf and a payment time $1\le s\le n$. There can be several
atoms with the same pair, kept distinct. For a small $\epsilon>0$
use the following rules before normalization.
\begin{itemize}
\item At a retained leaf of mass $\lambda_\omega$, put payment
mass $\lambda_\omega |d_s|/(b_s+\epsilon)$ at time $s$ for
each $s$, and an extra mass $\epsilon\lambda_\omega$ at time $n$.
\item At a discarded leaf put only a positive extra mass at
time $n$. This leaf has no $\lambda$-mass.
\end{itemize}
At a node $v$ before step $t$ let $A_v$ be the mass passing
through $v$ with $s\ge t$. We can make the two outgoing masses
with $s\ge t$ equal. Start with positive weights at all leaves
and proceed upwards, scaling the two child subtrees separately
to equalize these masses. Both are positive by the extra masses.
This preserves all conditions already imposed. Finally divide
both measures by the total retained $\lambda$-mass.

With each $v$ associate the function
$\psi_v={\bf1}_{\{\omega\text{ below }v,\ s\ge t\}}\sigma_t/\sqrt{A_v}$
on the payment space. These functions are orthonormal in
$L^2(\mu)$. On a descendant's support an ancestor's sign is
constant, and the descendant has mean zero. Summing
\eqref{eq:dmartupdate} to the payment time gives
\begin{equation}\label{eq:dmartenergy}
   \sum_v A_v\|Y_v\|_1^2=\int b_s^2\,\mathrm d\mu
                  \le W+\epsilon\max_\omega b_n^2,
\end{equation}
where $Y_v$ is the bundle chosen at $v$. Shifts cancel by the
equalities of outgoing masses, and discarded leaves contribute zero.

For a scalar function $z$ on the retained leaves put
\[
       L_v z=\frac1{\sqrt{A_v}}\sum_{\omega\text{ below }v}
                    \lambda_\omega\sigma_t\tau_t z_\omega .
\]
On ordinary payment atoms take
$Z(\omega,s)=(b_s+\epsilon)\operatorname{sgn}(d_s)z_\omega$,
and set $Z=0$ on the extra atoms. Since $\sum_{s\ge t}d_s=\tau_t$,
$L_v z=\langle\psi_v,Z\rangle$. Therefore
\begin{equation}\label{eq:dmartBessel}
       \sum_v|L_v z|^2\le W_\epsilon\,\E_\lambda |z|^2,
       \qquad W_\epsilon=W+\epsilon\max_\omega\sum_s|d_s|,
\end{equation}
where the maximum on the right is over retained leaves.

\head{The cost of lookahead}
Split the $n$ signs into successive blocks of length $l=k+1$,
shortening the last as necessary. For the filtration at the
block ends and the law $\lambda$ take the martingale $g_j$ of
conditional means of
\[
               g_{\rm end}={\bf1}_U-(|U|/r^2){\bf1}_V.
\]
Use Lemma~\ref{lem:dmartlift} to obtain $h_j$, and write
$h=h_{\rm end}$. Thus
\[
 \E_\lambda\max_j\|h_j\|_\infty^2+
 \E_\lambda\sum_j\|\Delta h_j\|_\infty^2\le C r^2 .
\]
Write $m_v=L_v1$. When step $t$ at $v$ belongs to block $j$,
the coefficient in $L_v$ is measurable by the end of block $j+1$.
Consequently, coordinatewise,
\[
     L_v h=m_v h_{j-1}(v)+L_v(\Delta h_j+\Delta h_{j+1}),
\]
with a zero increment after the last block. Ignore nodes with
no retained mass.

The sum of $m_v^2\|h_{j-1}(v)\|_\infty^2$ is at most
$W_\epsilon\E_\lambda\max_j\|h_j\|_\infty^2$. Indeed, for each
threshold $a$ use \eqref{eq:dmartBessel} with $z$ the indicator
of $\{\max_j\|h_j\|_\infty^2>a\}$. It equals one on the whole
retained subtree of any node with $\|h_{j-1}(v)\|_\infty^2>a$.
Integrate the bound in $a$. For the increment term at $v$ choose
a maximizing coordinate and apply the single-row consequence of
\eqref{eq:dmartBessel} to that coordinate restricted to the subtree.
At fixed $t$ those subtrees are disjoint. Summing over the at most
$l$ times per block and then the blocks gives
\[
             \sum_v\|L_v h\|_\infty^2\le C l W_\epsilon r^2 .
\]

Finally $\langle D{\bf1}_U,h\rangle=|U|(1-|U|/r^2)\ge2r^2/9$.
Using \eqref{eq:dmarttest}, duality and Cauchy--Schwarz gives
\[
 \frac{2r^2}{9}
 \le CWr+\sum_v\sqrt{A_v}\langle Y_v,L_v h\rangle
 \le CWr+\sqrt{W+\epsilon\max_\omega b_n^2}\sqrt{C lW_\epsilon r^2}.
\]
Although the measures depend on $\epsilon$, the tree and its
data are fixed. Letting $\epsilon\downarrow0$ proves the theorem.
\end{proof}

\begin{corollary}[A finite choice of rules]\label{cor:advice}
Allow the retained leaves to be partitioned into $m$ classes.
Within each class impose lookahead $k$, with the rules in different
classes unrelated. Then $W\ge c r/\sqrt{m(k+1)}$.
\end{corollary}
\begin{proof}
Use the same balanced payment law and split the leaf space into
its classes $C_i$. Write $p_i=\lambda(C_i)$ and omit empty
classes. On each class apply the lifting lemma with the conditional
law $\lambda_i$ and define the corresponding terminal flow $h^i$.
Use $h=h^i$ on $C_i$. For $L_v^i z=L_v({\bf1}_{C_i} z)$,
\eqref{eq:dmartBessel} has right side
$p_iW_\epsilon\E_{\lambda_i}|z|^2$. The block argument uses
only this inequality, subtree support and measurability within
the class. Thus
\[
   \sum_v\|L_v^i h^i\|_\infty^2
           \le C(k+1)p_i W_\epsilon r^2.
\]
Sum over classes by the triangle inequality in $\ell_2$ and use
$\sum_i\sqrt{p_i}\le\sqrt m$. The residual still costs at most
$CWr$ in expectation. The last step of the theorem gives the
assertion.
\end{proof}

The proof is conditional on a tree of moves with the specified
information available at each step. It does not require any
hypothesis on metric expansion or characteristic. For unbounded
lookahead the loss in the estimate matters. No reduction from
general arithmetic circuits to this decision tree is known here.

\subsection{Parallel bridges, splitting and merging}
\label{sec:many}

The same linear lower bound survives a more general process.
There is no loss depending on the number of bridges. The information
constraint will be imposed only when a new bundle is introduced.

Keep finitely many states of nonnegative widths $b_{i,t}$, all
initially zero. Their number may vary. Old scalar state coordinates
$z$ are transferred by a real matrix $M_t$ according to the following
rules. Unmentioned coordinates and widths are copied.
\begin{enumerate}
\item An introduction updates coordinate $j$ to
$z_j+\sigma_t a_t$, where $a_t$ is a fresh formal scalar, and
uses \eqref{eq:dmartupdate} on width $b_j$ with bundle $Y_t$.
Here $M_t$ is the identity on the old states.
\item A merger replaces two coordinates by $z_i+\sigma_t z_j$
and its width squared is $b_i^2+b_j^2+\sigma_t\delta_t$.
Here the row of $M_t$ giving the new coordinate includes the sign.
\item A split replaces $z_j$ by coordinates $\gamma_i z_j$
of widths $|\gamma_i|b_j$, with at least one $\gamma_i\ne0$.
This is deterministic. For an ordinary
division of a wire one takes $\gamma_i\ge0$ with sum one.
\end{enumerate}
All choices precede the sign at the step in question and both
successor squared widths must be nonnegative. New zero coordinates
can always be added. All leaves are retained, except that leaves
with every final width zero may be discarded. Use constant padding
if necessary and require a nonempty retained set.

For each retained leaf choose a balanced $U$ and a vector $\tau_t$
on the states after every step. Put
\[
 d_n=\tau_n,\qquad d_t=\tau_t-M_{t+1}^{\mathsf T}\tau_{t+1}
          \quad(1\le t<n).
\]
For an introduction at time $t$ write $j_t$ for its updated
state. Require
\begin{equation}\label{eq:manybudget}
 \left\|D{\bf1}_U-\sum_{t\ {\rm introduction}}
      \sigma_t\tau_{j_t,t}Y_t\right\|_1+
       \sum_{s,i} b_{i,s}|d_{i,s}|\le W .
\end{equation}
Only $\tau_{j_t,t}$ at introductions must be determined by the
history through step $\min(t+k,n)$. The other entries may use the
whole leaf. The second term explicitly charges any disagreement
with backwards transfer. At a split this charge allows even the
cancellation of opposite discrepancies among different pieces.

\begin{theorem}\label{th:many}
The process \eqref{eq:manybudget} satisfies $W\ge c r/\sqrt{k+1}$,
with an absolute constant independent of the number of states,
splits, mergers and levels. In particular the minimum width for
bounded lookahead is $\Theta(r)$.
\end{theorem}
\begin{proof}
Assign a distinct formal scalar $a_v$ to every introduction node
$v$. For a path $\omega$ and a state $i$ at time $s$, let
$c_{i,s;v}(\omega)$ be the coefficient of $a_v$ obtained by the
transfer rules starting with zero. These numbers record the signs
and all split factors, and vanish before the introduction or off
its subtree. Backwards substitution gives
\begin{equation}\label{eq:manyback}
  \sum_{s,i}c_{i,s;v}(\omega)d_{i,s}(\omega)
       ={\bf1}_{\{\omega\text{ below }v\}}\sigma_t\tau_{j_t,t},
\end{equation}
where the right side is understood as zero off the subtree.
This identity also follows by telescoping $\langle z_s,d_s\rangle$
and extracting the coefficient of $a_v$.

Give each retained leaf an initial positive mass $\lambda_\omega$.
At every state and time on that leaf put payment mass
$\lambda_\omega |d_{i,s}|/(b_{i,s}+\epsilon)$ and a separate
extra mass $\epsilon\lambda_\omega$. At a discarded leaf use
positive extra masses only, one on each final state. Splits are
taken to have at least one nonzero coefficient, so every old
coordinate has at least one successor with a nonzero transfer
coefficient. Zero-width dummy coordinates can be retained.
We now scale whole subtrees and normalize the retained mass to
one, obtaining a measure $\mu$ on these atoms such that the
columns $(c_{\cdot\,;v})_v$ are orthogonal in $L^2(\mu)$.

\head{Diagonal quadratic forms}
To see this, sum the squares of the coordinate values over the
payment atoms in a subtree, with their masses. Work backwards
with the incoming coordinates treated as independent formal
variables. At a final state this quadratic form is diagonal.
Inductively the form beyond a step is diagonal in the outgoing
coordinates and the fresh scalars strictly below that step.
Its coefficients on existing state coordinates are positive.
A split preserves diagonality and positivity by substitution.
At a binary node rescale its two child subtrees so that the
coefficients of the updated coordinate in their two diagonal
forms agree, say with common value $a>0$. The two contributions
upon substitution add to
\[
      a(z_i+z_j)^2+a(z_i-z_j)^2=2a(z_i^2+z_j^2)
\]
for a merger, and likewise for an introduction with $z_j$
replaced by its fresh scalar. The other coordinates only contribute
squares. Include the payment masses at the incoming state, which
also add diagonal terms. In this induction each payment at time
$s$ is included once at its state after step $s$, with mass
scaled by every rescaling of its leaf. Positivity is ensured by
the extra masses and the nonzero successors. This proves the
claim at the root. In particular $A_v=\int c_{\cdot\,;v}^2\,\mathrm d\mu>0$.

The identical induction on squared widths gives
\begin{equation}\label{eq:manyenergy}
 \sum_v A_v\|Y_v\|_1^2
       =\int b_{i,s}^2\,\mathrm d\mu\le
                W+\epsilon\max_{\omega}\sum_{i,s} b_{i,s}^2 .
\end{equation}
Indeed the matching diagonal weights cancel the two opposite
shifts, and the fresh square at $v$ is replaced by $\|Y_v\|_1^2$.
The extra masses on discarded leaves have zero cost.

\head{The martingale estimate}
Use $c_{\cdot\,;v}/\sqrt{A_v}$ as the orthonormal system in
\eqref{eq:dmartBessel}. On ordinary payment atoms put
$(b_{i,s}+\epsilon)\operatorname{sgn}(d_{i,s})z_\omega$ for
a scalar leaf function $z$, and use zero on extra atoms.
By \eqref{eq:manyback} the resulting row is exactly
\[
       L_vz=\frac1{\sqrt{A_v}}
           \sum_{\omega\text{ below }v}\lambda_\omega
              \sigma_t\tau_{j_t,t}z_\omega .
\]
Thus \eqref{eq:dmartBessel} holds with
$W_\epsilon=W+\epsilon\max_\omega\sum_{s,i}|d_{i,s}|$ on
retained leaves. The block argument from Theorem~\ref{th:dmart}
uses only these rows at introductions, since at each time their
subtrees are disjoint and the required measurability holds.
Using \eqref{eq:manyenergy} in the last pairing and letting
$\epsilon\downarrow0$ proves the theorem.
\end{proof}

This extends the lower bound to interacting bridges under the
explicit transfer and payment rules. A general cut chosen after a
contraction strategy has finished need not obey the lookahead
condition at introductions. This is where the unconditional
estimate here differs from the comparison in Appendix~\ref{sec:cross}.

\end{document}